\documentclass[11pt,reqno]{amsart}
\ifdefined\pdftexversion\usepackage[utf8]{inputenc}\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern}\usepackage[expansion=false]{microtype}
\IfFileExists{lmmi5.pfb}{}{%
  \input{omllmm.fd}
  \DeclareFontShape{OML}{lmm}{m}{it}{<-6.5>lmmi6 <6.5-7.5>lmmi7
    <7.5-8.5>lmmi8 <8.5-9.5>lmmi9 <9.5-11>lmmi10 <11->lmmi12}{}%
}

\usepackage[a4paper,margin=2.45cm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,tabularx,array}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning}
\tikzset{liustep/.style={draw,align=center,rounded corners=1.5pt,
font=\footnotesize,text width=.285\linewidth,minimum height=13mm,inner sep=3pt},
result/.style={liustep,thick},flow/.style={-{Stealth[length=1.7mm]},thin}}
\usepackage{xcolor}
\definecolor{citblue}{RGB}{0,62,168}
\definecolor{refred}{RGB}{168,24,36}
\definecolor{urlgreen}{RGB}{0,104,74}
\usepackage[colorlinks,citecolor=citblue,linkcolor=refred,urlcolor=urlgreen]{hyperref}
\hypersetup{
 pdftitle={Optimal Recovery of p-Adic Defect Limits and Meromorphic Tests for a 5-Adic Root},
 pdfauthor={Santiago Pineda Montoya and Vedran Men\dj u\v{s}i\'c},
 pdfsubject={Recovery from finite samples and arithmetic of an exceptional root},
 pdfkeywords={defect limits, meromorphic continuation, supercongruences}
}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\newtheorem{introtheorem}{Theorem}

\theoremstyle{remark}\newtheorem{remark}[theorem]{Remark}
\newcommand{\Zp}{\mathbb Z_p}
\newcommand{\Fp}{\mathbb F_p}

\title[Defect limits and a 5-adic root]{Optimal Recovery of $p$-Adic Defect Limits and Meromorphic Tests for a $5$-Adic Root}
\author[S. Pineda Montoya]{Santiago Pineda Montoya}
\address[S. Pineda Montoya]{Independent Researcher, Medell\'in, Colombia}
\email{sapinedamoscience@gmail.com}
\author[V. Men\dj u\v{s}i\'c]{Vedran Men\dj u\v{s}i\'c}
\address[V. Men\dj u\v{s}i\'c]{Independent Researcher}
\email{vedranmendusic@gmail.com}

\date{December 26, 2026. Developed from Hexagon 2612.08028v1}
\ifdefined\pdfglyphtounicode\input{glyphtounicode}\pdfgentounicode=1 \pdfglyphtounicode{Eth}{0110}\fi
\begin{document}
\raggedbottom
\begin{abstract}
For an integer sequence admitting a restricted expansion along prime
power rays, we determine the exact precision of the limiting normalized
difference from any finite set of heights. The order, coefficient
period, prime and individual input precisions are arbitrary. A
quadratic-time selection procedure attains the bound, and integer
sequences witness its optimality. For the sporadic Ap\'ery-like sequence
$\zeta$, comparison of the first and higher differences defines
exceptional roots at five. We characterize rationality of their limit
by polynomial cancellation in the generating series of the finite roots
on the closed disc of radius $125$. Requiring a specific multiplier
characterizes ordinary integers. We prove uniform quadratic expansions,
an exact obstruction at degree three, and a congruence in five finite
roots distinguishing ordinary integers from strict half-integers.
A finite-state inverse recovers the digits, and we classify the
sampling gaps sufficient for the integer test. A lift to $192$ digits
gives sharp finite rational bounds. Rationality and ordinary integrality
of the particular limit remain open.
\end{abstract}
\maketitle
\tableofcontents

\section{Introduction}
For a prime $p$ let $v_p$ be the valuation on $\mathbb Q_p$ with
$v_p(p)=1$, $v_p(0)=+\infty$. Write $|z|_p=p^{-v_p(z)}$,
$\Zp=\{z:|z|_p\le1\}$ and $\Fp=\Zp/p\Zp$. A restricted series
has integral coefficients tending to zero in total degree.
How many digits of a limit can be recovered when the observations
come from different heights and have unequal precision? For
supercongruences, division by the normalizing power of $p$ already
uses up a different number of digits at each height. Also, the
coefficients of the error may vary with the height modulo a period.
Our first result answers this question for an entire coefficient
class. Our second problem concerns the arithmetic nature of a
particular limit, for which even a sharp finite bound cannot decide
the answer.
\par\smallskip\noindent\textit{Numbering of companion proofs.}
The roman prefix in a reference identifies the supporting article
supplied with this text. Prefix I refers to \emph{Liu's Two Supercongruences, Integral Transfers and Defects at Every Height}. Unprefixed references are local.

\subsection{Optimal recovery}
Fix positive integers $d,a,q$, and let $A$ be an integer sequence.
For each $m_0\ge1$ prime to $p$ assume
\[
 A(m_0p^j)=c_0+c_dp^{dj}+
 \sum_{i\ge1}C_{i,[j]}p^{(d+i)j}\quad(j\ge0),
 \qquad [j]=j\bmod q.
\]
Here $c_0\in\Zp$, $c_d\in p^d\Zp$, $C_{i,h}\in p^{d+a}\Zp$
tend to zero with $i$ for each $h$, and all coefficients may depend
on $m_0$. Fix $m=p^t m_0$, $t\ge0$. For heights $r\ge1$ put
\[
 F_r=\frac{A(mp^r)-A(mp^{r-1})}{p^{d(r+t)}},\qquad b_r=r+t-1.
\]
Let $I$ be a finite nonempty set of heights, and $\mathcal S$ the
nonempty subsets of $I$ on which $[b_r]$ is constant. At each
$r\in I$ let $N_r$ be a positive integer or infinity, with the
latter denoting an exact sample.
\begin{introtheorem}\label{main:recover}
The largest guaranteed precision exponent for $\lim_r F_r$ from
$F_r\bmod p^{N_r}$, $r\in I$, is
\[
 \max_{J\in\mathcal S}
 \min\left\{a+\sum_{r\in J} b_r,\
 \min_{r\in J}\left(N_r+\sum_{\substack{s\in J\\s>r}}(b_s-b_r)\right)\right\}.
\]
A maximizing set is obtainable in $O(|I|^2)$ additions and comparisons
after sorting. The guarantee is sharp even against nonlinear rules.
\end{introtheorem}
Theorem~\ref{thm:periodic-minimax} proves this result, including the
case $p\mid q$. Optimality concerns all sequences with the stated
coefficient restrictions. Extra identities for one sequence can
increase the precision. The fixed-progression interpolation in
Theorem~\ref{thm:alpha-extrapolation} is a preliminary calculation.
The issue in Theorem~\ref{main:recover} is the converse for arbitrary
data, including a simultaneous integer realization of indistinguishable
samples in all classes. For propagation of $p$-adic precision by lattices see \cite{CRV}.
Here the error class is fixed and exact samples are permitted.
The period calculation in \cite{PeriodWork} concerns the
degree-four contribution of the predecessor and exceptional zeros
in a weight variable. The transfer problem in \cite{RecoverWork}
includes reconstruction of an off-diagonal coefficient from heights
and of finite jets of an Iwasawa series. Here the unknown is the
common constant of periodic defect series, with independently
specified sample precisions. The root in the second problem varies
in the multiplier of the original index at fixed prime five.

\subsection{A root detected by heights}
For $n\ge0$ put
\begin{align*}
 A_\delta(n)&=\sum_{0\le3j\le n}(-1)^j3^{n-3j}
              \frac{(n+j)!}{(n-3j)!(j!)^4},\\
 u(n)=A_\zeta(n)&=\sum_{0\le\ell\le k\le n}
 \binom nk^2\binom n\ell\binom k\ell\binom{k+\ell}n .
\end{align*}
Out-of-range binomial coefficients with nonnegative upper argument
are zero. These sequences occur in \cite[\S1.1]{Gorodetsky2023}.
For $L=A_\delta,A_\zeta$, $p\ge5$, $m\ge1$ and $r\ge1$ write
\[
 H_{L,p,r}(m)=\frac{L(mp^r)-L(mp^{r-1})}{p^{3r}},
 \qquad \mathcal H_r(m)=H_{A_\zeta,p,r}(m).
\]
A subscript $\infty$ denotes the limit in height.
At $p=5$ each $s\in\{2,3,\ldots\}\cup\{\infty\}$ determines a
unique $\alpha_s\in1+5\mathbb Z_5$ by
\[
 v_5(\mathcal H_1(m)-\mathcal H_s(m))=1+v_5(m-\alpha_s)
 \qquad(m\ge1,\ 5\nmid m).
\]
We record the input for this characterization in
Section~\ref{sec:prior-inputs}. Put $x=\alpha_\infty$.
For $j\ge1$ define
\begin{align*}
 D_j&=\alpha_{j+5}-650\alpha_{j+3}+15625\alpha_{j+1},\\
 R_j^*&=D_{j+4}-(1+5^6)D_{j+2}+5^6D_j .
\end{align*}

\begin{introtheorem}\label{main:finite}
For every $j\ge1$,
\begin{align*}
 v_5(25\alpha_{j+1}-\alpha_{j+3}-24x)&=2j+2,\\
 D_j&\equiv14976x\pmod{5^{3j+6}}.
\end{align*}
Moreover for $i=2,3$ we have
\[
 2^{3-i}x\in\mathbb Z
 \quad\Longleftrightarrow\quad
 R_j^*\equiv0\pmod{5^{3j+12+i}}
 \quad\text{for all sufficiently large }j .
\]
\end{introtheorem}
See Theorems~\ref{thm:sharp-root-five} and~\ref{thm:three-extra-root}.
Indeed $R_j^*$ involves just the five indices $j+1,j+3,\ldots,j+9$.
Neither estimate in the first display assumes any eventual property
of the digits. The residues $-R_j^*/5^{3j+12}\bmod25$ encode the
digits with one step of delay by Theorem~\ref{thm:scalar-decoder}.

\subsection{Continuation and the arithmetic of a centre}
Set
\[
 \mathfrak G(T)=\sum_{j\ge1}\alpha_{j+1}T^j,\qquad
 C_b(T)=\prod_{i=0}^b(1-5^{2i}T^2)\quad(b\ge0).
\]
Let $\mathfrak B_3$ consist of series $\sum c_jT^j$ over
$\mathbb Q_5$ with $v_5(c_j)-3j\to+\infty$, equivalently series
converging throughout $|T|_5\le125$. On nonnegative integers define
$\theta_0(0)=0$ and $\theta_0(n)=n^3u(n-1)/u(n)$ for $n>0$.
Its continuous extension to $\mathbb Z_5$ is established in
Section~\ref{sec:normalized-scalar-five}. Put $(z_0,z_1)=(56,69)$ and
\[
 \mathfrak T_t(T)=\sum_{j\ge1}\theta_0(t+5^j z_{j\bmod2})T^j
 \qquad(t\in\mathbb Z_5).
\]
\begin{introtheorem}\label{main:continuation}
For $(y,\mathfrak F)=(x,\mathfrak G)$ and for every
$(y,\mathfrak F)=(t,\mathfrak T_t)$,
\begin{align*}
 y\in\mathbb Q
 &\quad\Longleftrightarrow\quad
 P\mathfrak F\in\mathfrak B_3\text{ for some }0\ne P\in\mathbb Q_5[T],\\
 y\in\mathbb Z
 &\quad\Longleftrightarrow\quad C_3\mathfrak F\in\mathfrak B_3 .
\end{align*}
For every ordinary integer $t$ and every $b\ge0$, the series
$C_b\mathfrak T_t$ converges on $|T|_5<5^{b+1}$.
\end{introtheorem}
These assertions follow from Theorems~\ref{thm:root-series}
and~\ref{thm:root-allscale}. The distinction between the two
series matters. The all-radius statement concerns $\mathfrak T_t$.
The cubic scale is forced by the exact fourth differences in
Theorem~\ref{thm:root-regularity-boundary}. Theorem~\ref{thm:ratio-nowhere}
rules out a third Taylor coefficient even at ordinary centres.

\paragraph{Scope and remaining questions.}
The joint preprint \cite{PublicLiu} already states the two congruences
of Liu, the height comparison and the exceptional roots at five. We use those arithmetic inputs and the integral transfer
described below. We do not count the height-one congruences or
the introduction of a Frobenius structure for $\zeta$
\cite{BlancoZeta} among the results of this article. Our questions
concern optimal recovery, exceptional multipliers and the converse
from analytic continuation to arithmetic. An infinite string can
pass some sparse tests without being an ordinary integer.
Theorems~\ref{thm:gap-class} and~\ref{thm:gap-density} classify
the admissible gaps and the additional frequency condition for gaps
at most three. Corollary~\ref{cor:gap-dimension} measures the
exceptional set. These examples concern arbitrary strings. Neither
they nor the $192$ digits in Theorem~\ref{thm:newton192} settle
whether $x$ belongs to $\mathbb Q$ or $\mathbb Z$.

\subsection{Proof strategy and dependencies}
Each power in a restricted series supplies one column of values
at the nodes. Determinants measure how many digits of a common
constant can be recovered in the presence of the other columns. For the root problem we instead pass
from a recurrence in the index to normalized local quotients,
expand through degree two and retain the next error digits.
A finite inverse turns a recurrence among these errors into
periodicity of digits. Reflection handles negative integers in
the converse. The dashed box records the arithmetic input.
Arrows indicate the main logical steps. Numerical certificates
are an application of the estimates and do not imply an eventual
digit condition.
\begin{center}
\begin{tikzpicture}[node distance=6mm and 4mm]
\node[liustep] (a) {Restricted expansion\\and prescribed precision};
\node[liustep,dashed,draw=citblue,right=of a] (b)
 {Transfer and roots\\Section~\ref{sec:prior-inputs}};
\node[liustep,right=of b] (c)
 {Index recurrence\\Section~\ref{sec:root-blocks}};
\node[result,below=of a] (d) {Optimal recovery\\Theorem~\ref{main:recover}};
\node[liustep,below=of b] (e) {Uniform expansion\\Theorem~\ref{thm:jet-uniform-five}};
\node[liustep,below=of c] (f) {Reflection\\Theorem~\ref{lem:signed-centres}};
\node[liustep,below=of d] (g) {Finite lift\\Theorem~\ref{thm:newton192}};
\node[result,below=of e] (h) {Five-root test\\Theorem~\ref{main:finite}};
\node[liustep,below=of f] (i) {Higher coefficients\\Theorem~\ref{thm:height-six}};
\node[liustep,below=of g] (j) {Gap classification\\Theorem~\ref{thm:gap-class}};
\node[liustep,below=of h] (k) {Digit recovery\\Theorem~\ref{thm:scalar-decoder}};
\node[result,below=of i] (l) {Continuation\\Theorem~\ref{main:continuation}};
\foreach \x/\y in {a/d,b/e,b/c,b/f,c/f,d/g,e/g,e/h,e/i,f/i,h/k,h/j,k/l,i/l}
 \draw[flow] (\x)--(\y);
\draw[flow,preaction={draw=white,line width=3pt,-}] (c)--(e);
\end{tikzpicture}
\end{center}

\section{Arithmetic input and notation}\label{sec:prior-inputs}
The transfer statements used here are recorded explicitly so that
their role in the proofs is unambiguous. Their proofs accompany
this article in the supporting text on Liu's two supercongruences.
References to that text concern the revised proofs. The public
version \cite{PublicLiu} identifies the preceding work.
The general recovery theorem requires none of these inputs.

\subsection{Height expansions and moments}
The Bernoulli numbers are defined by
$z/(e^z-1)=\sum_{n\ge0}B_nz^n/n!$. For $p\ge5$ put
$c_p=-4B_{p-3}/9$. The recurrence for $u$ in
\cite[\S1.1]{Gorodetsky2023} and the height-one congruence
\textup{(I.35)} are
\begin{align*}
 u(0)&=1,\qquad u(1)=3,\\
 (n+1)^3u(n+1)&=(2n+1)(9n^2+9n+3)u(n)+27n^3u(n-1),\\
 u(pn)&\equiv(1+p^3c_p n^3)u(n)\pmod{p^4}
 \qquad(n\ge1).
\end{align*}
With the summand
$T(n,k,\ell)=\binom nk^2\binom n\ell\binom k\ell\binom{k+\ell}n$
extended by zero outside the support, put
\begin{align*}
 \mathcal M(f)(n)&=\sum_{k,\ell}f(n,k,\ell)T(n,k,\ell),\\
 V(n)&=(u(n),\mathcal M(k)(n),\mathcal M(\ell)(n),
                   \mathcal M((y-k)^2)(n))^{\mathsf t},\\
 \Lambda(y)&=\operatorname{diag}(1,y,y,y^3),\qquad
 \mathcal B(n)=\Lambda(n)^{-1}V(n)\quad(n>0).
\end{align*}
The formal variable $y$ in a test is evaluated at $n$.
Write $e_i$ for coordinate columns numbered $0,\ldots,3$.
Lemma~\textup{I.15.11} and Proposition~\textup{I.15.13}
give an integral column $\mathcal B(n)$, restricted integral
matrices $G,P$ and row $R$ with $P$ invertible in the restricted
series ring, $P(0)=I$, $P\equiv I\bmod p$, such that, writing
$D=G(0)$,
\begin{align*}
 \mathcal B(pn)&=G(n)\mathcal B(n),\\
 \mathcal B(mp^j)&=P(mp^j)^{-1}D^jP(m)\mathcal B(m),\\
 u(pn)-u(n)&=(pn)^3\{c_pu(n)+pR(n)\mathcal B(n)\}.
\end{align*}
The first three rows of $D$ are identity rows, $D^2=I$, and
with $\chi_p=(\frac{-3}{p})$ the Legendre symbol and
$b=3(1-\chi_p)/2$ the last row reduces to
$(-b,4b/3,0,\chi_p)$ modulo $p$. In particular $D_{33}=\chi_p$
since $D_{33}^2=1$. The exact last row is determined in
Theorem~\ref{lem:signed-centres}.

For $m\ge1$ define the coefficients $\gamma_i^\pm(m)$ by
\[
 \sum_{i\ge0}\gamma_i^\pm(m)z^i
 =e_0^{\mathsf t}P(mz)^{-1}\frac{I\pm D}{2}P(m)\mathcal B(m).
\]
Thus $u(mp^j)=\sum_{i\ge0}(\gamma_i^+(m)+(-1)^j\gamma_i^-(m))p^{ij}$.
The minus series vanishes through degree three, the plus series
has zero coefficients in degrees one and two and its cubic
coefficient belongs to $p^3\Zp$. In both series the coefficients
in degrees at least four belong to $p^4\Zp$. For $A_\delta$
the same bounds hold with no minus term. The corresponding
references are Theorem~\textup{I.15.5},
Corollary~\textup{I.15.18} and Theorem~\textup{I.15.19}.
For either $L$, $t=v_p(m)$ and $1\le r<s\le\infty$, the input is
\[
 H_{L,p,r}(m)\in p^{3t}\Zp,\qquad
 H_{L,p,r}(m)-H_{L,p,s}(m)\in p^{r+4t}\Zp .
\]

\subsection{Digits and normalized ratios}
For each $0\le a<p$, Lemma~\textup{I.15.8} gives a restricted
integral matrix $M_a$ with
\[
 V(py+a)=M_a(y)V(y),\qquad
 M_a(y)\equiv V(a)e_0^{\mathsf t}\pmod p
\]
for nonnegative integer $y$, the congruence holding coefficientwise.
At $p=5$ the initial values of $u$ modulo five are $1,3,2,4,4$.
The first coordinate yields $u(5y+a)\equiv u(y)u(a)\bmod5$,
so every value is a unit by induction. Put
\[
 \begin{gathered}
 E_{r,s}(m)=p^{-r}(\mathcal H_r(m)-\mathcal H_s(m))\qquad(1\le r<s),\\
 X(m)=V(m)/u(m),\qquad Y_s(m)=E_{1,s}(m)/u(m)
 \end{gathered}
\]
with the ratios taken at $p=5$. Include $Y_1=0$.
Proposition~\textup{I.15.15} gives integral $1$-Lipschitz
extensions of $X$, $\mathcal H_r/u$ and $E_{r,s}/u$ to $\mathbb Z_5$.
This means that inputs congruent modulo $5^b$ have outputs congruent
modulo $5^b$ for all $b\ge1$. These assertions concern ratios.
No continuous extension of $u$ by itself is used.

More precisely, for $\epsilon\in\{0,1\}$ set
\[
 \mathcal K_\epsilon(z,y)=R(yz)P(yz)^{-1}D^\epsilon P(y)
                     \operatorname{diag}(y^3,y^2,y^2,1).
\]
Multiplying the transfer formula by $m^3$ gives, for $j\ge0$,
\[
 \mathcal H_{j+1}(m)=c_p m^3u(mp^j)+
               p\mathcal K_{j\bmod2}(p^j,m)V(m).
\]
The two constant rows at $z=0$ agree after evaluation on $V(m)$
by convergence along both parities, since
$u(mp^{j+1})-u(mp^j)\in p^{3j+3}\Zp$. The digit law
\textup{(I.84)} reads
$E_{r,s}(a+py)\equiv u(y)E_{r,s}(a)\bmod p$.
For $p=5$, $s>r\ge2$, the reduction of $E_{r,s}(1)$ equals
$(-1)^{r+1}$, from $E_{2,3}(1)\equiv-1$, $E_{3,4}(1)\equiv1$
and parity invariance in Proposition~\textup{I.15.15}.

On $1+5\mathbb Z_5$ we use the following consequences of
\textup{(I.88)}, Theorem~\textup{I.15.16} and
Corollary~\textup{I.15.20}. For $s\ge2$,
\[
 Y_s(m)-Y_s(n)-2(m-n)\in5(m-n)\mathbb Z_5,\qquad Y_s(1)\in5\mathbb Z_5 .
\]
They hold also for $Y_\infty$ by the uniform bound
$Y_s-Y_{s'}\in5^{s-1}\mathbb Z_5$ pointwise for $s'>s$.
Each zero $\alpha_s$ on this disc is unique. Indeed, the displayed
slope gives an isometry, and if $Y_s(m)\equiv0\bmod 5^b$ then
\[
 \frac{Y_s(m+5^be)}{5^b}\equiv
 \frac{Y_s(m)}{5^b}+2e\pmod5 .
\]
Exactly one digit $e$ lifts the zero. Starting at $1$ modulo five
gives a convergent sequence of lifts, whose limit is a zero by
continuity. For positive $m$, $t=v_5(m)$ and $r<s\le\infty$ the
full valuation law is
\[
 v_5(\mathcal H_r(m)-\mathcal H_s(m))=
 \begin{cases}
 r+4t,&r+t\ge2,\\
 1+v_5(m-\alpha_s),&r=1,\ t=0 .
 \end{cases}
\]
The initial root residues from Theorem~\textup{I.15.16} are
$\alpha_2\equiv16\bmod25$ and $\alpha_s\equiv21\bmod25$
for $s\ge3$ including the limit. For $2\le s<s'\le\infty$ the
distance law $v_5(\alpha_s-\alpha_{s'})=s-1$ follows by applying
the comparison at heights $s,s'$ to
$Y_s-Y_{s'}$ at positive integers tending to $\alpha_s$, then
using the isometry of $Y_{s'}$.

\subsection{Weights in the finite calculations}
The factorial unit used below is
\[
 \mathcal U_p(z)=\frac{(pz)!}{(p!)^z z!}
 =\prod_{b=0}^{z-1}\prod_{w=1}^{p-1}(1+pb/w)\qquad(z\ge0).
\]
Its extension to $\Zp$ is by the binomial series in the proof of
Lemma~\textup{I.15.2}. For $p=5$ the coefficient of $\binom zj$
has valuation at least $4j/5$. We recall the exact weight from
\textup{(I.67)} since it fixes the digit convention for
the finite checks.
For $0\le r,s<p$ use the signed representatives
\[
 (t,v)=\begin{cases}(r,s),&r+s<p+a,\\
                     (r-p,s),&r+s\ge p+a.
       \end{cases}
\]
Write the fine arguments as $(py+a,pk+t,p\ell+v)$. To each
factorial in the binomial product associate its coarse argument
$F$, its shift $h$ and its multiplicity $\epsilon$ as follows:
\begin{equation}
\begin{array}{c|rrrrrrrr}
 F & y & k+\ell & k & y-k & \ell & y-\ell & k-\ell & k+\ell-y\\
 h & a & t+v & t & a-t & v & a-v & t-v & t+v-a\\
 \epsilon& 2 & 1 & -1 & -2 & -2 & -1 & -1 & -1
\end{array}
\end{equation}
All numerator shifts are nonnegative. Each denominator shift is at
most $p-1$. In the second case $r+s\ge p+a$ implies $r\ge a+1$,
so even $a-t=a+p-r$ satisfies this bound.
Consequently, nonnegativity of the fine factorial arguments forces
nonnegativity of all the coarse arguments. Conversely a fine argument
$pF+h<0$ above a valid coarse point can only belong to a denominator.

Since $\sum\epsilon F=0$, the factor $(p!)^{\sum\epsilon F}$ cancels.
Thus the fine summand is the coarse summand times
\begin{equation}
 D_{a,t,v}(y,k,\ell)=
 \prod_{(F,h,\epsilon)}\left[
 \mathcal U_p(F)^\epsilon
 \begin{cases}
 \displaystyle\prod_{b=1}^{h}(pF+b)^\epsilon,&h\ge0,\\[2pt]
 \displaystyle\prod_{b=h+1}^{0}(pF+b)^{-\epsilon},&h<0 .
 \end{cases}\right].
\end{equation}
In the negative-shift case the product contains zero whenever
$pF+h<0$. This gives the required extension by zero, even for
$h<-p$. Negative exponents in the first case only occur for $h<p$.

\section{Extrapolation from short progressions of heights}\label{sec:alpha-extrapolation}
We give a formula that computes the limiting defect without taking
the last height as large as the target precision. We state its
coefficient hypotheses explicitly to permit other applications.

\begin{theorem}\label{thm:alpha-extrapolation}
Let $p\ge5$ be prime, and let $A$ be an integer sequence. Suppose
that for $p\nmid m_0$, $m_0\ge1$, one has
\[
 A(m_0p^j)=c_0+c_3p^{3j}
    +\sum_{i\ge1}\big(c_{3+i}^++(-1)^j c_{3+i}^-\big)p^{(3+i)j}
    \qquad(j\ge0)
\]
where the coefficients depend on $m_0$, $c_3\in p^3\Zp$,
$c_{3+i}^\pm\in p^4\Zp$, and $c_{3+i}^\pm\to0$.
For $t\ge0$ write $m=p^t m_0$, $H_r(m)=(A(mp^r)-A(mp^{r-1}))/p^{3r}$ for $r\ge1$. The limit $H_{A,p,\infty}(m)=\lim_{r\to\infty} H_r(m)$ exists.
For $k\ge0$ and a positive even integer $h$, set
\[
 P_{k,h}(X)=\prod_{i=1}^k\frac{X-p^{hi}}{1-p^{hi}}
     =\sum_{j=0}^k w_jX^j.
\]
If all $c^-_{3+i}$ vanish, any positive integer $h$ is allowed.
Then
\begin{equation}\label{eq:alpha-extrap}
 \sum_{j=0}^k w_jH_{r+hj}(m)
     \equiv H_{A,p,\infty}(m)
     \pmod {p^{\,r+4t+k(r+t-1)+hk(k+1)/2}}.
\end{equation}
For $r+t\ge2$, equality of the error valuation with the displayed
exponent holds precisely when
\[
 (p^{k+4}-1)c_{k+4}^+
   -(-1)^{r+t-1}(p^{k+4}+1)c_{k+4}^-\not\equiv0\pmod {p^5}.
\]
\end{theorem}
\begin{proof}
Put $b=r+t-1$, and define
\[
 d_i=p^{-3}\big((p^{3+i}-1)c_{3+i}^+
             -(-1)^b(p^{3+i}+1)c_{3+i}^-\big)\in p\Zp .
\]
As $b+hj$ has fixed parity whenever the sign matters,
subtraction of the two consecutive terms and division by
$p^{3(r+hj)}$ give
\[
 H_{r+hj}(m)=p^{3t}\left((1-p^{-3})c_3+
        \sum_{i\ge1}d_i p^{bi}(p^{hi})^j\right).
\]
The constant part is the limit, since for either parity the tail
has valuation at least $1+b+hj$ before scaling by $p^{3t}$.
Now $P_{k,h}(1)=1$, and $P_{k,h}(p^{hi})=0$ for $1\le i\le k$.
For $i>k$, each numerator with index $l$ factors as
$p^{hl}(p^{h(i-l)}-1)$ and the denominator is a unit. Hence
\[
 v_p(P_{k,h}(p^{hi}))=h\sum_{l=1}^k l=hk(k+1)/2 .
\]
The remaining summands therefore have valuations at least
$3t+1+bi+hk(k+1)/2$. Taking $i=k+1$ gives
\eqref{eq:alpha-extrap}. If $b>0$, all $i>k+1$ have strictly higher
valuation than this bound. The term $i=k+1$ attains it if and only
if $v_p(d_{k+1})=1$, proving the last assertion.
\end{proof}

For $A=A_\delta$ the unsigned expansion following
Theorem~\textup{I.15.5} supplies all the hypotheses, so
$h$ may be any positive integer. For $A=A_\zeta$ the hypotheses
follow from Corollary~\textup{I.15.18} and the vanishing below
degree four used in Theorem~\textup{I.15.19}. In this second case
every positive integer $h$ is again admissible for $p\equiv1\pmod6$.
Indeed quadratic reciprocity gives
$\left(\frac{-3}{p}\right)=\left(\frac p3\right)=1$, since the
sign in interchanging $3$ and $p$ cancels the factor
$\left(\frac{-1}{p}\right)$. Thus $D=G(0)\equiv I\pmod p$
by Lemma~\textup{I.15.11}. As $D^2=I$ by Lemma~\textup{I.15.12},
the matrix $(D-I)(D+I)$ is zero and $D+I$ is invertible over
$\Zp$ because it reduces to $2I$. Hence $D=I$. In
Proposition~\textup{I.15.13} the factor $D^j$ disappears and
the projection $(I-D)/2$ defining the signed series is zero.

For $h=2$, $t=0$ and $r=1$
the precision exponent is $1+k(k+1)$. Thus $O(\sqrt B)$ heights
suffice for a target modulus $p^B$. In the unsigned cases $h=1$
gives exponent $1+k(k+1)/2$ from the consecutive heights $1,\ldots,k+1$.
This gain concerns the number
of heights. To compute all the normalized terms to this precision
from values of $A$, working modulo $p^{B+3(1+hk)}$ suffices when $r=1$, since the largest normalization is division by $p^{3(1+hk)}$.

\subsection{Arbitrary sampling heights and the best uniform precision}
The preceding estimate has a version for any finite set of heights.

\begin{theorem}\label{thm:optimal-heights}
Under the hypotheses of Theorem~\ref{thm:alpha-extrapolation},
let $I$ be a finite nonempty set of positive heights.
Put $x_r=p^{r+t-1}$ and $S(J)=\sum_{r\in J}(r+t-1)$.
In the unsigned case take $J=I$. In the general signed case
partition $I$ according to the parity of $r+t-1$ and take a
nonempty class $J$ maximizing $S(J)$. Then
\begin{equation}\label{eq:optimal-heights}
 H_{A,p,\infty}(m)\equiv
 \sum_{r\in J} H_r(m)
    \prod_{\substack{s\in J\\s\ne r}}\frac{x_s}{x_s-x_r}
 \pmod{p^{\,1+3t+S(J)}}.
\end{equation}
All weights are $p$-integral. For fixed $p,m,I$, no rule using
only the values $H_r(m)$ for $r\in I$ guarantees one more digit
on the whole corresponding class of integer sequences.
\end{theorem}
\begin{proof}
Divide the defects by $p^{3t}$. At the nodes $x_r$ of parity
$\epsilon=(r+t-1)\bmod2$ the results equal $F_\epsilon(x_r)$, where
\[
 F_\epsilon(X)=(1-p^{-3})c_3+
 \sum_{i\ge1}\frac{(p^{3+i}-1)c_{3+i}^+
   -(-1)^\epsilon(p^{3+i}+1)c_{3+i}^-}{p^3}X^i .
\]
The series are restricted, the nonconstant coefficients are
in $p\Zp$, and their common value at zero is the scaled limit.
In the unsigned case the two series coincide.
Each factor in the weight at $r$ has valuation
$v_p(x_s)-\min(v_p(x_s),v_p(x_r))\ge0$.
Divide a monomial $X^i$ by the monic polynomial
$Q(X)=\prod_{r\in J}(X-x_r)$. Both quotient and remainder
are integral. The remainder agrees at the nodes, so its value
at zero is the displayed weighted sum by Lagrange interpolation.
Its difference from the monomial at zero is divisible by
$Q(0)$, of valuation $S(J)$. Constants are reproduced exactly.
Multiplying every other error by a coefficient in $p\Zp$,
passing to the limit of the truncations and restoring $p^{3t}$
proves \eqref{eq:optimal-heights}.

For sharpness put $T=S(J)$ and write $I_\epsilon$ for each
parity class, using $I_\epsilon=I$ for both in the unsigned case.
Consider the polynomials
\[
 F_\epsilon(X)=(-1)^{|I_\epsilon|}
 p^{\,1+T-S(I_\epsilon)}
 \prod_{r\in I_\epsilon}(X-x_r).
\]
Their common constant is $p^{1+T}$ and all their coefficients
are multiples of $p$, including for an empty class.
Write $f_{\epsilon,i}=[X^i]F_\epsilon$. The explicit choices
\begin{align*}
 c_3&=p^3 p^{1+T}/(p^3-1),\\
 c_{3+i}^+&=\frac{p^3(f_{0,i}+f_{1,i})}{2(p^{3+i}-1)},&
 c_{3+i}^-&=\frac{p^3(f_{1,i}-f_{0,i})}{2(p^{3+i}+1)}
 \qquad(i\ge1)
\end{align*}
realize these polynomials and obey the required divisibilities.
The minus coefficients vanish in the unsigned case. Set $c_0=0$
and multiply all coefficients by a common positive denominator
prime to $p$. Define $A(m_0p^j)$ by the resulting finite expansion
on the prescribed unit part $m_0=m/p^t$, setting $A$ equal to zero
elsewhere. This integer sequence has all sampled defects zero,
exactly as for the zero sequence, whereas its limiting defect has
valuation $1+3t+T$. Hence the data do not determine the next digit.
\end{proof}

This optimality is for the stated coefficient class. The specific
sequences may have extra cancellations. For $J=\{r,r+h,\ldots,r+kh\}$
of one parity, or with no parity restriction in the unsigned case,
the exponent becomes
\[
 1+3t+(k+1)(r+t-1)+hk(k+1)/2
 =r+4t+k(r+t-1)+hk(k+1)/2.
\]
The weights agree with those in Theorem~\ref{thm:alpha-extrapolation}.
Their generating polynomial has value one at $1$ and zeros at
$p^{hi}$ for $1\le i\le k$ by exact interpolation of $X^i$.

\subsection{Periodic coefficients and heterogeneous input precision}
We allow any prime, an arbitrary order of normalization and any
period. The observations can have different precisions, including
exact observations. In particular, the best choice of samples can
omit heights even within a single residue class.

\begin{theorem}\label{thm:periodic-minimax}
Let $p$ be prime and $d,a,q\ge1$ integers. Suppose that an integer
sequence $A$ satisfies, for every positive $m_0$ prime to $p$,
\begin{equation}\label{eq:periodic-ray}
 A(m_0p^j)=c_0+c_d p^{dj}+
 \sum_{i\ge1} C_{i,[j]}p^{(d+i)j}\qquad(j\ge0),
\end{equation}
where $[j]$ is the class modulo $q$, the coefficients may depend
on $m_0$, $c_0\in\Zp$, $c_d\in p^d\Zp$ and
$C_{i,h}\in p^{d+a}\Zp$ tend to zero as $i\to\infty$ for each $h$.
Fix $m=p^t m_0$ with $t\ge0$, and set
\[
 F_r=p^{-dt}\frac{A(mp^r)-A(mp^{r-1})}{p^{dr}},
 \qquad b_r=r+t-1,\qquad x_r=p^{b_r}\qquad(r\ge1).
\]
Let $I$ be a nonempty finite set of positive heights. For $r\in I$
we receive $F_r$ modulo $p^{N_r}$ with
$N_r\in\mathbb Z_{\ge1}\cup\{\infty\}$, where precision $\infty$
means equality. Write $I_h=\{r\in I:[b_r]=h\}$. The largest
exponent to which the data determine $\lim_r F_r$ uniformly over
the entire class is
\begin{align}
 E&=\max_{h:I_h\ne\varnothing}\ 
     \max_{\varnothing\ne J\subseteq I_h} E(J),\label{eq:periodic-exponent}\\
 E(J)&=\min\left\{a+\sum_{r\in J} b_r,\
   \min_{r\in J}\left(N_r+\sum_{\substack{s\in J\\s>r}}(b_s-b_r)\right)\right\}.
 \nonumber
\end{align}
Both an optimal set $J$ and $E$ are computable in $O(|I|^2)$
integer additions and comparisons after sorting, allowing a symbol
for infinity. The unscaled defects $p^{dt}F_r$ give exponent $dt+E$
for their limit when supplied to precisions $dt+N_r$.
\end{theorem}

\begin{proof}
\emph{The interpolation bound.}
Since $mp^{r-1}=m_0p^{b_r}$ and $dt+dr=d(b_r+1)$, subtraction gives
\begin{align*}
 F_r&=C+\sum_{i\ge1}f_{i,[b_r]}x_r^i,\qquad C=(1-p^{-d})c_d,\\
 f_{i,h}&=p^{-d}(p^{d+i}C_{i,h+1}-C_{i,h})\in p^a\Zp .
\end{align*}
These series converge even if $x_r=1$ because $f_{i,h}\to0$.
The tail has valuation at least $a+b_r$, so the limit is $C$.
For nonempty $J\subseteq I_h$ the weight of $r$ in interpolation
at zero is
\[
 W_r=\prod_{s\in J\setminus\{r\}}\frac{x_s}{x_s-x_r},\qquad
 v_p(W_r)=\sum_{\substack{s\in J\\s>r}}(b_s-b_r),
\]
since $x_s-x_r$ has valuation $\min(b_s,b_r)$. Replacing each
$F_r$ by an allowed representative thus costs no more precision
than indicated by the second entry in the minimum. To bound the
error with exact inputs write
$X^i=Q_J(X)U_i(X)+R_i(X)$ with
$Q_J=\prod_{r\in J}(X-x_r)$, $\deg R_i<|J|$. Monic division is
integral and $\sum W_rx_r^i=R_i(0)$, so for $i\ge1$ this sum is
$-Q_J(0)U_i(0)$. Its valuation is at least $\sum_{r\in J} b_r$.
The constant is reproduced, and multiplication by $f_{i,h}$ and
convergence now give the first entry. This proves attainability.

\emph{An obstruction from one residue class.}
Fix $S=I_h\ne\varnothing$, $n=|S|$. In $\Zp^S$ let $\Lambda_S$
be the submodule generated by
\[
 p^{N_r}e_r\quad(N_r<\infty),\qquad
 p^a(x_r^i)_{r\in S}\quad(1\le i\le n),
\]
where $e_r$ is the coordinate vector. The last $n$ columns have
nonzero determinant by the Vandermonde formula and $x_r\ne0$.
For $J\subseteq S$ write
\[
 U_S(J)=\sum_{r\in S\setminus J}N_r,\qquad
 V_S(J)=\sum_{\substack{r,s\in J\\r<s}} b_r .
\]
The least valuation $D$ of a maximal minor of the generator matrix,
and its counterpart $D'$ on adjoining the column
$\mathbf1=(1)_{r\in S}$, are
\begin{align*}
 D&=\min_{J\subseteq S}\kappa(J),&
 \kappa(J)&=U_S(J)+a|J|+\sum_{r\in J} b_r+V_S(J),\\
 D'&=\min\left(D,\min_{\varnothing\ne J\subseteq S}\kappa_0(J)\right),&
 \kappa_0(J)&=U_S(J)+a(|J|-1)+V_S(J).
\end{align*}
Indeed, expand along the selected coordinate columns, leaving
rows $J$. The remaining determinant in the node variables is
alternating, hence divisible over the integers by the Vandermonde
product. Each difference divides by substitution of equal variables
and the distinct linear factors are pairwise nonassociate primes.
The product has valuation $V_S(J)$. Without $\mathbf1$ each row
also has a factor $x_r$ before taking the alternating determinant.
The powers $1,\ldots,|J|$ without the added column, or
$0,\ldots,|J|-1$ with it, attain the bounds. The empty minor
is one, and a required but unavailable coordinate column contributes
infinite cost.

To see the meaning of $D-D'$, reduce either matrix by invertible
integral row and column operations. An entry of least valuation
divides all others, so after moving it to the upper left we can
clear its column and row and repeat on the remaining rectangle.
These operations preserve the ideal of maximal minors by
multilinearity and invertibility. On the resulting diagonal matrix
the index of the generated submodule is $p$ raised to the sum of
the diagonal valuations. Consequently
\[
 [\Lambda_S+\Zp\mathbf1:\Lambda_S]=p^{D-D'} .
\]
The quotient is cyclic, generated by the class of $\mathbf1$.
Thus $T_S=D-D'$ is the least $k\ge0$ for which
$p^k\mathbf1\in\Lambda_S$. It is positive since $\Lambda_S$
reduces to zero modulo $p$.

Choose $J$ realizing $D'=\kappa_0(J)$. Then
\begin{align*}
 \kappa(J)-\kappa_0(J)&=a+\sum_{r\in J}b_r,\\
 \kappa(J\setminus\{r\})-\kappa_0(J)
 &= N_r+\sum_{s\in J\setminus\{r\}}b_s
     -\sum_{s\in J\setminus\{r\}}\min(b_r,b_s)\\
 &=N_r+\sum_{\substack{s\in J\\s>r}}(b_s-b_r).
\end{align*}
If $N_r=\infty$ the second line just gives no bound. All these
differences are at least $D-D'$, whence $E(J)\ge T_S$.

\emph{Simultaneous realization by integers.}
Set $T=\max_S T_S$ over the nonempty classes. The representations
of $p^T\mathbf1$ in the modules can be taken over
$\mathbb Z_{(p)}=\mathbb Q\cap\Zp$. Indeed the elimination above
starts with integer matrices and uses only division by pivots
dividing the entries being cleared. The transformed right hand side
is rational, and its quotient by each corresponding pivot is in
$\Zp$ by membership. Undoing the column operations preserves
rationality and $p$-integrality. Taking negatives of the coefficients
of the power columns and including their $p^a$ factors produces
polynomials
\[
 \mathcal F_h(X)=p^T+\sum_{i\ge1} f_{i,h} X^i,\qquad
 f_{i,h}\in p^a\mathbb Z_{(p)},\qquad \mathcal F_h(x_r)\in p^{N_r}\Zp
 \quad(r\in I_h).
\]
Here $p^\infty\Zp=\{0\}$ and for an empty class take just $p^T$.
Put $c_0=0$, $c_d=p^{d+T}/(p^d-1)$ and, with $w=p^{d+i}$, set
\[
 C_{i,h}=-\frac{p^d}{1-w^q}
               \sum_{\ell=0}^{q-1}w^\ell f_{i,h+\ell}.
\]
The denominator is a unit for every prime, including primes dividing
$q$. Subtraction gives
$wC_{i,h+1}-C_{i,h}=p^d(f_{i,h}-w^q f_{i,h+q})/(1-w^q)=p^d f_{i,h}$.
Thus the polynomials are realized and each $C_{i,h}$ has the
required divisibility. Only finitely many coefficients are nonzero.
Multiply them all, including $c_d$, by a common positive denominator
prime to $p$ and use \eqref{eq:periodic-ray} on this ray, setting
the sequence to zero elsewhere. The resulting integer sequence
agrees with the zero sequence on every supplied residue, while
its scaled limit has valuation $T$. No rule can guarantee $T+1$
digits. As $T\le E$ and $E$ is attainable, equality follows.

\emph{Optimization.}
Process each $S$ in decreasing order of $b_r$. Maintain the two
minimum costs after selecting $k$ of the processed indices, starting
with cost zero at $k=0$ and infinity elsewhere. Omitting $r$ adds
$N_r$ at unchanged $k$. Selecting it moves from $k$ to $k+1$
and adds $a+(k+1)b_r$ for $\kappa$ or $a+kb_r$ for $\kappa_0$ before
subtracting the single $a$ at the end. Indeed, the $k$ larger
selected indices each contribute $b_r$ in $V$. Retain the smaller
cost at each destination, recording the predecessor. Minimize the
first table over all $k$, the second over $k\ge1$ with the stated
subtraction. For a class maximizing $T_S$, tracing back a minimizer
of the second table gives an optimal $J$ by the inequalities above.
There are $O(\sum_S |S|^2)$ updates, and one can compute all
multiples $kb_r$ by repeated addition within this bound. Multiplication
by $p^{dt}$ shifts all input and output precisions by $dt$.
\end{proof}

For instance, take $a=t=1$, $q=1$, heights $1,3$ and precisions
$3,5$. Each height alone yields respectively two and four digits.
Together they give $\min(1+1+3,3+2,5)=5$ digits. For exact inputs,
$d=3$, $a=1$ and $q=1,2$, the result recovers
Theorem~\ref{thm:optimal-heights} at $p\ge5$. In the two-class case
the two coefficients are $c_{3+i}^+\pm c_{3+i}^-$, and their
half-sum and half-difference are integral since $2$ is a unit.

\section{A finite certificate and an exact digit criterion for the limiting root}
\label{sec:alpha-digits}
We now specialize to $A=A_\zeta$ and $p=5$. For $b\ge1$ write $a_b$
for the least nonnegative representative of $\alpha_\infty$ modulo
$5^b$. In particular $a_1=1$. For $m\equiv1\pmod 5$, put
\[
 Y(m)=\frac{\mathcal H_1(m)-\mathcal H_\infty(m)}{5u(m)} .
\]
The values $u(m)$ are units by the digit argument in
Theorem~\textup{I.15.16}.
For every $b\ge1$ the next digit is given by
\begin{equation}\label{eq:alpha-digit}
 a_{b+1}=a_b+5^b d_b,\qquad
 0\le d_b<5,\qquad
 d_b\equiv -\frac{Y(a_b)}{2\cdot5^b}\pmod5 .
\end{equation}
Indeed the expansion following \textup{(I.88)} gives
\[
 Y_s(m)-Y_s(n)-2(m-n)\in5(m-n)\mathbb Z_5
 \qquad (m,n\equiv1\bmod5).
\]
For fixed positive $m,n$ this inclusion passes to the limit
as $s\to\infty$ because the ideal is closed. By
Corollary~\textup{I.15.20}, $Y(a_b)\equiv0\pmod{5^b}$, and
the unique digit solving
$Y(a_b+5^bd_b)\equiv0\pmod{5^{b+1}}$
is exactly \eqref{eq:alpha-digit}.

For clarity we describe an evaluation of the finite sums in
\eqref{eq:alpha-extrap} that avoids any matrix inversion over a
residue ring. Fix a working precision $5^E$, and put
$D=\lfloor(5E-1)/4\rfloor$. We use functions in any finite
number of integer variables with convergent binomial expansions
\[
 f(\mathbf x)=\sum_{\mathbf j\ge0} f_{\mathbf j}
      \prod_i\binom{x_i}{j_i},\qquad
 v_5(f_{\mathbf j})\ge4|\mathbf j|/5 .
\]
This class is closed under sums, products, and substitution of
integral affine forms. Indeed a product or such a substitution
takes a binomial polynomial of total degree at most $d$ to an
integer-valued polynomial of degree at most the sum of the input
degrees, or at most $d$ under substitution. Its binomial
coefficients are integral by iterated forward differences at zero.
Taking limits is legitimate since terms of total degree greater
than $D$ vanish modulo $5^E$ on all integer arguments, including
negative ones. By the proof of Lemma~\textup{I.15.2}, $\mathcal U_5$
belongs to this class. Also $\mathcal U_5-1$ takes values divisible
by five, so the geometric series gives the reciprocal in the same
class. More explicitly, the binomial coefficients of
$(1-\mathcal U_5)^j$ are divisible by $5^j$ by finite differences.
The shifted factor products in \textup{(I.67)} satisfy
the same bound by expansion in monomials with coefficient
valuations at least their degrees.

Starting with $f=1$ and index $n=5y+a$, replace $n$ by $y$ and
$f$ by
\[
 f_{\mathrm{new}}(k,\ell)=\sum_{t,v}
 D_{a,t,v}(y,k,\ell)f(5k+t,5\ell+v),
\]
using the representatives in Lemma~\textup{I.15.8}.
This leaves the weighted sum unchanged by \textup{(I.67)}
and preserves the class just described. At each step it suffices
to store its values on $0\le k,\ell\le D$. To evaluate it at
integers $x,z$ use
\[
 f(x,z)\equiv\sum_{i,j=0}^D f(i,j) L_i(x)L_j(z)\pmod{5^E},
 \qquad L_i(x)=(-1)^{D-i}\binom xi\binom{x-i-1}{D-i}.
\]
Indeed the $L_i$ are the degree-$D$ Lagrange basis polynomials
on the grid and take integer values. Interpolation is exact on
the retained binomial polynomials, so all discarded multiples of
$5^E$ remain zero in this formula. When $n\le D$ the ordinary
binomial sum with the current test finishes the calculation.
For a linear combination $\sum_j c_j u(5^j m)$ one can start at
the largest index with constant test $c_j$ and add the next
coefficient to the test after each zero digit until index $m$
is reached. Linearity proves the same evaluation rule.

\begin{corollary}[Finite exclusions for the limiting root]\label{cor:alpha-exclusions}
Put $M=317422269995367384171$ and $A_*=18943873762304937696671$.
Then
\[
 v_5(\alpha_\infty-M)=31,\qquad \alpha_\infty\equiv A_*\pmod {5^{32}} .
\]
Thus $\mathcal H_1(m)\ne\mathcal H_\infty(m)$ for every positive
integer $m<A_*$. If $\alpha_\infty=x/y$ is rational in lowest
terms, then $\max(|x|,|y|)\ge152538233017$.
\end{corollary}
\begin{proof}
For a reproducible one-point certificate, take $m=M$ and
$h=2$, $k=5$ in \eqref{eq:alpha-extrap}. Write
$\prod_{i=1}^5(X-5^{2i})=\sum_{j=0}^5 A_jX^j$ and
$B=\sum_{j=0}^5 A_j$. For $r=1,2,3$ set $J=r+10$ and form the integer
\begin{align*}
 N_r(m)={}& B\,5^{3(J-1)}\big(u(5m)-u(m)\big)\\
 &-\sum_{j=0}^5 A_j5^{3(J-r-2j)}
       \big(u(5^{r+2j}m)-u(5^{r+2j-1}m)\big).
\end{align*}
The grid recurrence above gives the following residues. Here
$B$ is a unit, so the last column specifies $N_r(M)$ modulo $5^E$.
\[
\begin{array}{c|rrrr|r}
 r&J&b&E=b+3J&D&5^{-3J}B^{-1}N_r(M)\bmod5^b\\\hline
 1&11&31&64&79&0\\
 2&12&31&67&83&0\\
 2&12&37&73&91&1580\cdot5^{31}
\end{array}
\]
For example, for the first row initialize the test at $5^{11}M$
to $-A_5=-1$. After descending to $5^{10}M$, add $A_5=1$.
Continue with the coefficients of $N_r$ as displayed above.
The command \texttt{python alpha\_lift.py certificate}
reproduces the table. The exponents in \eqref{eq:alpha-extrap} are
$31$ and $37$ for $r=1$ and $2$, respectively. The last line gives
\[
 \mathcal H_1(M)-\mathcal H_\infty(M)
 \equiv316\cdot5^{32}\pmod{5^{37}}.
\]
Corollary~\textup{I.15.20} gives $v_5(\alpha_\infty-M)=31$ and
$0<M<5^{31}$ gives $a_{31}=M$. Multiplying the one-digit
values $1,3,2,4,4$ along the base-five expansion of $M$ gives
$u(M)\equiv3\pmod5$. Formula~\eqref{eq:alpha-digit} gives
$d_{31}\equiv-316/(2\cdot3)\equiv4\pmod5$, so
$a_{32}=M+4\cdot5^{31}=A_*$. By Corollary~\textup{I.15.20},
every positive integer solution is a unit and must reduce to $A_*$
modulo $5^{32}$. This proves the integer exclusion.

For the rational bound write $q=5^{32}$ and let
\[
 (a,b)=(149600644825,20404082700),\qquad
 (c,d)=(-22703610468,152538233017).
\]
Direct multiplication gives
\[
 bA_*-a=16601438747q,\quad dA_*-c=124110168011q,\quad ad-bc=q .
\]
A reduced rational candidate $x/y$ has $5\nmid y$ and
$x\equiv A_*y\pmod q$. Consequently
$\lambda=(dx-cy)/q$ and $\mu=(ay-bx)/q$ are integers, with
$(x,y)=\lambda(a,b)+\mu(c,d)$. If $\max(|x|,|y|)<d$, both
coefficients have absolute value at most one because
$(d-c)d<2q$ and $(a+b)d<2q$. If $\mu=0$ then $5\mid y$.
If $\mu\ne0$ and $\lambda=0$, then $|y|=d$.
Equal nonzero signs give $|y|=b+d$ and opposite signs give
$|x|=a-c>d$. This exhausts all cases.
\end{proof}

\begin{remark}\label{old:optimal}
The recurrence \eqref{eq:alpha-digit} reduces the remaining question
to nonvanishing of $d_b$ for infinitely many $b$. Indeed an ordinary
positive integer has an eventually zero base-five expansion, and
an eventually zero expansion here yields an ordinary integer at least
one because $a_1=1$. The finite certificate excludes bounded candidates
but leaves the infinite condition open.
\end{remark}

A second implementation, \texttt{alpha\_crosscheck.py}, checks the
residue directly at $A_*$ with $r=3$, $h=2$, $k=5$. Here
$3+2\cdot5+5\cdot6=43\ge33$. It computes $N_3(A_*)\equiv0$
modulo $5^{72}$, with $J=13$ in the same definition of $N_r$,
so that $\mathcal H_1(A_*)\equiv\mathcal H_\infty(A_*)$ modulo
$5^{33}$. This calculation uses the translated nodes $-44,\ldots,45$
on both axes and shifts the larger residue down by five whenever
the sum of the two residues is at least $5+a$, breaking ties
in favor of the first residue. For the pair $(r_0,s)$, if $s$ is
shifted, then $s>r_0$ gives $r_0-(s-5)<5$ and $s\ge a+1$ gives
$a-(s-5)<5$. The sum of the shifted residues lies in $[a,4]$.
These are exactly the support and denominator bounds needed for
\textup{(I.67)}. Translation preserves the binomial
coefficient bounds above. The calculation therefore tests the
same congruence with a different initial height, multiplier and
partition into digits.

\begin{corollary}\label{cor:root39}
With $M_*=1487410944727777655279493546$ one has
$\alpha_\infty\equiv M_*\pmod{5^{39}}$.
In particular there is no positive integral root below $M_*$.
If $\alpha_\infty=x/y$ is in lowest terms with $y>0$, then
$\max(|x|,y)\ge41155209177773$.
\end{corollary}
\begin{proof}
Starting at $a_{32}=A_*$, use \eqref{eq:alpha-digit}. In the table
$U=u(a_b)\bmod5$ and
$h=5^{-b-1}(\mathcal H_1(a_b)-\mathcal H_\infty(a_b))\bmod5$.
\[
\begin{array}{c|rrr|r}
 b&h&U&d_b&a_{b+1}\\\hline
32&3&2&3&88793066858465826368546\\
33&4&3&1&205208388685400640821671\\
34&0&4&0&205208388685400640821671\\
35&2&4&1&3115591434358771002149796\\
36&4&2&2&32219421891092474615431046\\
37&0&4&0&32219421891092474615431046\\
38&3&4&4&1487410944727777655279493546
\end{array}
\]
For each row use \eqref{eq:alpha-extrap} at initial height one,
spacing two and $k=6$. This gives precision $43\ge b+2$.
In the earlier definition of $N_r$ replace the product of five
factors by the product of six, use indices $0\le j\le6$ and put
$J=13$. Compute $N_1(a_b)$ modulo $5^{b+2+39}$ by the grid rule,
divide by $5^{39}$ and multiply by the inverse of $B$ modulo
$5^{b+2}$. Dividing the resulting residue by $5^{b+1}$ gives $h$.
Thus $d_b\equiv-h/(2U)\pmod5$ and $a_{b+1}=a_b+5^bd_b$.
An independent check uses \texttt{root39\_check.py}, the translated
grid with $E=79$, $D=98$ and nodes $-49,\ldots,49$. With the
original five factors, $r=3$ and $J=13$, it gives
$N_3(M_*)\equiv0\pmod{5^{79}}$. The exponent $43$ suffices here
as well, so the normalized difference vanishes modulo $5^{40}$.
Corollary~\textup{I.15.20} proves the assertion.

For the height claim set $Q=5^{39}$ and put
\[
 (a,b)=(-44687617424377,3865667012788),\qquad
 (c,d)=(-5209667346942,41155209177773).
\]
Direct integer operations give
\[
 bM_*-a=3161005452965 Q,\quad
 dM_*-c=33653141928288 Q,\quad ad-bc=-Q.
\]
Since $x\equiv M_*y\pmod Q$, Cramer's rule gives integers
$\lambda=(cy-dx)/Q$, $\mu=(bx-ay)/Q$ with
$(x,y)=\lambda(a,b)+\mu(c,d)$. If $\max(|x|,y)<d$, both
integers have absolute value at most one because
$(|c|+d)d<2Q$ and $(|a|+b)d<2Q$.
For $\lambda=0$ a nonzero pair has $|y|=d$. For $\mu=0$ a
nonzero pair has $|x|=|a|>d$. Equal nonzero signs give
$|y|=b+d>d$. Opposite signs give $5\mid y$ since $b\equiv d$
modulo five, impossible for a reduced fraction in $\mathbb Z_5$.
This proves the bound.
\end{proof}

\subsection{Arithmetic tests from the finite roots alone}\label{sec:finite-root-tests}
Keep $p=5$ and $L=A_\zeta$. Let $[z]_q$ denote the least
nonnegative representative of a $5$-adic integer $z$ modulo a
power $q$ of five. Put
\[
 a_s=[\alpha_\infty]_{5^s},\qquad b_s=[\alpha_s]_{5^s}
 \qquad(s\ge2).
\]
The number $b_s$ can be specified without the limiting defect. It
is the unique integer $b$ with $1\le b<5^s$, $5\nmid b$, such that
\[
 \mathcal H_1(b)\equiv\mathcal H_s(b)\pmod{5^{s+1}},
\]
by Theorem~\textup{I.15.16}. We first determine the direction
of the displacement, whose valuation is given by
Corollary~\textup{I.15.20}.

\begin{proposition}\label{prop:root-direction}
For each $s\ge2$,
\[
 \frac{\alpha_s-\alpha_\infty}{5^{s-1}}
       \equiv(-1)^{s+1}\pmod5,\qquad
 a_s=[b_s-(-1)^{s+1}5^{s-1}]_{5^s}.
\]
Consequently $\alpha_\infty$ is a positive integer if and only if
both of the following conditions hold for all sufficiently large $s$
of the indicated parity:
\[
 \begin{array}{c|c}
  s\ {\rm even} & 4\cdot5^{s-1}\le b_s<5^s\\
  s\ {\rm odd}  & 5^{s-1}\le b_s<2\cdot5^{s-1}.
 \end{array}
\]
\end{proposition}
\begin{proof}
For $m=1+5x$ a positive integer, $u(m)\equiv3u(x)\pmod5$.
For $s\ge2$, Corollary~\textup{I.15.20} gives
$\mathcal H_{s+1}(m)-\mathcal H_\infty(m)\in5^{s+1}\mathbb Z_5$.
Hence
\begin{align*}
 \frac{\mathcal H_s(m)-\mathcal H_\infty(m)}{5^s u(m)}
 &\equiv\frac{E_{s,s+1}(m)}{u(m)}
 \equiv\frac{E_{s,s+1}(1)u(x)}{3u(x)}
 \equiv \frac{(-1)^{s+1}}{3}\pmod5 ,
\end{align*}
using \textup{(I.84)}, the parity assertion in
Proposition~\textup{I.15.15}, and $E_{2,3}(1)\equiv-1$,
$E_{3,4}(1)\equiv1$. For $Y_s$ as in
\textup{(I.88)} let $Y_\infty$ be its limit on $1+5\mathbb Z_5$.
This limit is uniform since for $s'>s$ the difference of the
two functions belongs to $5^{s-1}\mathbb Z_5$ first on positive
integers in the disc and then on the whole disc by continuity.
The limit has $Y_\infty(\alpha_\infty)=0$ since $Y_s(\alpha_s)=0$,
$\alpha_s\to\alpha_\infty$ and the maps are $1$-Lipschitz.
The left hand side above is $(Y_\infty(m)-Y_s(m))/5^{s-1}$.
Thus its congruence extends to $m=\alpha_s$ by density. Also
\textup{(I.88)} gives on this disc
\[
 Y_\infty(x')-Y_\infty(y')-2(x'-y')
                 \in 5(x'-y')\mathbb Z_5
\]
by taking limits in the corresponding inclusions for $Y_s$.
At $x'=\alpha_s$, $y'=\alpha_\infty$, the valuation of their
difference is $s-1$. We obtain
\[
 2\,\frac{\alpha_s-\alpha_\infty}{5^{s-1}}
 \equiv\frac{Y_\infty(\alpha_s)}{5^{s-1}}
 \equiv\frac{(-1)^{s+1}}3\pmod5.
\]
Since $6\equiv1\pmod5$, this gives the asserted sign.

The digit of $\alpha_\infty$ in position $s-1$, counting from
zero, is zero exactly when $a_s<5^{s-1}$. For even $s$ the
representative $b_s$ is then $a_s+4\cdot5^{s-1}$ and for odd $s$
it is $a_s+5^{s-1}$. Both implications reverse by subtracting
the indicated multiple of $5^{s-1}$. Eventual vanishing of these
digits is equivalent to positivity and integrality, since
$\alpha_\infty\equiv1\pmod5$.
\end{proof}

For a direct check of both signs, use the integer recurrence
\textup{(I.34)} from $u(0)=1,u(1)=3$, computing each
integer quotient before any modular reduction. The two columns
of defects below are residues modulo $5^{s+2}$.
\[
 \begin{array}{c|r|r|r|r}
 s&b&\mathcal H_1(b)&\mathcal H_s(b)&
      v_5(\mathcal H_1(b)-\mathcal H_s(b))\\ \hline
 2&16&233&108&3\\
 3&71&2146&271&4
 \end{array}
\]
The largest index needed is $71\cdot125=8875$. The differences
of the displayed residues are $125$ and $1875=3\cdot625$, so
the indicated representatives are indeed $b_2$ and $b_3$.
The sign formula gives $a_2=21$ and $a_3=46$.

The following test converts rationality into an ordinary real
condition on these finite comparisons. For $s\ge2$ put
\[
 x_s^*=\frac{[b_s-(-1)^{s+1}5^{s-1}]_{5^s}}{5^s}\in[0,1),
 \qquad \|x\|_{\mathbb R/\mathbb Z}=\min_{j\in\mathbb Z}|x-j|.
\]
Here and in the next statement all limits and distances of the
normalized representatives are real.

\begin{theorem}\label{thm:root-rational-test}
For every positive integer $q$ the following conditions are equivalent:
\begin{enumerate}
 \item $q\alpha_\infty\in\mathbb Z$.
 \item $\|q x_s^*\|_{\mathbb R/\mathbb Z}\to0$.
 \item $\|q x_s^*\|_{\mathbb R/\mathbb Z}<1/6$ for all sufficiently large $s$.
\end{enumerate}
Moreover, $\alpha_\infty$ is rational if and only if the real sequence
$b_s/5^s$ has only finitely many accumulation points. Equivalently,
the leading digits $\lfloor b_s/5^{s-1}\rfloor$ are eventually periodic.
\end{theorem}
\begin{proof}
By Proposition~\ref{prop:root-direction}, $x_s^*=a_s/5^s$.
Let $z_s$ be the unique integer congruent to $qa_s$ modulo
$5^s$ with $|z_s|<5^s/2$. Then
\[
 \|qx_s^*\|_{\mathbb R/\mathbb Z}=|z_s|/5^s,\qquad
 z_{s+1}-z_s\in5^s\mathbb Z.
\]
If $q\alpha_\infty=z\in\mathbb Z$ then $z_s=z$ for $5^s>2|z|$,
which proves the second and hence the third condition. Under the
third condition one has, for all sufficiently large $s$,
\[
 |z_{s+1}-z_s|\le |z_{s+1}|+|z_s|
          <(5^{s+1}+5^s)/6=5^s .
\]
Thus $z_{s+1}=z_s$. The eventual constant represents
$q\alpha_\infty$ at arbitrarily high precision, proving the first
condition. The threshold $1/6$ cannot be increased in this general
argument for compatible residues. For $\beta=1/6\in\mathbb Z_5$
and $q=1$ the least absolute representative of $\beta$ modulo $5^s$
is $(1-(-5)^s)/6$. The corresponding distances tend to $1/6$
while $\beta$ is not an integer.

To prove the accumulation assertion, note that $x_s^*$ and
$b_s/5^s$ differ by one of finitely many real numbers, so finiteness
of either accumulation set implies finiteness of the other. If
$q\alpha_\infty$ is integral, every accumulation point of $x_s^*$
lies in $\{0,1/q,\ldots,1\}$ by the second condition. Conversely
write $\mathcal F$ for the nonempty accumulation set of $x_s^*$ in
$[0,1]$ and assume it is finite. The recurrence
\[
 5x_{s+1}^*=x_s^*+\eta_s,\qquad
 \eta_s=(a_{s+1}-a_s)/5^s\in\{0,1,2,3,4\}
\]
shows that each $y\in\mathcal F$ has a predecessor $x\in\mathcal F$
with $5y=x+d$ for some digit $d$. Indeed take indices along which
$x_{s+1}^*\to y$, retain a constant digit and use this identity.
Starting from any $y=y_0$ choose successive predecessors $y_i$.
Some $y_i=y_j$ with $i<j$ must occur by finiteness. As
$y_{h+1}=5y_h-d_h$ with $d_h$ integral, it follows that
$(5^{j-i}-1)y_i$ is an integer. The same recurrence backwards
gives $y_0\in\mathbb Q$. Thus $\mathcal F$ consists of finitely many
rationals. Take a positive common denominator $q$. The continuous
function $x\mapsto\|qx\|_{\mathbb R/\mathbb Z}$ vanishes at every
accumulation point. Compactness implies its values along the sequence
tend to zero, proving rationality by the first equivalence.

Finally, if $q\alpha_\infty=z$ with $5\nmid q$, the integers
$k_s=(qa_s-z)/5^s$ stay bounded since $0\le a_s<5^s$. They satisfy
$5k_{s+1}=k_s+q\eta_s$. Each $k_s$ determines $\eta_s$ uniquely
modulo five and therefore determines $k_{s+1}$. A repeated state
forces a periodic tail. Conversely a periodic tail of the digits
sums to a rational number by the geometric series with ratio
$5^h$ for its period $h$. The leading digit of $b_s$ is obtained
from that of $a_s$ by adding $(-1)^{s+1}$ modulo five, a reversible
period-two adjustment. This gives the last equivalence.
\end{proof}

These tests leave open whether the sign-dependent intervals in
Proposition~\ref{prop:root-direction} eventually hold. A finite
list of outlying indices is insufficient to exclude that possibility.

\subsection{A certificate at precision sixty-eight}
\label{sec:root68}
We use three different choices of sampling heights with the same
largest height. In particular, verification of the final residue
does not require trusting the list of individual digit lifts.

\begin{corollary}\label{cor:root68}
Write $M_{68}=291271586451044572778878705893484472448980665421$.
Then
\[
 \alpha_\infty\equiv M_{68}\pmod{5^{68}}.
\]
If $\alpha_\infty$ is a positive integer, it is at least $M_{68}$.
If it is a negative integer, its absolute value is at least
$47541592450675562848450294378372312371575975204$.
If it is a reduced fraction $x/y$ with $y>0$, then
\[
 \max(|x|,y)\ge313839215957177985978389.
\]
\end{corollary}
\begin{proof}
For $(r,k)=(1,8),(3,7),(5,6)$ set
\[
 \sum_{j=0}^k A_j X^j=\prod_{i=1}^k(X-5^{2i}),
 \quad B=\sum_{j=0}^k A_j,\quad J=r+2k=17.
\]
The integer whose residue we compute is
\begin{align*}
 \mathcal N_{r,k}(m)
 &= B5^{48}\big(u(5m)-u(m)\big)\\
 &\quad-\sum_{j=0}^k A_j5^{6(k-j)}
       \big(u(5^{r+2j}m)-u(5^{r+2j-1}m)\big).
\end{align*}
Indeed $3J=51$ and $3J-3(r+2j)=6(k-j)$, so after
division by $5^{51}B$ this equals $\mathcal H_1(m)$ minus
the extrapolator in \eqref{eq:alpha-extrap}. The exponents of
precision there are $r+k(r-1)+k(k+1)=73,73,71$ respectively.
As $5\nmid B$, evaluation modulo $5^{120}$ leaves $69$ digits
of the difference from the limit.

For reproducibility, here is the complete digit table starting with the final step of
Corollary~\ref{cor:root39}, with $h,U,d_b$ as in its proof.
The first pair of parameters above is used at $m=a_b$.
Read each block of four columns downwards.
\[
\begin{array}{c|rrr@{\qquad}c|rrr@{\qquad}c|rrr}
 b&h&U&d_b&b&h&U&d_b&b&h&U&d_b\\\hline
38&3&4&4&48&3&2&3&58&4&3&1\\
39&0&1&0&49&4&3&1&59&2&4&1\\
40&0&1&0&50&2&4&1&60&3&2&3\\
41&4&1&3&51&2&2&2&61&3&3&2\\
42&0&4&0&52&0&4&0&62&1&1&2\\
43&0&4&0&53&3&4&4&63&1&2&1\\
44&1&4&3&54&1&1&2&64&1&1&2\\
45&2&1&4&55&1&2&1&65&2&2&2\\
46&3&4&4&56&1&1&2&66&2&4&1\\
47&1&1&2&57&4&2&4&67&4&2&4\\
\end{array}
\]
In each row multiply the residue after exact division by $5^{51}$
by $B^{-1}\bmod5^{69}$. Divide its least nonnegative
representative by $5^{b+1}$ and take the next digit to obtain $h$.
The product of the entries of $(1,3,2,4,4)$ indexed by the
base-five digits of $a_b$ gives $U$. Then
$d_b=-h/(2U)\bmod5$ and $a_{b+1}=a_b+5^b d_b$. For example
$a_{39}=a_{40}=a_{41}$ and $a_{42}=a_{41}+3\cdot5^{41}$.
The final step gives $a_{68}=a_{67}+4\cdot5^{67}=M_{68}$.

For the two direct checks we obtained
\[
\begin{array}{c|c|c|c}
 r&k&\text{nodes on each axis}&
        \mathcal N_{r,k}(M_{68})\bmod 5^{120}\\\hline
 3&7&0,\ldots,149&0\\
 5&6&-74,\ldots,75&0
\end{array}
\]
We detail the finite evaluation. Use $D=\lfloor(5\cdot120-1)/4\rfloor
=149$ in the grid rule of Section~\ref{sec:alpha-digits}.
With a grid starting at $a$, form the integer matrix
$P_{x,i}=L_i(x-a)$ for $5a-4\le x\le5(a+D)+4$ and $0\le i\le D$.
For a grid $F$ of test values, the matrix $PFP^{\mathsf t}$ gives
the translated interpolation at all fine arguments. Translation
preserves the binomial coefficient bound by the affine substitution
argument above. The normalized factorial blocks on the initial
grid start at $\mathcal U_5(0)=1$ and satisfy
\[
 \mathcal U_5(z+1)=\mathcal U_5(z)\prod_{i=1}^4(5z+i)/24.
\]
For an interval starting at a different integer, interpolate its
first value from $0,\ldots,D$ and then use the same recurrence.
For reciprocal blocks one may instead invert the right endpoint
and run the product backwards. Use \textup{(I.67)} at
each pair of residues $0\le t_0,v\le4$, taking $t=t_0-5$
when $t_0+v\ge5+(n\bmod5)$ and $t=t_0$ otherwise. Multiply
the entry at $(5k'+t,5\ell+v)$ by the corresponding weight,
sum the $25$ contributions and add the next constant from
$\mathcal N_{r,k}$. After the $17$ initial steps the index is
$m$. For the translated grid continue until the index is zero
and use the entry at $(0,0)$. For the grid beginning at zero
finish by direct summation when the remaining index is at most
$149$. These are the two calculations in \texttt{lift.py} and
\texttt{centred.py}. Either zero in the table gives
$v_5(\mathcal H_1(M_{68})-\mathcal H_\infty(M_{68}))\ge69$,
so Corollary~\textup{I.15.20} gives the claimed residue.

For the height assertion let $Q=5^{68}$ and take
\begin{align*}
 (a,b)&=(313839215957177985978389,261846499345117603325734),\\
 (c,d)&=(-404722213261517070888192,741902452954615831617773).
\end{align*}
The integer identities and inequality needed are
\begin{align*}
 bM_{68}-a&=225104718529936727504745\,Q,\\
 dM_{68}-c&=637800174020666795939929\,Q,\\
 ad-bc&=Q,\qquad (a+b)a<Q .
\end{align*}
A reduced candidate has $5\nmid y$ and $x\equiv M_{68}y\bmod Q$.
Thus $bx-ay$ is a multiple of $Q$. If $\max(|x|,y)<a$ then
$|bx-ay|<(a+b)a<Q$, so $bx=ay$. As $\gcd(a,b)$ divides $Q$
and $5\nmid b$, this forces $(x,y)=(a,b)$, contradicting
the strict bound. Every integral candidate is of the form
$M_{68}+zQ$ with $z\in\mathbb Z$. Since $0<M_{68}<Q$, the
closest candidates to zero on the two sides are $M_{68}$ and
$M_{68}-Q$, respectively. This gives both integer bounds.
\end{proof}

\section{A block recurrence and local extrapolation}
\label{sec:root-blocks}
We continue with $u=A_\zeta$ and $p=5$. Write $v=v_5$ and
$\mathcal T_5=\mathbb Z_5\langle t\rangle$ for the ring of series
with integral coefficients tending to zero. When an argument varies
through positive integers, the fact that every $u(n)$ is a unit
will allow us to divide by $u(n)$ throughout. The following
construction uses the recurrence in the index, independently of
the moment transfer in the height.

\begin{lemma}\label{lem:five-block-recurrence}
For each integer $b\ge0$ there is a matrix
$\mathsf C_b(t)\in M_2(\mathcal T_5)$ with determinant $(-27)^{5^b}$.
For nonnegative integers $t$ put
\[
 \mathbf v_b(t)=
 \binom{u(5^bt)}{t^3u(5^bt-1)},\qquad \mathbf v_b(0)=\binom10,
 \qquad
 J_b(t)=\operatorname{diag}((t+1)^{-3},(t+1)^3)\mathsf C_b(t).
\]
At $t=0$ the second entry is set to zero without evaluating
$u(-1)$. Then $\mathbf v_b(t+1)=J_b(t)\mathbf v_b(t)$.
\end{lemma}
\begin{proof}
The initial matrix, from \textup{(I.34)}, is
\[
 \mathsf C_0(t)=\begin{pmatrix}(2t+1)(9t^2+9t+3)&27\\1&0\end{pmatrix}.
\]
The first step from $0$ gives $(3,1)^{\mathsf t}$ as required.
Set $D_*=\operatorname{diag}(1,125)$. The identity
$\mathbf v_b(5t)=D_*\mathbf v_{b+1}(t)$ prescribes the next step
as
\[
 J_{b+1}(t)=D_*^{-1}J_b(5t+4)\cdots J_b(5t)D_* .
\]
Define a matrix $N_b(x)$ by
\[
 N_b(x)=\mathsf C_b(x+4)J_b(x+3)J_b(x+2)J_b(x+1)J_b(x).
\]
It has an integral Taylor expansion at $x=0$ converging on
$5\mathbb Z_5$. Indeed all four denominators $x+i$, $1\le i\le4$,
have unit constant term and the translates of $\mathsf C_b$ are restricted
integral. Absorbing the diagonal of $J_b(5t+4)$ gives
\[
 \mathsf C_{b+1}(t)=
 \begin{pmatrix}
 N_{b,11}(5t)/125 & N_{b,12}(5t)\\
 N_{b,21}(5t) &125 N_{b,22}(5t)
 \end{pmatrix},
\]
where rows and columns here are numbered from one.
Only the top left entry requires a divisibility check.
Multiplying the first coordinate of the prescribed step by
$125(t+1)^3$ gives
\[
 \begin{split}
 125(t+1)^3u(5^{b+1}(t+1))
 &=N_{b,11}(5t)u(5^{b+1}t)\\
 &\quad+125N_{b,12}(5t)\,(\mathbf v_{b+1}(t))_2 .
 \end{split}
\]
Since $u(5^{b+1}t)$ is a unit, $N_{b,11}(5t)$ vanishes modulo
$125$ at $t=0,1,2$. Its terms of degree at least three are already
zero modulo $125$ coefficientwise. The determinant of the matrix
of $1,t,t^2$ on these three points is $2$, a unit. Hence the
remaining three coefficients also vanish modulo $125$. Division
now gives a restricted integral series. Taking determinants of
the product proves the stated determinant by induction.
\end{proof}

Let $M$ be a positive integer congruent to $1$ modulo five,
and write $L=1+\lfloor\log_5 M\rfloor$. Recall the functions
$Y_r(x)=(\mathcal H_1(x)-\mathcal H_r(x))/(5u(x))$ on positive
integers and their continuous extensions to $1+5\mathbb Z_5$.
Include $Y_1=0$ and write $Y_\infty$ for their uniform limit.

\begin{lemma}\label{lem:five-local-jets}
For each $r\ge1$ there exist $c_{r,i}\in\mathbb Q_5$ for
$i=0,1,2$ such that whenever $h\in5^j\mathbb Z_5$ and $j>L$,
\begin{equation}\label{eq:five-local-jets}
 v\big(Y_r(M+h)-c_{r,0}-c_{r,1}h-c_{r,2}h^2\big)
 \ \ge\ 3j-3L-3r-1 .
\end{equation}
One has $c_{r,0}=Y_r(M)$. For $r\ge2$ one has
$c_{r,1}\equiv2\pmod5$, and $v(c_{r,2})\ge
-\lceil(3L+3r+1)/2\rceil$.
\end{lemma}
\begin{proof}
First let $h>0$ be divisible by $5^j$ and put $z=h/5^L$.
For every integer $a\ge0$ we construct $F_a,G_a$ in
$\mathbb Z_5\langle z\rangle$ with
\[
 u(5^a(M+h))=F_a(z)u(5^ah)+z^3G_a(z)u(5^ah-1).
\]
Start with $\mathbf v_{a+L}(z)$. Read the $L$ base-five digits
of $M$ in decreasing order of position. If the current column
is $\mathbf v_b(y)$ and the next digit is $d$, pass to
$\mathbf v_{b-1}(5y+d)$ by multiplying on the left by
\[
 J_{b-1}(5y+d-1)\cdots J_{b-1}(5y)D_* ,
\]
using $D_*$ alone when $d=0$. At each step $y$ is an integral
affine function of $z$. The factors $5y+i$, $1\le i\le d\le4$,
are units in the restricted series ring. Thus the first row of
the resulting product gives the two claimed series. At $z=0$ it
gives $F_a(0)=u(5^aM)$.

For $a\ge1$, summing the height congruences from
Theorem~\textup{I.15.19} in the form
$u(5^ih)-u(5^{i-1}h)=5^{3i}\mathcal H_i(h)$, with
$\mathcal H_i(h)\in5^{3j}\mathbb Z_5$ by rescaling, gives
$u(5^ah)\equiv u(h)\pmod{5^{3j+3}}$. The same congruence is
tautological at $a=0$. The second summand of the formula for
$u(5^a(M+h))$ is divisible by $5^{3(j-L)}$. Applying that
formula also with $a=0$ therefore gives
\[
 \frac{u(5^a(M+h))}{u(M+h)}
 \equiv\frac{F_a(z)}{F_0(z)}\pmod{5^{3(j-L)}}.
\]
The quotient on the right has integral Taylor coefficients at
zero because $F_0(0)=u(M)$ is a unit. It converges at $z\in
5\mathbb Z_5$, where truncation after degree two costs an error
of valuation at least $3(j-L)$. Express $Y_r(M+h)$ using these
quotients at $a=0,1,r-1,r$. The largest denominator is
$5^{3r+1}$. Replacing $z$ by $h/5^L$ gives
\eqref{eq:five-local-jets}, first at positive multiples of $5^j$
and then everywhere on the ball by continuity. At $h=0$ we get
$c_{r,0}=Y_r(M)$ by letting $j$ increase.

For $r\ge2$ the slope congruence following \textup{(I.88)}
gives $(Y_r(M+h)-Y_r(M))/h\equiv2\pmod5$ for $h\ne0$ in the ball.
Letting $h$ tend to zero gives the first derivative assertion.
Put $d=\lceil(3L+3r+1)/2\rceil>L$. With $h=5^d$, the error in
\eqref{eq:five-local-jets} has valuation at least $d$.
The left side before subtracting the quadratic term is divisible
by $5^d$ by the slope congruence. It follows that
$v(c_{r,2})+2d\ge d$. At $r=1$ take all coefficients zero.
\end{proof}

\begin{theorem}\label{thm:finite-root-acceleration}
Suppose $\alpha_\infty=M$ is a positive integer of base-five
length $L$. For integers $j,k\ge1$ set
\[
 s=j+1,\quad R=2k+2,\quad D=\left\lceil\frac{3L+3R+1}{2}\right\rceil,
 \qquad N=3j-2D .
\]
If $j>D$ and $k(k+1)\ge N$, then
\begin{equation}\label{eq:accelerated-root}
 \alpha_{s+4}-650\alpha_{s+2}+15625\alpha_s
            \equiv14976M\pmod{5^N}.
\end{equation}
In particular, under the same hypotheses,
\begin{equation}\label{eq:root-obstruction}
 \alpha_{s+6}-651\alpha_{s+4}+16275\alpha_{s+2}
                 -15625\alpha_s\equiv0\pmod{5^N}.
\end{equation}
For $k=\lceil\sqrt{3j}\rceil$ the hypotheses hold for every
sufficiently large $j$, with $N=3j-O_L(\sqrt j)$.
\end{theorem}
\begin{proof}
Take $\epsilon\in\{0,1\}$ congruent to $j$ modulo two.
By Corollary~\textup{I.15.18}, for each positive integer
$x\equiv1\pmod5$ the values $Y_r(x)$ on the heights
$r-1\equiv\epsilon\bmod2$ come from one integral restricted
series in $T=5^{r-1}$ with constant term $Y_\infty(x)$.
Indeed its coefficient at $T^i$, $i\ge1$, is
\[
 -\frac{(5^{i+3}-1)\gamma_{i+3}^+(x)
       +(-1)^{\epsilon+1}(5^{i+3}+1)\gamma_{i+3}^-(x)}
       {5^4u(x)} .
\]
Consider the interpolation nodes and weights
\[
 r_\ell=1+\epsilon+2\ell,\quad q_\ell=5^{r_\ell-1},\qquad
 W_\ell(T)=\prod_{\substack{0\le d\le k\\d\ne\ell}}
                   \frac{T-q_d}{q_\ell-q_d}
 \qquad(0\le\ell\le k).
\]
The polynomial $\sum_\ell W_\ell(T)Y_{r_\ell}(x)$ has integral
coefficients. To see this, take the remainder of each monomial
of the series modulo the monic polynomial $\prod_\ell(T-q_\ell)$.
Monic division gives integral polynomial quotients and remainders,
and their multiples by the original coefficients tend to zero in
coefficient norm. Summing the remainders gives the unique
interpolating polynomial. The error is a restricted integral
series times $\prod_\ell(T-q_\ell)$. At $T=0$ and any
$T\in5^j\mathbb Z_5$ with $j>D>R-1$, this product has valuation
\[
 \sum_{\ell=0}^k(\epsilon+2\ell)
        =(k+1)\epsilon+k(k+1)\ge N.
\]
By continuity of the $Y_r$ and their limit, the resulting
congruences at zero and at heights hold also on $1+5\mathbb Z_5$.

Each $W_\ell(0)$ is integral, since
$v(q_\ell-q_d)=\min(v(q_\ell),v(q_d))$. Factoring out this
constant leaves the product of $1-T/q_d$ over $d\ne\ell$, so
\[
 v([T^b]W_\ell)\ge-b(R-1) .
\]
In particular $W_\ell(T)$ is integral for $T\in5^j\mathbb Z_5$.
Insert \eqref{eq:five-local-jets} into the interpolation formula
and write
\[
 A_{bi}=\sum_{\ell=0}^k [T^b]W_\ell(T)c_{r_\ell,i}
 \qquad (i=0,1,2),
\]
taking coefficients above degree $k$ to be zero.
The total error from this insertion has valuation at least
$3j-3L-3R-1\ge N$. We have the bounds
\[
 v(A_{b0})\ge0,\qquad v(A_{b1})\ge-b(R-1),\qquad
 v(A_{b2})\ge-D-b(R-1).
\]
The first one uses integrality of the entire interpolating
polynomial at $x=M$. Also $A_{00}\equiv Y_\infty(M)=0\bmod5^N$.
We have $A_{01}\equiv2\bmod5$, since the constant weights sum
to one and the only possible node with $r_\ell=1$ is $\ell=0$,
$\epsilon=0$. In that case $W_0(0)$ contains a factor of $25$
from $q_1$ and $k\ge1$.

For $v(h)\ge j$ and $v(T)\ge j$ the terms $A_{bi}T^bh^i$
with $b+i\ge3$ have valuations at least $3j$ for $i=0$,
$3j-2(R-1)$ for $i=1$ and $3j-D-(R-1)$ for $i=2$.
All are at least $N$. Now take
\[
 T=5^{r-1},\qquad h=\alpha_r-M,\qquad
 r\in\{s,s+2,s+4,s+6\}.
\]
By Corollary~\textup{I.15.20}, $v(h)=r-1\ge j$.
Since $Y_r(\alpha_r)=0$, the interpolation gives
\[
 A_{01}h+A_{10}T+A_{02}h^2+A_{11}Th+A_{20}T^2
                        \equiv0\pmod{5^N}.
\]
Set $\lambda=-A_{10}/A_{01}\in\mathbb Z_5$. The three quadratic
terms have valuations at least $2j-D$, and $N>2j-D$, so
$v(h-\lambda T)\ge2j-D$. It follows that
\[
 v(h^2-\lambda^2T^2)\ge3j-D,\qquad
 v(Th-\lambda T^2)\ge3j-D .
\]
Substitution into the quadratic terms costs at most $D$ further
digits. Consequently, for all four heights with the same coefficients,
\[
 \alpha_r\equiv M+\lambda T+\mu T^2\pmod{5^N},
 \qquad \mu=-\frac{A_{02}\lambda^2+A_{11}\lambda+A_{20}}{A_{01}} .
\]
Increasing $r$ by two multiplies $T$ by $25$ and $T^2$ by $625$.
The polynomial $(X-25)(X-625)=X^2-650X+15625$ kills both
terms and takes the value $14976$ at one. This proves
\eqref{eq:accelerated-root}. Applying the same polynomial to the
last three heights and subtracting eliminates $M$, giving
\eqref{eq:root-obstruction}.
\end{proof}

These tests use only finite sums. For any $r\ge2$ and $N\ge1$,
compute the unique unit $1\le b_{r,N}<5^N$ satisfying
$\mathcal H_1(b_{r,N})\equiv\mathcal H_r(b_{r,N})\bmod5^{N+1}$.
Theorem~\textup{I.15.16} gives $b_{r,N}\equiv\alpha_r\bmod5^N$.
The test generally requires more than the first $r$ digits of
$\alpha_r$. In fact \eqref{eq:root-obstruction} cannot distinguish ordinary
integers. Subtracting \eqref{eq:three-root-sharp} at $j$ from
the same formula at $j+2$ gives it modulo $5^{3j+6}$ for every
$j\ge1$. The local proof above explains the coefficients without
using the uniform quadratic estimate.

\begin{corollary}\label{cor:limit-root-jets}
At every positive $M\equiv1\pmod5$ there are $d_1(M),d_2(M)$
in $\mathbb Q_5$ with $d_1(M)\equiv2\pmod5$ such that,
uniformly for $h\in5^j\mathbb Z_5$ as $j$ tends to infinity,
\[
 v\big(Y_\infty(M+h)-Y_\infty(M)-d_1(M)h-d_2(M)h^2\big)
                   \ge3j-O_M(\sqrt j).
\]
Under the integral-root hypothesis of
Theorem~\ref{thm:finite-root-acceleration}, for each
$\epsilon\in\{0,1\}$ there are constants
$\lambda_\epsilon,\mu_\epsilon\in\mathbb Q_5$ with
$\lambda_\epsilon\equiv(-1)^\epsilon\pmod5$ such that
\[
 v\big(\alpha_{j+1}-M-\lambda_\epsilon5^j-\mu_\epsilon5^{2j}\big)
                  \ge3j-O_M(\sqrt j)
       \qquad(j\equiv\epsilon\bmod2).
\]
\end{corollary}
\begin{proof}
In the interpolation argument choose $k=\lceil\sqrt{3j}\rceil$
and always take $\epsilon=0$ for the first assertion. At $T=0$
the interpolation does not require that $M$ be a root. Its
constant term $A_{00}$ agrees with $Y_\infty(M)$ modulo $5^N$.
Write $d_{i,j}=A_{0i}$ for $i=1,2$ in this construction.
Then $Y_\infty(M+h)-Y_\infty(M)$ agrees with
$d_{1,j}h+d_{2,j}h^2$ modulo $5^{3j-O_M(\sqrt j)}$
on the entire ball. Compare the constructions at $j$ and $j+1$
on $h=\pm5^{j+1}$. Subtracting the two evaluations isolates the
linear term with factor $2\cdot5^{j+1}$, and adding them isolates
the quadratic term with factor $2\cdot5^{2j+2}$. Thus
\[
 v(d_{i,j+1}-d_{i,j})\ge(3-i)j-O_M(\sqrt j).
\]
For each $i$ the right side tends to infinity and one can choose
a lower bound of the form $(3-i)j-C_M\sqrt j$ increasing for
all sufficiently large $j$. Completeness gives limits $d_i(M)$
with the same bounds on $v(d_i(M)-d_{i,j})$. Multiplication by
$h^i$ proves the desired estimate. The linear residue follows
from $A_{01}\equiv2\bmod5$ at every sufficiently large $j$.

For the second assertion let $\lambda_j,\mu_j$ be the coefficients
obtained in the proof of Theorem~\ref{thm:finite-root-acceleration}
at $j$, using its prescribed parity and the same choice of $k$.
The fits at $j$ and $j+2$ agree at $T=5^{j+2},5^{j+4}$ to
valuation at least $3j-O_M(\sqrt j)$ since they approximate the
same roots. Dividing their differences by $T$ gives
\[
 v\big((\lambda_{j+2}-\lambda_j)+T(\mu_{j+2}-\mu_j)\big)
                    \ge2j-O_M(\sqrt j).
\]
Subtract these relations and use $v(5^{j+4}-5^{j+2})=j+2$.
It follows that $v(\mu_{j+2}-\mu_j)\ge j-O_M(\sqrt j)$, and
substitution gives $v(\lambda_{j+2}-\lambda_j)\ge2j-O_M(\sqrt j)$.
Passing to limits on each parity progression gives the claimed
estimate exactly as for $d_i(M)$. The residue of $\lambda_\epsilon$
now follows by dividing by $5^j$ in
Proposition~\ref{prop:root-direction}.
\end{proof}

\subsection{Unconditional acceleration from two roots}
\label{sec:global-root-acceleration}
We next obtain a weaker precision gain without any hypothesis
on the limiting root. Write $v=v_5$ as above.

\begin{theorem}\label{thm:global-root-acceleration}
For each $x\in1+5\mathbb Z_5$ there is a derivative
$Y_\infty'(x)\equiv2\bmod5$. Uniformly for $j\ge1$ and
$h\in5^j\mathbb Z_5$, set
\[
 k=\lceil\sqrt{3j/2}\rceil,\quad R=2k+1,\qquad
 B_j=\lceil3(j-R-1)/2\rceil-6 .
\]
Then
\begin{align}
 v\big(Y_\infty(x+h)-Y_\infty(x)-Y_\infty'(x)h\big)
     &\ge B_j, \label{eq:root-smooth}\\
 \alpha_\infty&\equiv
 \frac{25\alpha_{j+1}-\alpha_{j+3}}{24}\pmod{5^{B_j}}
 \quad (B_j>0). \label{eq:root-accelerated-uncond}
\end{align}
Thus the precision in the second formula is
$3j/2-O(\sqrt j)$.
\end{theorem}
\begin{proof}
\emph{Integral quadratic approximations for adjacent ratios.}
For nonnegative integers $x,b$ put
\[
 U_b(x)=u(5^bx),\qquad
 w_b(x)=\frac{(\mathbf v_b(x))_2}{U_b(x)},\qquad
 g_b(x)=\frac{U_{b+1}(x)}{U_b(x)} .
\]
Here $w_b(0)=0$. For $0\le a\le4$ put
$T_{b,a}(t)=J_b(5t+a-1)\cdots J_b(5t)$, an empty product at
$a=0$. Lemma~\ref{lem:five-block-recurrence} gives
\[
 \binom{A_{b,a}(t)}{A_{b,a}(t)w_b(5t+a)}
 =T_{b,a}(t)\binom{1}{125 w_{b+1}(t)},\qquad
 A_{b,a}(t)=\frac{U_b(5t+a)}{U_{b+1}(t)} .
\]
All denominators $A_{b,a}$ are units. Each entry of $T_{b,a}$
at $t+z$ has an expansion in $5z$ with integral coefficients
because every denominator is a power of $5t+5z+i$,
$1\le i\le4$.

We claim that for every $b,x$ there are $d_1,d_2\in\mathbb Z_5$
depending on $b,x$ such that
\begin{equation}\label{eq:ratio-jet}
 w_b(x+h)\equiv w_b(x)+d_1 h+d_2 h^2\pmod{5^{3l}}
 \qquad (h\ge0,\ 5^l\mid h).
\end{equation}
First allow the coefficients to depend on $l$. At $l=0$ take both coefficients zero.
At every subsequent level choose the coefficients recursively
by the following multiplication and division. For $l\ge1$ write $x=5t+a$.
In the column at $t+h/5$, use the induction hypothesis with
$l-1$ and multiplier $125$. Its error vanishes modulo $5^{3l}$
and its linear and quadratic coefficients in $h$ acquire factors
$25$ and $5$. The matrix is integral in $h$ by the expansion
above. Multiply the two series and divide the second entry
by the first through degree two. The denominator has unit
constant term, so all coefficients remain integral and the
discarded powers of $h$ vanish modulo $5^{3l}$.
Comparing choices at $l$ and $l+1$ with $h=5^{l+1},2\cdot5^{l+1}$
shows that the coefficients of degree $i$ differ by terms of
valuation at least $3l-i(l+1)$. Indeed the evaluation matrix after
removing $5^{i(l+1)}$ from column $i$ has determinant $2$.
Both coefficient sequences converge. The comparison by itself
loses precision at a fixed $l$. To retain the full $3l$ we
use the recurrence once more.
The limiting coefficients satisfy the same truncated quotient
recursion by continuity of polynomial multiplication and division
by a unit. Induction on $l$, starting from their integrality at
$l=0$, now gives \eqref{eq:ratio-jet} exactly with these limits.

\emph{The gain from the height.}
The same calculation applies to
\[
 F_{b,a}(t)=\frac{A_{b+1,a}(t)}{A_{b,a}(t)}
           =\frac{g_b(5t+a)}{g_{b+1}(t)} .
\]
In fact at $t+h$ insert \eqref{eq:ratio-jet} for both adjacent
ratios and expand the matrices in $5h$, then divide by the
unit denominator. Write its two resulting coefficients at $t$
as $f_1,f_2$. Since $g_b(x)\equiv1\bmod5^{3(b+1)}$ by
the height congruences, we have $F_{b,a}\equiv1$ at this same
precision. Evaluating the expansion at $h=5^{b+1},2\cdot5^{b+1}$
with error divisible by $5^{3(b+1)}$ and again using determinant
$2$ yields
\[
 v(f_1)\ge2(b+1),\qquad v(f_2)\ge b+1 .
\]

For the digits $a_i$ of $x$, starting at position zero, let
$x_i=\lfloor x/5^i\rfloor$. We have
\[
 g_b(x)=\prod_{i\ge0} F_{b+i,a_i}(x_{i+1})
\]
by telescoping, with factors eventually equal to one.
For $5^j\mid h$, compare the products for $x+h$ and $x$.
Index a factor by $d=i+1$. For $d>(j-b)/2$ both factors are
one modulo valuation $3(j+b)/2$, since $3(b+d)>3(j+b)/2$.
For $d\le(j-b)/2$ the digit stays fixed and the argument
increases by $h/5^d$. The linear, quadratic and error terms
have valuations at least
\[
 j+2b+d,\qquad 2j+b-d,\qquad 3(j-d),
\]
respectively. The last two bounds are at least $3(j+b)/2$.
Products of two linear terms have valuation at least
$2j+4b+2\ge3(j+b)/2$. After division by the original unit factors
we may therefore keep only the sum of relative linear terms.
Extend that sum to all $d\ge1$ since the coefficient of $h$ in
term $d$ has valuation at least $2b+d$ and the omitted terms
times $h$ have valuation at least $3(j+b)/2$.
This gives a coefficient $g'_b(x)\in5^{2b+1}\mathbb Z_5$ with
\[
 v\big(g_b(x+h)-g_b(x)-g'_b(x)h\big)\ge3(j+b)/2 .
\]

\emph{Passage to the normalized defect.}
The functions $g_b$ extend continuously to $\mathbb Z_5$ by
the uniform preceding estimate. Their slopes extend as well,
since the continuous difference quotients at $h=5^j$ converge
uniformly to them on nonnegative integers. The same uniform bound holds on the closure by continuity of
each difference quotient. Thus the estimate holds
at arbitrary $x\in\mathbb Z_5$ and $h\in5^j\mathbb Z_5$.
For $r\ge1$ form
\[
 \frac{\mathcal H_r(x)}{u(x)}
   =5^{-3r}(g_{r-1}(x)-1)\prod_{b=0}^{r-2}g_b(x)
\]
first at positive integers, then by extending the quotient.
A finite product of the $g_b$ has a linear approximation with
error valuation at least $3j/2$ since all slopes are integral.
For the displayed expression the error from $g_{r-1}$ has
valuation at least $3(j+r-1)/2-3r=3(j-r-1)/2$.
The error of the remaining product retains valuation at least
$3j/2$ since $g_{r-1}-1$ absorbs $5^{3r}$. The cross term of
the two linear parts has valuation at least $2j+2r-1-3r
=2j-r-1$, also at least $3(j-r-1)/2$. Equivalently one can
multiply the error of the first factor by the entire product
at $x+h$, a unit. Subtracting the expressions for $1$ and $r$
and dividing by five gives an approximation for $Y_r$ with
error valuation at least $\lceil3(j-r-1)/2\rceil-1$.

Interpolate at zero from odd heights $1,3,\ldots,R$ as in
Theorem~\ref{thm:finite-root-acceleration}. The weights are integral
and the error valuation is at least $k(k+1)\ge3j/2$ uniformly
in the multiplier. Using the preceding linear approximations
at all these heights gives a slope $d_j(x)$ with error valuation
at least $B_j+5$ on $x+5^j\mathbb Z_5$. Evaluate the two fits
at $j$ and $j+1$ on the increment $5^{j+1}$. Then
\[
 v(d_{j+1}(x)-d_j(x))
 \ge \min(B_j+5,B_{j+1}+5)-j-1 .
\]
For $i\ge j\ge14$ one has $B_i-i\ge B_j-j-4$. Indeed
$B_j-j$ is $\lceil j/2\rceil-3\lceil\sqrt{3j/2}\rceil-9$,
and $y/2-3\sqrt{3y/2}$ is increasing on $y\ge14$.
The two roundings cost less than four. Thus the slopes are
uniformly Cauchy, and the limiting slope differs from $d_j(x)$
by a term of valuation at least $B_j-j$ for $j\ge14$.
This gives \eqref{eq:root-smooth} and, since $B_j-j\to\infty$,
the derivative assertion. The derivative is $2$ modulo five by
the slope congruence in Proposition~\ref{prop:root-direction}.
For $j<14$ one has $B_j\le j$, so the same estimate follows
from the Lipschitz property and integrality of the slope.

\emph{Passage to roots.}
Set $Z_j(x)=5^{-j}(Y_\infty(x)-Y_{j+1}(x))$.
This function is integral and $1$-Lipschitz: at positive integers
it is the limit of $E_{j+1,r}(x)/u(x)$ as $r\to\infty$, so
Proposition~\textup{I.15.15} gives both assertions by continuity.
The series in the proof of Theorem~\ref{thm:finite-root-acceleration}
implies $Z_{j+2}(x)\equiv Z_j(x)\bmod5^j$ by cancelling the
constant term, dividing by the corresponding power of five
and retaining the linear coefficient at fixed parity.
This holds first on integers and then by continuity.
Put $x=\alpha_\infty$, $h_j=\alpha_{j+1}-x$. Since $v(h_j)=j$,
\[
 Y_\infty'(x)h_j
 \equiv 5^jZ_j(x+h_j)
 \equiv 5^j Z_j(x)\pmod{5^{B_j}},
\]
where $2j\ge B_j$. Applying \eqref{eq:root-smooth} with the same
ball radius $5^{-j}$ to $h_{j+2}$ gives
$Y_\infty'(x)h_{j+2}\equiv5^{j+2}Z_j(x)\bmod5^{B_j}$.
Subtracting $25$ times the previous congruence and dividing by
the unit slope proves \eqref{eq:root-accelerated-uncond}.
\end{proof}

\section{Normalized scalar recurrences at five}\label{sec:normalized-scalar-five}
We now prove a quadratic expansion on the entire exceptional disc.
In particular the near-triple precision of
Theorem~\ref{thm:finite-root-acceleration} will hold without an
integrality assumption. The distinction between a positive integer
and a general point of the disc therefore cannot be made by that
congruence.

Keep $p=5$, $v=v_5$, $U_b(t)=u(5^bt)$ and
$g_b(t)=U_{b+1}(t)/U_b(t)$. In this section put
\[
 \mathcal T=\mathbb Z_5\langle t\rangle,\qquad
 \mathcal D=\left\{\sum_{i\ge0}a_i t^i:\ v(a_i)\ge i\right\}.
\]
Congruences in these rings refer to coefficients. In particular
membership in $5^h\mathcal D$ means that the coefficient of $t^i$
has valuation at least $h+i$. Translations by integers preserve
both rings, by the binomial theorem. Substitution of $5t+i$ for
the variable sends $\mathcal T$ into $\mathcal D$. A member of
$\mathcal D$ with unit constant term has an inverse in $\mathcal D$,
by geometric expansion of the part of positive degree after division
by the constant. Let $\mathcal L$ be the ring of integral
$1$-Lipschitz functions on $\mathbb Z_5$. Thus $f\in5^h\mathcal L$
implies both $v(f(x))\ge h$ and
$v(f(x)-f(y))\ge h+v(x-y)$. In particular
$\mathcal D\subseteq\mathcal T\subseteq\mathcal L$ on evaluation.

Set
\[
 \theta_b(t)=t^3\frac{U_b(t-1)}{U_b(t)}\quad(t\ge1),\qquad
 \theta_b(0)=0,\qquad n_b=3b+3,\qquad
 k_b(t)=\frac{g_b(t)-1}{5^{n_b}} .
\]
The ratio $\theta_b$ uses two adjacent indices of $U_b$, whereas
$w_b$ in the proof of Theorem~\ref{thm:global-root-acceleration}
uses adjacent indices of $u$. We shall use a recurrence whose
second coordinate divided by the first is $\theta_b$.

\begin{theorem}\label{thm:normalized-scalar-five}
There are $P_b=(A_b,B_b)\in\mathcal T\times\mathcal T^\times$
such that
\[
 (t+1)^3 U_b(t+1)=A_b(t)U_b(t)+B_b(t)t^3 U_b(t-1)
 \qquad(t\ge0),
\]
with the second summand zero at $t=0$. They can be chosen so that
\begin{equation}\label{eq:scalar-row-gain}
 R_b:=\frac{P_{b+1}-P_b}{5^{n_b}}\in\mathcal T^2,\qquad
 R_{b+1}-R_b\in5^{b+1}\mathcal T^2\qquad(b\ge0).
\end{equation}
\end{theorem}
\begin{proof}
\emph{Compression and change of the second coordinate.}
Start with
\[
 P_0=((2t+1)(9t^2+9t+3),27),\quad
 C(P)=\begin{pmatrix} A&B\\1&0\end{pmatrix},\quad
 J(P,t)=\operatorname{diag}((t+1)^{-3},(t+1)^3)C(P)(t)
\]
for $P=(A,B)$. The state at height $b$ is
$\widehat{\mathbf v}_b(t)=(U_b(t),t^3U_b(t-1))^{\mathsf t}$
and the step uses $J(P_b,t)$. Form
\[
 T_a(P,t)=J(P,5t+a-1)\cdots J(P,5t),\qquad
 N(P,t)=C(P)(5t+4)T_4(P,t),
\]
where $0\le a\le4$ and $T_0=I$. All entries lie in $\mathcal D$,
since the only denominators in $T_a$ are powers of $5t+i$ with
$1\le i\le4$. The determinant $\delta=\det N$ is a unit of
$\mathcal D$, being the product of the five translates of $-B$.

For $P=P_b$ the matrix of the compressed step, before changing
the second coordinate and before applying the diagonal of $J$, is
\[
 \widetilde C(t)=
 \begin{pmatrix}N_{11}/125&N_{12}\\N_{21}&125N_{22}\end{pmatrix}.
\]
Indeed the state before the change is
$\widetilde{\mathbf v}(t)=(U_{b+1}(t),t^3 U_b(5t-1))^{\mathsf t}$
and $\widehat{\mathbf v}_b(5t)=\operatorname{diag}(1,125)
\widetilde{\mathbf v}(t)$. The argument at $t=0,1,2$ in
Lemma~\ref{lem:five-block-recurrence} applies verbatim because
$U_{b+1}(t)$ is a unit. More explicitly $N_{11}(t)U_{b+1}(t)$
is divisible by $125$ at these points by the first row of the
step after multiplication by $125(t+1)^3$. Terms of degree
at least three in $N_{11}$ already have this divisibility, and
the determinant $2$ for the remaining coefficients is a unit.
Thus $N_{11}/125\in\mathcal T$. As
$\delta=N_{11}N_{22}-N_{12}N_{21}$ is a unit, $N_{12}$ has
unit constant term.

For any series $f$ write $f^-(t)=f(t-1)$. Define
\[
 \sigma(P,t)=125t^6\,N_{22}^-/N_{12}^-,
 \qquad \tau(P,t)=-\delta^-/N_{12}^- .
\]
Solving the first row of the compressed step at $t-1$ for the
previous second entry gives
$(t^3 U_{b+1}(t)-\widetilde C_{11}^- U_{b+1}(t-1))/N_{12}^-$.
Substituting into the second row gives
\[
 \widetilde{\mathbf v}(t)=
 \begin{pmatrix}1&0\\ \sigma(P,t)&\tau(P,t)\end{pmatrix}
 \widehat{\mathbf v}_{b+1}(t).
\]
At zero the two second coordinates vanish. Hence the desired
recursion for the pairs is $P_{b+1}=\mathcal C(P_b)$ with
\[
 \mathcal C(P)=(N_{11}/125+N_{12}\sigma,\,N_{12}\tau).
\]
It is in $\mathcal T\times\mathcal T^\times$. Also put
\[
 F_a(P)=T_{a,11}+125T_{a,12}\sigma,\qquad
 D_a(P)=125T_{a,12}\tau .
\]
The first coordinate after $a$ steps from $5t$ gives
\begin{equation}\label{eq:normalized-prefix-five}
 \mathcal A_{b,a}(t):=\frac{U_b(5t+a)}{U_{b+1}(t)}
     =F_a(P_b)(t)+D_a(P_b)(t)\theta_{b+1}(t).
\end{equation}

\emph{Coefficient estimates for the four operations.}
In order, the two entries of $\mathcal C$ and the two functions
$F_a,D_a$ belong to $5^\nu\mathcal D$ for
\begin{equation}\label{eq:operation-cost-five}
 \nu=-3,\quad0,\quad0,\quad3 .
\end{equation}
Indeed $t^6\mathcal D\subset5^{-6}\mathcal D$, so
$\sigma\in5^{-3}\mathcal D\cap125\mathcal T$ and
$\tau\in\mathcal D^\times$. Each bound in
\eqref{eq:operation-cost-five} also holds for the divided difference
\[
 \mathcal Q_H(P,P',V)=\frac{H(P')-H(P)}{5^m},
 \qquad P'-P=5^mV,\quad V\in\mathcal T^2,\quad m\ge0,
\]
where $H$ is the corresponding operation and $P,P'$ are pairs
in the construction. Moreover changing all three arguments by
members of $5^c\mathcal T^2$ changes this divided difference by
a member of $5^{c+\nu}\mathcal D$, even if the two values of
$m$ differ. To check this, use the divided difference of a
translated input $A(5t+i)$ or $B(5t+i)$, namely the corresponding
entry of $V(5t+i)$. It lies in $\mathcal D$ and changes by
$5^c\mathcal D$. A fixed factor has difference zero. For products
and unit inverses use
\[
 \mathcal Q_{fg}=f(P')\mathcal Q_g+\mathcal Q_f\,g(P),
 \qquad
 \mathcal Q_{1/f}=-\mathcal Q_f/(f(P')f(P)).
\]
The latter operation is used only for units of $\mathcal D$.
Applying these rules to $T_a,N,\delta$ and then $\sigma,\tau$
proves the bounds with precisely the same factors $125,t^6$
and $1/125$ as in the undifferenced expressions. In particular
the expressions for the divided differences have no further
dependence on $m$.

\emph{Function estimates.}
All products and quotients below with unit denominators are
formed in $\mathcal L$. To see this first for $\theta_b$, the
same elimination at $t-1$ in the original block matrix $\mathsf C_b$
of Lemma~\ref{lem:five-block-recurrence} gives
\begin{equation}\label{eq:theta-raw}
 \theta_b(t)=
 \frac{t^6 \mathsf C_{b,22}(t-1)-\mathsf C_{b,12}(t-1)w_b(t)}
      {\det \mathsf C_b}.
\end{equation}
The formula includes $t=0$, and \eqref{eq:ratio-jet} gives the
Lipschitz property of $w_b$. Put $V_b=U_b/u=\prod_{i<b}g_i$
on nonnegative integers, where the empty product is $1$.
By Proposition~\textup{I.15.15},
$\mathcal H_{b+1}/u\in\mathcal L$. Inducting on $b$ using
\[
 k_b=\frac{\mathcal H_{b+1}/u}{V_b},\qquad
 g_b=1+5^{n_b}k_b,\qquad V_{b+1}=V_b g_b
\]
proves the assertions for all these functions. Furthermore
\[
 k_{b+1}-k_b\in5^{b+1}\mathcal L,\qquad
 \theta_{b+1}-\theta_b=
 5^{n_b}\theta_b\frac{k_b^--k_b}{g_b}.
\]
For the first inclusion use
$(\mathcal H_{b+2}-\mathcal H_{b+1})/u
=-5^{b+1}E_{b+1,b+2}/u$ and
$V_{b+1}^{-1}-V_b^{-1}\in5^{n_b}\mathcal L$.
The second identity follows by division at positive integers
and extends by continuity. Subtracting the normalized scalar
recurrences at two heights now gives
\begin{align}
 (A_{b+1}-A_b)+(B_{b+1}-B_b)\theta_b
 &=5^{n_b}S_b, \label{eq:scalar-function-five}\\
 S_b(t)&=\frac{(A_b+B_b\theta_b)(k_b(t+1)-k_b)
                 -B_{b+1}\theta_b(k_b^--k_b)}{g_b}. \notag
\end{align}
Indeed the quotient $U_{b+1}(t+1)/U_{b+1}(t)$ is the corresponding
quotient at height $b$ times $g_b(t+1)/g_b(t)$.

\emph{Two finite rank computations.}
For every $b$, the function $\theta_b$ agrees with $\theta_0$
modulo $125$ by the preceding difference formula. Starting from
$u(0)=1$, $u(1)=3$, the recurrence \textup{(I.34)} in
integers through $14$ gives the table of $\theta_b$ modulo $125$
by multiplying $t^3u(t-1)$ by the inverse of $u(t)$.
\[
 \begin{array}{c|rrrrr}
 a&0&1&2&3&4\\\hline
 a&0&42&112&6&64\\
 a+5&0&52&82&51&39\\
 a+10&0&37&102&96&64
 \end{array}
\]
Here the first column of each data row denotes the argument.
For $P,Q\in\mathcal T$ consider $f=P+Q\theta_b$. Set
$\nabla f=f(10)-2f(5)+f(0)$. We claim
\[
 \begin{array}{c|c|c}
 (\deg\overline P,\deg\overline Q)\text{ bounded by}
      &\text{hypothesis}&\text{conclusion}\\\hline
 (5,2)& f\in5\mathcal L&\overline P=\overline Q=0\\
 (6,3)& f\in5\mathcal L,\ \nabla f\in125\mathbb Z_5&\overline P=\overline Q=0
 \end{array}
\]
with bars denoting coefficient reduction. To make both calculations
explicit let $W_{d,e}(t)=(1,t,\ldots,t^d,\theta_b(t),\ldots,
t^e\theta_b(t))$, with the last part including every exponent
from zero to $e$. Take the five rows $W_{d,e}(a)$ followed by
the five rows $(W_{d,e}(a+5)-W_{d,e}(a))/5$, in order $0\le a\le4$.
For $(5,2)$ omit the difference at $a=3$. For $(6,3)$ keep all
ten rows and append
$(W_{6,3}(10)-2W_{6,3}(5)+W_{6,3}(0))/50$.
The hypotheses make the corresponding data of $f$ vanish modulo
five. The rows depend only on the reduced coefficients of $P,Q$:
for the second difference, $\theta_b$ has integral first and
second differences after division by $5$ and $50$, respectively,
by the table and the product rule. The same holds for each
monomial times $\theta_b$, using the binomial theorem. For clarity,
the larger matrix modulo five is
\[
 \left(\begin{array}{*{11}{c}}
 1&0&0&0&0&0&0&0&0&0&0\\
 1&1&1&1&1&1&1&2&2&2&2\\
 1&2&4&3&1&2&4&2&4&3&1\\
 1&3&4&2&1&3&4&1&3&4&2\\
 1&4&1&4&1&4&1&4&1&4&1\\
 0&1&0&0&0&0&0&0&0&0&0\\
 0&1&2&3&4&0&1&2&4&1&3\\
 0&1&4&2&2&0&2&4&0&4&1\\
 0&1&1&2&3&0&3&4&3&2&0\\
 0&1&3&3&1&0&4&0&4&2&2\\
 0&0&1&0&0&0&0&0&0&0&0
 \end{array}\right).
\]
The smaller matrix deletes rows $9,11$ and columns $7,11$,
numbering from one. Their determinants modulo five are $4$ and
$3$, respectively. This proves the two implications.

\emph{The two inductions.}
Suppose $P_b-P_{b-1}\in5^{3b}\mathcal T^2$ when $b\ge1$.
Then \eqref{eq:operation-cost-five} applied to the difference
of the two compressed pairs gives
\[
 A_{b+1}-A_b\in5^{3b-3}\mathcal D,\qquad
 B_{b+1}-B_b\in5^{3b}\mathcal D .
\]
These bounds also hold at $b=0$ by the displayed $P_0$.
If the least coefficient valuation $h$ in the pair of
differences were below $n_b$, dividing by $5^h$ would give integral
series of reduced degrees at most $h-3b+3\le5$ and
$h-3b\le2$, where a negative bound forces zero reduction.
By \eqref{eq:scalar-function-five} their combination belongs to
$5\mathcal L$. The first rank computation contradicts minimality
of $h$. This proves $R_b\in\mathcal T^2$.

We now have $S_{b+1}-S_b\in5^{b+1}\mathcal L$ by the formula
for $S_b$, since each factor changes by a member of this ideal.
Subtracting the two equations after division by the respective
$5^{n_b}$ gives
\[
 (R_{b+1}-R_b)\binom{1}{\theta_b}\in5^{b+1}\mathcal L .
\]
Here replacing $\theta_{b+1}$ by $\theta_b$ costs a term of
$5^{n_b}\mathcal L$. Put $E_b^*=R_{b+1}-R_b$, already integral.

To use the last row of the larger matrix, put
$l_b=(k_{b+1}-k_b)/5^{b+1}\in\mathcal L$. We claim
\begin{equation}\label{eq:auxiliary-three-values}
 l_b(11)-2l_b(6)+l_b(1)\equiv0\pmod{25}.
\end{equation}
In fact $V_b\equiv1\bmod125$ and $V_{b+1}-V_b\in5^{n_b}\mathcal L$,
so, since $n_b-b-1=2b+2\ge2$,
\[
 l_b\equiv
 \frac{\mathcal H_{b+2}-\mathcal H_{b+1}}{5^{b+1}u}
 =5Z_{b+1}-Z_b\pmod{25}
\]
on the exceptional disc, with $Z_b=(Y_\infty-Y_{b+1})/5^b$
and $Y_1=0$. The congruence $Z_{b+2}\equiv Z_b\bmod5^b$
in Theorem~\ref{thm:global-root-acceleration} shows that
$l_{b+2}\equiv l_b\bmod25$ for $b\ge2$. The complete check is
therefore
\[
\begin{array}{c|r|rrr}
 b&E&l_b(1)&l_b(6)&l_b(11)\\\hline
 0&9&5&20&10\\
 1&13&7&2&22\\
 2&17&13&18&23\\
 3&21&12&7&2
\end{array}
\]
where entries in the last three columns are modulo $25$.
At $t=1,6,11$ evaluate $U_i(t)$ for $i=b,b+1,b+2$
modulo $5^E$ using Section~\ref{sec:alpha-digits}. Divide each
successive entry by its predecessor, a unit, and subtract one.
Divide the two differences by $5^{3b+3}$ and $5^{3b+6}$,
respectively, then subtract the first quotient from the second
and divide by $5^{b+1}$. Since $E=4b+9$, two digits remain.
The calculation is included in \texttt{r5\_alpha\_plus\_checks.py}.

For $t=0,5,10$ one has $\theta_b(t)\equiv0\bmod125$.
Moreover $k_b(5t)=125 k_{b+1}(t)$ and
$l_b(5t)=625 l_{b+1}(t)$, by the definitions. In the expression
for $S_{b+1}-S_b$, divide by $5^{b+1}$. The changes of $A_b$,
$B_{b+1}$, $\theta_b$ and $1/g_b$ before division all belong to
$5^{n_b}\mathcal L$, so these changes vanish modulo $25$ after
division. The change of $k_b$ contributes $l_b$, and the term
containing $\theta_b$ vanishes at the three points. Replacing the
row difference by its product with $(1,\theta_b)^{\mathsf t}$
uses the same bound for $\theta_{b+1}-\theta_b$. Consequently
\[
 \frac{E_b^*(t)}{5^{b+1}}\binom1{\theta_b(t)}
 \equiv A_b(t)\big(l_b(t+1)-l_b(t)\big)
 \equiv A_b(t)l_b(t+1)\pmod{25}
 \qquad(t=0,5,10).
\]
Here division is of the scalar product, already known to be
divisible by $5^{b+1}$. The values of $A_b(5z)$ are affine in
$z$ modulo $25$ by integrality of its coefficients. Those of
$l_b(5z+1)$ for $z=0,1,2$ are affine modulo $25$ by
\eqref{eq:auxiliary-three-values}. Both slopes are divisible by
five, the second by the Lipschitz bound. Their product is still
affine modulo $25$, giving
\[
 \nabla\left(E_b^*\binom1{\theta_b}\right)\in5^{b+3}\mathbb Z_5 .
\]

We prove by induction that $E_b^*\in5^{b+1}\mathcal T^2$.
The two entries of $E_0^*$ are in $5^{-6}\mathcal D$ and
$5^{-3}\mathcal D$, since $R_0,R_1$ both have these bounds by
the first induction. For $b\ge1$, assume
$E_{b-1}^*\in5^b\mathcal T^2$. The two triples
$(P_{b-1},P_b,R_{b-1})$ and $(P_b,P_{b+1},R_b)$
differ by $5^b\mathcal T$ in every entry. For the operation
$\mathcal C$ their divided differences are $125R_b$ and
$125R_{b+1}$. Thus in all cases the two entries of $E_b^*$
belong to $5^{b-6}\mathcal D$ and $5^{b-3}\mathcal D$.
If their least coefficient valuation $h$ were at most $b$,
division by $5^h$ would give reduced degrees at most $6,3$.
Their combination with $\theta_b$ would belong to
$5^{b+1-h}\mathcal L\subseteq5\mathcal L$, with second difference
at zero divisible by $5^{b+3-h}$ and thus by $125$.
The second rank computation excludes this, proving the induction.
\end{proof}

\subsection{A uniform second-order expansion}\label{sec:uniform-jets-five}
Call an integral function $f$ on $\mathbb Z_5$ a member of
$\mathcal J$ if at every $x$ there are $c_1,c_2\in\mathbb Z_5$
such that
\begin{equation}\label{eq:jet-class-five}
 f(x+h)=f(x)+c_1h+c_2h^2+e,\qquad v(e)\ge3l
 \quad (h\in5^l\mathbb Z_5,\ l\ge0).
\end{equation}
Use $\mathcal J^*$ for the stronger bounds $v(c_i)\ge i$ and
$v(e)\ge3(l+1)$. Both classes are rings, since every discarded
monomial in the product has degree at least three. Reciprocals
of unit-valued functions are in the same class. Indeed, for
$y=f(x)$ and $z=f(x+h)-f(x)$ use
\[
 (y+z)^{-1}=y^{-1}-zy^{-2}+z^2y^{-3}
                         -z^3/(y^3(y+z)).
\]
Translation preserves both classes. We have
$\mathcal T\subseteq\mathcal J$, $\mathcal D\subseteq\mathcal J^*$
by Taylor expansion, and $125\mathcal J\subseteq\mathcal J^*$.
The class $\mathcal J$ is closed under uniform limits. At each
$x$, take a convergent subsequence of the two coefficients in
the compact space $\mathbb Z_5^2$ and pass to the limit in
\eqref{eq:jet-class-five}.

\begin{theorem}\label{thm:jet-uniform-five}
On $\mathbb Z_5$ the functions $k_b$ and
$(k_{b+1}-k_b)/5^{b+1}$ belong to $\mathcal J$ for every $b\ge0$.
In particular, on the exceptional disc,
\[
 Y_\infty\in\mathcal J,\qquad
 Z_j\in\mathcal J,\qquad Z_j=5^{-j}(Y_\infty-Y_{j+1}) .
\]
Here membership on the disc means that the functions are
restrictions of members of $\mathcal J$.
\end{theorem}
\begin{proof}
We give the rule used below for recursions in the first digit.
Suppose that an integral family $f_b$ has formulas for
$f_b(5t+a)$ in terms of known members of $\mathcal J^*$ and
$125 f_{b+1}(t+c)$ for finitely many integer shifts $c$, using
sums, products and inverses with unit denominators. Then
$f_b\in\mathcal J$ for all $b$. To check this, first require
\eqref{eq:jet-class-five} at one fixed $l$ with coefficients
allowed to depend on $l$. At $l=0$ take both zero. Given
approximations at $l$, multiplying by $125$ gives the starred
bounds at this same $l$. Use the ring operations just proved,
through degree two, to obtain the starred bounds for
$f_b(5t+a)$ as a function of $t$. Substituting the increment
$h/5$ for $h\in5^{l+1}\mathbb Z_5$ gives the required integral
coefficients at level $l+1$. This fixes the recursive choices.
At every $b,x$ the choices at $l,l+1$ differ in coefficient
$i$ by a multiple of $5^{3l-i(l+1)}$, by testing the two
increments $5^{l+1},2\cdot5^{l+1}$ as in \eqref{eq:ratio-jet}.
Thus the two coefficients converge. Their limits obey the
same recursion since the constant terms in the denominators
are units and division of the coefficients by $5^i$ is
continuous. Starting with these integral limits at $l=0$,
the same induction proves \eqref{eq:jet-class-five} at every
level with the limiting coefficients.

By \eqref{eq:theta-raw} and \eqref{eq:ratio-jet},
$\theta_b\in\mathcal J$. For the latter formula, which was
derived first on integers, the coefficients extend by continuity:
evaluating at $h=5^l,2\cdot5^l$ determines coefficient $i$
to precision $3l-il$ by a matrix of determinant $2$ after
removing the column factors. Thus the coefficients are uniform
limits of continuous functions, as $w_b$ already extends by
its Lipschitz bound.

Fix $a$ and abbreviate $F_b=F_a(P_b)$, $D_b=D_a(P_b)$,
$\mathcal A_b=\mathcal A_{b,a}$. By
\eqref{eq:normalized-prefix-five}, $\mathcal A_b$ is a unit-valued
member of $\mathcal J^*$, because $F_b\in\mathcal D$ and
$D_b\in125\mathcal D$. Write
\[
 F_b^\circ=(F_{b+1}-F_b)/5^{n_b},\quad
 D_b^\circ=(D_{b+1}-D_b)/5^{n_b},\quad
 L_b=\frac{\mathcal A_{b+1}-\mathcal A_b}{5^{n_b}\mathcal A_b},
 \qquad I_b=\frac{\mathcal A_{b+1}}{\mathcal A_b}.
\]
The divided difference estimates of
Theorem~\ref{thm:normalized-scalar-five} with the triple
$(P_b,P_{b+1},R_b)$ show that
\begin{align*}
 &F_b^\circ\in\mathcal D,\quad D_b^\circ\in125\mathcal D,\\
 &(F_{b+1}^\circ-F_b^\circ)/5^{b+1}\in\mathcal D,\qquad
 (D_{b+1}^\circ-D_b^\circ)/5^{b+1}\in125\mathcal D .
\end{align*}
The second line uses the second assertion of
\eqref{eq:scalar-row-gain} to compare the two triples.

The product $g_b(5t+a)=I_b(t)g_{b+1}(t)$ and subtraction of
\eqref{eq:normalized-prefix-five} at consecutive heights give
\begin{align}
 k_b(5t+a)&=L_b+125 I_b k_{b+1},\label{eq:k-digit-five}\\
 \mathcal A_b L_b&=F_b^\circ+D_b^\circ\theta_{b+1}
 +D_{b+1}\theta_{b+1}
       \frac{125(k_{b+1}^--k_{b+1})}{1+5^{n_{b+1}}k_{b+1}} .
 \label{eq:l-digit-five}
\end{align}
All functions on the right are evaluated at $t$. In deriving
the last term we used $n_{b+1}-n_b=3$ and the formula for
$\theta_{b+2}-\theta_{b+1}$. The factor
$D_{b+1}\theta_{b+1}$ is in $\mathcal J^*$, as is
$D_b^\circ\theta_{b+1}$. Thus the rule for first digits proves
$k_b\in\mathcal J$. It follows also that $L_b\in\mathcal J^*$.

For clarity put $\Delta_b f=(f_{b+1}-f_b)/5^{b+1}$ for any
indexed family and set $l_b=\Delta_b k$, an integral function
by the estimates in the preceding proof. We show that the rule
applies a second time. The product and inverse rules are
\[
 \Delta_b(fg)=(\Delta_b f)g_{b+1}+f_b\Delta_b g,\qquad
 \Delta_b(1/f)=-\Delta_b f/(f_b f_{b+1}) .
\]
We have $\Delta_b\mathcal A=5^{n_b-b-1}\mathcal A_b L_b\in
\mathcal J^*$, so $\Delta_b I\in\mathcal J^*$ by these rules
and $(\mathcal A_{b+2}-\mathcal A_{b+1})/5^{b+1}
=5\Delta_{b+1}\mathcal A$. The change of $\theta_{b+1}$ divided
by $5^{b+1}$ belongs to $5^{n_{b+1}-b-1}\mathcal J$ by the formula
for its difference. The change of $D_{b+1}$ divided by $5^{b+1}$
belongs to $125\mathcal D$ since it equals
$5^{n_{b+1}-b-1}D_{b+1}^\circ$. These facts and the two estimates
for $F_b^\circ,D_b^\circ$ show that the divided differences
of the first two terms of \eqref{eq:l-digit-five} and of the
prefactor $D_{b+1}\theta_{b+1}$ are in $\mathcal J^*$.
The denominator in the fraction is $g_{b+1}$, whose change
divided by $5^{b+1}$ is
$5^{n_{b+1}-b-1}(125 k_{b+2}-k_{b+1})\in\mathcal J^*$.
The numerator changes, after division by $5^{b+1}$, by
$625(l_{b+1}^--l_{b+1})$. Consequently $\Delta_b L$
uses only known members of $\mathcal J^*$ and the allowed
multiples of $l_{b+1}$ at shifts $0,-1$. Finally
\[
 l_b(5t+a)=\Delta_b L+125(\Delta_b I)k_{b+2}
                           +625 I_b l_{b+1}.
\]
This proves $l_b\in\mathcal J$ by the same rule.

Write $H_b^*=\mathcal H_{b+1}/u=V_b k_b$. The products $V_b$
belong to $\mathcal J$ and
\[
 5^{-b-1}(H_{b+1}^*-H_b^*)
   =V_b\big(l_b+5^{n_b-b-1}k_b k_{b+1}\big)\in\mathcal J .
\]
Thus $H_b^*$ converges uniformly to a member $H_\infty^*$ of
$\mathcal J$. For $Z_j=(H_j^*-H_\infty^*)/5^{j+1}$ sum the
last divided differences starting at $b=j$ with factors
$-5^{b-j}$ and use uniform closure. This includes $j=0$,
where $Z_0=Y_\infty$.
\end{proof}

\section{Exact two-root precision and a three-root formula}
\label{sec:sharp-root-five}
\begin{theorem}\label{thm:sharp-root-five}
For $j\ge1$ set $s=j+1$ and $\epsilon=j\bmod2$. There are
$\lambda_\epsilon,\mu_\epsilon\in\mathbb Z_5$ independent of $j$
with $\lambda_\epsilon\equiv(-1)^\epsilon\bmod5$ and
$(\mu_0,\mu_1)\equiv(2,1)\bmod5$, such that
\begin{equation}\label{eq:universal-root-expansion}
 \alpha_s\equiv\alpha_\infty+\lambda_\epsilon5^j
              +\mu_\epsilon5^{2j}\pmod{5^{3j}} .
\end{equation}
For every such $j$ one has
\begin{align}
 v(25\alpha_s-\alpha_{s+2}-24\alpha_\infty)&=2j+2,
                         \label{eq:two-root-sharp}\\
 \alpha_{s+4}-650\alpha_{s+2}+15625\alpha_s
 &\equiv14976\alpha_\infty\pmod{5^{3j+6}} .
                         \label{eq:three-root-sharp}
\end{align}
No assumption about the digits of $\alpha_\infty$ is made.
\end{theorem}
\begin{proof}
Put $x=\alpha_\infty$, $q=5^j$, $h=\alpha_s-x$.
Corollary~\textup{I.15.20} gives $v(h)=j$.
Theorem~\ref{thm:jet-uniform-five} at $x$ gives
\[
 Y_\infty(x+h)\equiv d h+e h^2\pmod{5^{3j}},
 \qquad d\equiv2\pmod5,\quad e\in\mathbb Z_5 .
\]
The linear coefficient is the derivative, whose residue is given
by Theorem~\ref{thm:global-root-acceleration}.

We describe the dependence of $Z_j$ on the parity to second
order. For $\epsilon=0,1$ and $i=1,2$ put
\[
 W_{\epsilon,i}(y)=([z^i]\mathcal K_\epsilon(z,y))X(y)
\]
using the row in Proposition~\textup{I.15.15} and the column
$X$ of Theorem~\textup{I.15.16}. These functions are in
$\mathcal L$. We claim that, uniformly for $y\in1+5\mathbb Z_5$,
\[
 Z_j(y)\equiv W_{\epsilon,1}(y)+q W_{\epsilon,2}(y)
                    \pmod{5^{2j}}.
\]
For positive integral $y$ use
\[
 \frac{\mathcal H_{j+1}(y)}{u(y)}
 = c_5 y^3\,u(5^j y)/u(y)+5\mathcal K_\epsilon(q,y)X(y)
\]
and subtract its limiting expression. The difference of
$u(5^j y)$ from its limit is divisible by $5^{3j+3}$, by
summing the successive increments. The two constant rows of
$\mathcal K_\epsilon$ agree after evaluation by
Proposition~\textup{I.15.15}. Division by $5q$ leaves an
error divisible by $5^{2j+2}$ from the first term. The powers
of $q$ of degree at least three in the second term give a
multiple of $5^{2j}$ after division. Continuity proves the claim
on the disc.

It follows that $W_{\epsilon,1}$ is a uniform limit of $Z_j$
along the chosen parity. Theorem~\ref{thm:jet-uniform-five}
and uniform closure give
\[
 W_{\epsilon,1}(x+h)\equiv a_\epsilon+b_\epsilon h
                 \pmod{5^{2j}},\quad
 W_{\epsilon,2}(x+h)\equiv c_\epsilon\pmod{5^j},
\]
where $a_\epsilon=W_{\epsilon,1}(x)$,
$c_\epsilon=W_{\epsilon,2}(x)$ and $b_\epsilon$ is the derivative
of $W_{\epsilon,1}$ at $x$. This derivative is integral by the
Lipschitz bound. The quadratic term absorbed into the first error
has integral coefficient by \eqref{eq:jet-class-five}.

As $Y_{j+1}(x+h)=0$, the equation $Y_\infty(x+h)=q Z_j(x+h)$
now gives
\[
 d h+e h^2\equiv q a_\epsilon+q b_\epsilon h+q^2 c_\epsilon
                                    \pmod{5^{3j}} .
\]
Since $3j\ge2j$, putting $\lambda_\epsilon=a_\epsilon/d$
gives $h\equiv q\lambda_\epsilon\bmod5^{2j}$. Substitution in
$qh$ and $h^2$ costs errors divisible by $5^{3j}$. This proves
\eqref{eq:universal-root-expansion} with
\[
 \mu_\epsilon=
 (b_\epsilon\lambda_\epsilon+c_\epsilon-e\lambda_\epsilon^2)/d .
\]
The residue of $\lambda_\epsilon$ follows from
Proposition~\ref{prop:root-direction}.

For the three-root formula the polynomial
$(X-25)(X-625)$ annihilates both nonconstant terms when the
shift is $s\mapsto s+2$. The errors at $s,s+2,s+4$ have
valuations at least $3j,3j+6,3j+12$. Their multipliers
$15625,-650,1$ have valuations $6,2,0$, respectively. This
proves \eqref{eq:three-root-sharp}. For two roots we find
\[
 25\alpha_s-\alpha_{s+2}-24x
        \equiv -600\mu_\epsilon5^{2j}\pmod{5^{3j+2}} .
\]
For $j\ge1$ the modulus exponent is at least $2j+3$ and
$-600/25=-24\equiv1\bmod5$.

It remains to determine the two quadratic residues. The entries in the middle three columns below
are the least residues modulo $5^n$ for $n=2j+3$. In the last
column the combination in \eqref{eq:two-root-sharp} is divided
by $5^{2j+2}$ and reduced modulo five.
\[
\begin{array}{c|r|r|r|r|r}
 j& n&\alpha_{j+1}&\alpha_{j+3}&x&\text{quotient}\\\hline
 1&5&1791&2171&2921&1\\
 2&7&64946&75421&40421&2\\
 3&9&736546&1584171&196671&1
\end{array}
\]
The column for $x$ is obtained by reducing $M_{68}$ of
Corollary~\ref{cor:root68}. Here is a direct certificate for
the other two columns, using the grid of
Section~\ref{sec:alpha-digits}. For each proposed entry $m$
at height $r$ use precision $E=3r+n+1$ and compute
\[
 5^{3r-3}(u(5m)-u(m))+u(5^{r-1}m)-u(5^rm)
                  \pmod{5^E}.
\]
For the three successive rows the precision pairs are
$(12,18),(17,23),(22,28)$ and the residue pairs are all
$(0,0)$. To reproduce them, start the coefficient vector at
zero, add $-5^{3r-3},5^{3r-3},1,-1$ at positions $0,1,r-1,r$
respectively, adding both contributions at position one when
$r=2$. Apply the grid rule for the linear combination with
this vector. The code \texttt{r5\_alpha\_plus\_checks.py} runs
these six tests. Division by $5^{3r}$ gives the required
congruence of defects modulo $5^{n+1}$. Uniqueness in
Theorem~\textup{I.15.16} certifies the residues. The first two
rows give $\mu_1\equiv1$ and $\mu_0\equiv2$ modulo five.
The third repeats the check at odd parity. This proves
\eqref{eq:two-root-sharp} for all $j$.

The three-root bound is sharp as a uniform statement, although
the valuation can be larger. Write $n=3j+7$ and let $T_j$ be
the left side of \eqref{eq:three-root-sharp} minus $14976x$.
The successive columns give the finite roots modulo $5^{n-6}$,
$5^{n-2}$ and $5^n$, respectively, then $x$ modulo $5^n$.
The last column is $T_j/5^{n-1}$ modulo five.
\[
 \begin{array}{c|r|r|r|r|r}
 j&\alpha_s&\alpha_{s+2}&\alpha_{s+4}&x&\text{quotient}\\\hline
 1&541&345921&7443546&6056046&2\\
 2&64946&26091046&194431046&250196671&3\\
 3&736546&905881046&149454806046&97906446671&0
 \end{array}
\]
The precisions account for the valuations of the weights.
Use the same certificate at each required precision $q'$ with
$E=3r+q'+1$. The nine grid exponents are $(11,21,29)$,
$(17,27,35)$ and $(23,33,41)$, all with residue zero.
Thus equality holds in both parities at $j=1,2$, while $j=3$
has at least one additional digit.
\end{proof}

In particular the three-root combination of
Theorem~\ref{thm:finite-root-acceleration} approximates
$\alpha_\infty$ to the stated precision for every limiting digit
pattern compatible with the transfers. Consecutive instances of
\eqref{eq:three-root-sharp} at the same parity imply
\eqref{eq:root-obstruction} with precision $3j+6$.
Thus that proposed obstruction cannot decide the integer question.
The sharper estimates apply to the actual finite roots, which must
be computed to sufficient precision. They do not prove eventual
vanishing or recurrent nonvanishing of the limiting digits.

\subsection{Exact fourth differences and the limit of quadratic regularity}
\label{sec:root-regularity-boundary}
For a function $f$ define
$\Delta_h^r f(x)=\sum_{i=0}^r(-1)^{r-i}\binom ri f(x+ih)$.
The uniform quadratic expansion has a sharp obstruction at the
next degree.

\begin{theorem}\label{thm:root-regularity-boundary}
For every $x\in1+5\mathbb Z_5$, $j\ge1$ and
$z\in\mathbb Z_5^\times$,
\[
 v\big(\Delta_{5^jz}^4Y_\infty(x)\big)
 =v\big(\Delta_{5^jz}^4Y_2(x)\big)=3j .
\]
In particular neither function has a Taylor expansion through
degree three with remainder $o(|h|_5^3)$ at any point of this disc.
\end{theorem}
\begin{proof}
Write $\omega(y)=\theta_0(y)\bmod5$, with values $(0,2,2,1,4)$
on residues $0,\ldots,4$. We first prove the existence of
$P\in\mathcal D$ and a constant $d\in\mathbb Z_5$, depending
on the function and the digit $a$, such that
\begin{equation}\label{eq:boundary-first-digit}
 f(5t+a)\equiv P(t)+125d\,\theta_0(t)\pmod{5\mathcal J^*}.
\end{equation}
We need this for $f=\theta_0$ at every digit and $f=Y_2$ at
$a=1$. The congruence is stronger than agreement of values
modulo five. It controls all remainders in the definition of
$\mathcal J^*$. We use
$125\mathcal J\subseteq\mathcal J^*$ and
$\theta_b-\theta_0\in125\mathcal J$. The latter follows by summing
the difference identity for $\theta_b$ in the proof of
Theorem~\ref{thm:normalized-scalar-five}, since all $k_b$ are in
$\mathcal J$. Also, for $P_1\in\mathcal D$,
$125P_1\theta_0\equiv125P_1(0)\theta_0\bmod5\mathcal J^*$,
as $P_1-P_1(0)\in5\mathcal T$.

For $\theta_0$ the two entries of
\[
 T_a(P_0,t)
 \binom{1}{125(\sigma(P_0,t)+\tau(P_0,t)\theta_1(t))}
\]
have ratio (second over first) equal to $\theta_0(5t+a)$.
Each entry has the form $P+125Q\theta_1$ with
$P,Q\in\mathcal D$, by \eqref{eq:operation-cost-five} and
$125\sigma\in\mathcal D$. The first entry has unit constant term
in its part $P$, since its value at $t=0$ is $u(a)$.
On taking the ratio, terms quadratic in $125\theta_1$ belong
to $125^2\mathcal J\subseteq5\mathcal J^*$. This proves
\eqref{eq:boundary-first-digit} by the preceding observations.

For $Y_2$ use the notation of Theorem~\ref{thm:jet-uniform-five}
at digit one. Since $Y_2=(k_0-g_0k_1)/5=-l_0-25k_0k_1$,
the compositions with $5t+1$ of $Y_2$ and $-l_0$ agree modulo
$5\mathcal J^*$. Indeed every $k_b(5t+1)$ belongs to
$\mathcal J^*$ by \eqref{eq:k-digit-five}. The digit formula
for $l_0$ gives
\[
 l_0(5t+1)\equiv (L_1-L_0)/5\pmod{5\mathcal J^*},
\]
since $625\mathcal J\subseteq5\mathcal J^*$ and
$(I_1-I_0)/5\in25\mathcal J^*$ by $I_b=1+5^{n_b}L_b$.
In \eqref{eq:l-digit-five} the last term belongs to
$125^2\mathcal J\subseteq25\mathcal J^*$. Expanding the inverse
of the denominator $F_b+D_b\theta_{b+1}$ to first order and
replacing $\theta_{b+1}$ by $\theta_0$ therefore gives
\[
 L_b\equiv\frac{F_b^\circ}{F_b}
   +\frac{D_b^\circ F_b-F_b^\circ D_b}{F_b^2}\theta_0
                                       \pmod{25\mathcal J^*}.
\]
The two coefficients are in $\mathcal D$ and $125\mathcal D$,
respectively. Their changes from $b=0$ to $b=1$ are in
$5\mathcal D$ and $625\mathcal D$, respectively, by the
divided difference estimates for $F_b,D_b,F_b^\circ,D_b^\circ$.
Taking the difference and dividing by five proves
\eqref{eq:boundary-first-digit}.

For each of these six digit identities let
$c=[t^3]P/125\bmod5$ and reduce $d$ modulo five. To compute the
pair $(c,d)$, at $t=0,\ldots,4$ the right side of
\eqref{eq:boundary-first-digit} is, modulo $625$, a quadratic
polynomial plus $125(ct^3+d\omega(t))$. This follows from
the starred remainder at radius one. The third and fourth
differences at zero of $\omega$ are $1,4$ modulo five and those
of $t^3$ are $1,0$ modulo five. Thus the two differences of the
left side divided by $125$ give $c+d,4d$ modulo five.
The entries below are obtained directly from
\textup{(I.34)} through $25\cdot21=525$, using
$\theta_0(x)=x^3u(x-1)/u(x)$ at $x>0$ and
$Y_2(x)=(125(u(5x)-u(x))-u(25x)+u(5x))/(5^7u(x))$.
\[
 \begin{array}{c|r|rrrrr|rr}
 f&a&\multicolumn{5}{c|}{f(5t+a)\bmod625,\quad t=0,\ldots,4}&c&d\\\hline
 \theta_0&0&0&375&375&500&125&0&4\\
 \theta_0&1&417&552&162&247&182&0&3\\
 \theta_0&2&487&82&477&422&42&1&4\\
 \theta_0&3&506&551&221&266&436&3&3\\
 \theta_0&4&64&414&564&14&264&2&4\\
 Y_2&1&195&5&465&575&335&0&2
 \end{array}
\]
Write $(c_a,\eta_a)$ for the five pairs in the columns $c,d$ for $\theta_0$.

For the digits $\delta_0=1,\delta_1,\ldots$ of $x$ put
$m_j=\sum_{i<j}\delta_i5^i$. Define $(p_j,q_j)$ in $\mathbb F_5^2$
by
\begin{equation}\label{eq:root-cubic-state}
 (p_1,q_1)=(0,2),\qquad
 (p_{j+1},q_{j+1})=(p_j+q_j c_{\delta_j},q_j \eta_{\delta_j}).
\end{equation}
For every $j\ge1$ there is a polynomial $Q_j$ of degree at most
two over $\mathbb Z_5$ such that for $y\in\mathbb Z_5$
\begin{equation}\label{eq:root-cubic-profile}
 Y_2(m_j+5^jy)\equiv
 Q_j(y)+5^{3j}(p_j y^3+q_j\omega(y))\pmod{5^{3j+1}}.
\end{equation}
To justify the iteration, apply the digit identities from the
lowest digit upward. At digit position $i<j$ the inner argument
has the form $t=t_0+5^{j-i-1}y$. Taylor expansion of
$P\in\mathcal D$ at $t_0$ has coefficients in degree $r$ divisible
by $5^r$, and its cubic coefficient divided by $125$ is $c$
modulo five, since indices above three contribute multiples of
$5^4$. Modulo $5^{3(j-i)+1}$ this gives a quadratic polynomial
in $y$ plus $5^{3(j-i)}cy^3$. The error in $5\mathcal J^*$ has
only its quadratic polynomial left at this precision.
The other term passes $125d$ times the next function to the
following digit. Each preceding step therefore multiplies
by $125$ times its own $d$. After $j$ steps only the residue
$\omega(y)$ is needed, with the accumulated coefficients exactly
as in \eqref{eq:root-cubic-state}. This proves
\eqref{eq:root-cubic-profile}.

Now $q_j$ is always nonzero. Apply the fourth difference with
step $z$ in the variable $y$, starting at $(x-m_j)/5^j$.
The polynomial terms disappear. The weights $1,-4,6,-4,1$
are all one modulo five and the five arguments run over all
residue classes. Hence the divided fourth difference is
$q_j(0+2+2+1+4)=4q_j\bmod5$, a unit.
Since $Y_\infty-Y_2=5Z_1\in5\mathcal J$, it has fourth
differences divisible by $5^{3j+1}$ at the stated steps, proving
the same assertion for $Y_\infty$. A cubic expansion at $x$
with the stated smaller remainder would give valuation greater
than $3j$ for all sufficiently large $j$ by applying the same
difference to its four nonzero increments. This is impossible.
\end{proof}

For $x=\alpha_\infty$ the centres $m_j$ can be found from
$\alpha_{j+1}\bmod5^j$ by Corollary~\textup{I.15.20}.
In \eqref{eq:root-cubic-profile}, the third and fourth differences
at $y=0$ divided by $5^{3j}$ recover $p_j+q_j$ and $4q_j$
modulo five. Thus the pairs can be read from five evaluations of
$Y_2$ on each ball. Since the five pairs $(c_a,\eta_a)$ are
distinct and $q_j\ne0$, the transition recovers $\delta_j$.
In particular $\alpha_\infty$ is a positive integer if and only
if eventually $p_{j+1}=p_j$ and $q_{j+1}=-q_j$, the transition
at digit zero. The sharp obstruction to a cubic expansion also
holds at ordinary positive integers and cannot by itself exclude
them.

\subsection{The next error digit and an ordinary-integer criterion}
\label{sec:ordinary-integer-criterion}
Put $x=\alpha_\infty$ and use its digits $\delta_i$ and the pairs
$(p_j,q_j)$ of \eqref{eq:root-cubic-state}. For $j\ge1$ put
\[
 D_j=\alpha_{j+5}-650\alpha_{j+3}+15625\alpha_{j+1},\qquad
 \xi_j=\frac{D_j-D_{j+2}}{5^{3j+6}}\bmod5,\qquad
 \rho_j=\xi_j+\xi_{j+1}-2\in\mathbb F_5 .
\]
These definitions require only finite roots. Indeed, with
$T_j=D_j-14976x$, Theorem~\ref{thm:sharp-root-five} gives
$v(T_j)\ge3j+6$ and $v(T_{j+2})\ge3j+12$. Thus
\[
 \xi_j=\frac{T_j}{5^{3j+6}}\bmod5 .
\]
We retain the first digit beyond the uniform precision, including
when that digit vanishes.

\begin{theorem}\label{thm:ordinary-integer-criterion}
The following equivalences hold:
\begin{align*}
 \alpha_\infty\in\mathbb Z
 &\quad\Longleftrightarrow\quad
  \rho_j\text{ is eventually a nonzero constant},\\
 \alpha_\infty\in\mathbb Z_{>0}
 &\quad\Longleftrightarrow\quad
  \rho_j=(-1)^j q_j\text{ for all sufficiently large }j .
\end{align*}
In the second test, $q_j$ can be obtained from
$\alpha_{j+1}\bmod5^j$ and the fourth difference of $Y_2$.
\end{theorem}

\begin{proof}
\emph{The normalized quadratic remainder.}
For $f\in\mathcal J$ write $f_1(t),f_2(t)$ for the linear
and quadratic coefficients in \eqref{eq:jet-class-five}.
They are unique, since the difference of two such expansions
at increments $5^l,2\cdot5^l$ has valuation at least $3l$,
and the matrix with rows $(1,1),(2,4)$ has determinant $2$.
In particular one may subtract expansions term by term.
For $f=\theta_0$ the two residues $s_i(a)=f_i(t)\bmod5$
depend only on $a=t\bmod5$. Indeed the expansion at $a$ holds
modulo $125$ throughout $a+5\mathbb Z_5$. Translating that
quadratic polynomial to $t$ and comparing with the expansion at
$t$ at increments $5,10$ determines the coefficients modulo
$25,5$, respectively. The change of the linear coefficient on
translation is $2(t-a)f_2(a)\equiv0\bmod5$. Therefore
\[
 s_1(a)=\frac{\theta_0(a+5)-\theta_0(a)}5\bmod5,\qquad
 s_2(a)=\frac{\theta_0(a+10)-2\theta_0(a+5)+\theta_0(a)}{50}\bmod5.
\]
For $y=\pm1$ define, in $\mathbb F_5$,
\[
 B(a,y)=\omega(a+y)-\omega(a)-s_1(a)y-s_2(a)y^2 .
\]
Using the table modulo $125$ in
Theorem~\ref{thm:normalized-scalar-five} gives
\[
 \begin{array}{c|rrrrr}
 a&0&1&2&3&4\\\hline
 s_1(a)&0&2&4&4&0\\
 s_2(a)&0&2&1&0&1\\
 B(a,1)&2&1&4&4&0\\
 B(a,-1)&4&3&3&0&1
 \end{array}
\]

Put $q=5^j$, $\epsilon=j\bmod2$, $y=(-1)^j$ and
$h=\alpha_{j+1}-x$. Then $h/q\equiv y\bmod5$ by
\eqref{eq:universal-root-expansion}. Write $d,e$ for the first
two coefficients at $x$ of $Y_\infty$. We claim that
\begin{equation}\label{eq:root-cubic-tau}
 \frac{Y_\infty(x+h)-d h-e h^2}{q^3}
 \equiv \tau_j:=p_jy^3+q_jB(\delta_j,y)\pmod5 .
\end{equation}
Here $Y_\infty(x)=0$. The normalized remainder does not change
modulo five if one replaces $Y_\infty$ and its expansion by
$Y_2$ and its expansion, because $Y_\infty-Y_2\in5\mathcal J$.
For the latter use \eqref{eq:boundary-first-digit} at the actual
tails $x_i=(x-m_i)/5^i$, with $x_0=x$, $m_0=0$.
At step $i<j$ the increment in $t=x_{i+1}$ is
$h/5^{i+1}=5^{j-i-1}(h/q)$. Subtract the constant, linear
and quadratic terms of each summand as a function of $t$.
The remainder of the error in $5\mathcal J^*$ is divisible by
$5^{3(j-i)+1}$. That of $P$ divided by $5^{3(j-i)}$
is $cy^3$ modulo five by the coefficient bound in the proof of
Theorem~\ref{thm:root-regularity-boundary}. For the last summand
the factor $125$ leaves the normalized remainder at the next
step, multiplied by the corresponding digit coefficient.
The initial pair is $(0,2)$ and subsequent steps follow
\eqref{eq:root-cubic-state}. At the final tail $x_j$ the step
is $h/q$ and the remainder of $\theta_0$ modulo five is exactly
$B(\delta_j,y)$. This proves \eqref{eq:root-cubic-tau}.

\emph{The contribution of the finite height.}
Extend the notation of Theorem~\ref{thm:sharp-root-five} to
$W_i=W_{\epsilon,i}=([z^i]\mathcal K_\epsilon(z,\cdot))X$
for $i\ge1$, keeping the parity fixed. On the exceptional disc,
\begin{equation}\label{eq:root-third-W}
 Z_j=W_1+q W_2+q^2W_3+5q^2 L_j,\qquad L_j\in\mathcal L .
\end{equation}
Here and below the Lipschitz condition is on the disc.
Indeed all $W_i$ are integral and $1$-Lipschitz by the restricted
rows and the Lipschitz column $X$. After division by $q$,
terms of index $i\ge4$ in the row expansion give a uniformly
convergent sum in $q^3\mathcal L\subseteq5q^2\mathcal L$.
For the other term of the expansion the difference of
$u(5^jt)/u(t)$ from its limit on positive integral $t$ equals
\[
 -\sum_{b\ge j}5^{3b+3}\mathcal H_{b+1}(t)/u(t).
\]
Each quotient belongs to $\mathcal L$ by
Proposition~\textup{I.15.15}. Multiplying by $c_5t^3/(5q)$
therefore gives a member of $25q^2\mathcal L$. The equality of
the constant rows after evaluation and continuity on the disc
complete the proof of \eqref{eq:root-third-W}.

We need one further order of control of $W_2$.
Take $r=1$ for odd parity and $r=2$ for even parity.
Then $(Z_r-W_1)/5^r-W_2\in5\mathcal L$ by
\eqref{eq:root-third-W} at $j=r$. Since $Z_r,W_1\in\mathcal J$,
the linear coefficient $\ell$ of $(Z_r-W_1)/5^r$ at $x$
exists and is integral by its Lipschitz bound. The quadratic
and higher terms of this quotient have valuation at least
$2j-r$ at $h$. For $j\ge3$ we have $2j-r\ge j+1$, so
\[
 W_2(x+h)\equiv W_2(x)+\ell h\pmod{5q}.
\]
Write $A=W_1(x)$, $C=W_2(x)$, $F=W_3(x)$ and let $b,g$
be the first two coefficients of $W_1$ at $x$. Combining
\eqref{eq:root-cubic-tau}, \eqref{eq:root-third-W} and
$Y_\infty(x+h)=qZ_j(x+h)$ gives
\[
 d h+e h^2+q^3\tau_j\equiv
 q(A+b h+g h^2)+q^2(C+\ell h)+q^3 F\pmod{5q^3}.
\]
In fact the error in $qW_1$ belongs to $q^4\mathbb Z_5$ and
the error in $q^3W_3$ has the same bound.

Use $\lambda=\lambda_\epsilon$, $\mu=\mu_\epsilon$ and
$h=\lambda q+\mu q^2+\nu_jq^3$ with $\nu_j\in\mathbb Z_5$,
as allowed by \eqref{eq:universal-root-expansion}.
The exact equations $d\lambda=A$ and
$d\mu+e\lambda^2=b\lambda+C$ cancel the first two powers.
Dividing by $q^3$ yields
\[
 d\nu_j+2e\lambda\mu+\tau_j
  \equiv b\mu+g\lambda^2+\ell\lambda+F\pmod5 .
\]
In $T_j$ the two lower powers cancel again and the three
remaining terms after division by $5^{3j+6}$ are
$\nu_j-650\nu_{j+2}+5^6\nu_{j+4}$. Consequently
$\xi_j=\nu_j\bmod5$. As $d\equiv2\bmod5$, we obtain
$\xi_j=C_\epsilon^*+2\tau_j$ for $j\ge3$, where $C_\epsilon^*$
depends only on the parity.

\emph{The constants.}
The following table uses the first digits of $M_{68}$ and
the triple combinations in Theorem~\ref{thm:sharp-root-five}.
\[
 \begin{array}{c|r|rr|r|r|r}
 j&\delta_j&p_j&q_j&\tau_j&\xi_j&\xi_j-2\tau_j\\\hline
 1&4&0&2&2&2&3\\
 2&1&4&3&2&3&4\\
 3&3&4&4&1&0&3\\
 4&4&1&2&1&1&4
 \end{array}
\]
For the additional row $j=4$, the residues of $\alpha_5$,
$\alpha_7$, $\alpha_9$ modulo $5^{13},5^{17},5^{19}$ are
$514372296$, $60008884171$, $15282059181046$.
The grid checks of Theorem~\ref{thm:sharp-root-five}
give zero at exponents $29,39,47$, respectively.
The reduction of $M_{68}$ modulo $5^{19}$ is $13525640821671$.
The check is included in \texttt{r5\_alpha\_digits.py}.
The last two rows determine $C_1^*=3$ and $C_0^*=4$.
The first two verify the same formula directly. Thus for all $j\ge1$
\begin{equation}\label{eq:root-cubic-residue}
 \xi_j=4-\epsilon+2\big(p_jy+q_j B(\delta_j,y)\big)
 \quad\text{in }\mathbb F_5 .
\end{equation}

\emph{A finite test on three successive digits.}
Add \eqref{eq:root-cubic-residue} at $j,j+1$.
The constant terms add to $7\equiv2\bmod5$ and the two
contributions of $p_j$ cancel. Hence
\[
 \rho_j=q_jR_\epsilon(\delta_j,\delta_{j+1}),\qquad
 R_\epsilon(a,b)=2\big(B(a,y)-y c_a+\eta_a B(b,-y)\big).
\]
The matrices with row $a$ and column $b$, in increasing order, are
\[
 R_0=\begin{pmatrix}
 1&3&3&4&2\\1&0&0&2&3\\3&0&0&1&4\\1&0&0&2&3\\3&0&0&1&4
 \end{pmatrix},\qquad
 R_1=\begin{pmatrix}
 4&1&0&0&3\\3&2&0&0&1\\4&1&0&0&3\\3&2&0&0&1\\2&4&3&3&1
 \end{pmatrix}.
\]
An ordinary integer has digits eventually zero or eventually
four, by the geometric sum $\sum_{i\ge k}4\cdot5^i=-5^k$.
In both cases $q_{j+1}=-q_j$ on the tail, and
$R_\epsilon(0,0)=y$, $R_\epsilon(4,4)=-y$. Hence $\rho_j$
is eventually a nonzero constant.

Conversely, on a tail where $\rho_j$ is a nonzero constant
every successive triple $(a,b,t)$ must satisfy
\[
 R_\epsilon(a,b)=\eta_aR_{1-\epsilon}(b,t)\ne0
\]
because $q_j\ne0$. For each nonzero entry in row $a$, column $b$
of $R_\epsilon$, take the columns $t$ in row $b$ of
$R_{1-\epsilon}$ with value $R_\epsilon(a,b)/\eta_a$.
This gives the following complete lists, in which $abt$ denotes
a triple of digits.
\[
 \begin{array}{c|l}
 \epsilon&abt\\\hline
 0&000,\ 011,\ 034,\ 042,\ 043,\ 144,\ 244,\ 344,\ 444\\
 1&000,\ 100,\ 200,\ 300,\ 401,\ 402,\ 410,\ 433,\ 444
 \end{array}
\]
A triple in the interior of this tail must have its first pair
among the final pairs of the opposite row and its final pair
among the first pairs of that row. In each row only $000$ and
$444$ survive both conditions. Overlap then forces a constant
tail, proving the first equivalence.

For the second equivalence a tail of zeros has already been
checked. Suppose $\rho_j=yq_j$ eventually. Then
$R_\epsilon(\delta_j,\delta_{j+1})=y$. For even $j$ the allowed pairs
are $00,10,23,30,43$, and for odd $j$ they are $00,20,41$.
Every sufficiently late odd digit must therefore lie in
$\{0,3\}\cap\{0,2,4\}=\{0\}$. The only allowed odd pair
starting at zero is $00$, so the even digits also vanish
eventually. Since $\delta_0=1$, the resulting integer is positive.
Finally, for $m_j$ the least residue of $\alpha_{j+1}$ modulo
$5^j$, the fourth difference in
Theorem~\ref{thm:root-regularity-boundary} gives
$q_j=\Delta_{5^j}^4Y_2(m_j)/(4\cdot5^{3j})\bmod5$.
\end{proof}

The first condition is equivalent to eventual period dividing two
for $\xi_j$ with adjacent sum different from $2$ modulo five.
Indeed $\rho_{j+1}-\rho_j=\xi_{j+2}-\xi_j$. The criterion
does not determine whether this tail occurs for the actual
finite roots. In particular a finite list of failures of either
condition cannot exclude an ordinary integer.

\subsection{Three evaluations for a lift of triple precision}
\label{sec:triplelift}
\begin{corollary}\label{cor:triplelift}
Suppose $l\ge1$, $d=5^l$ and $a$ is a positive integer congruent
to $\alpha_\infty$ modulo $d$. In $\mathbb Z/d^2\mathbb Z$ form
\begin{align*}
 R_i&=Y_\infty(a+id)/d\quad(i=0,1,2),\\
 A&=R_0,\qquad B=(4R_1-3R_0-R_2)/2,\qquad
 C=(R_2-2R_1+R_0)/2.
\end{align*}
Then $B$ is a unit. For $t_0=-A/B$ we have
\[
 \alpha_\infty\equiv a+d(t_0-Ct_0^2/B)\pmod{d^3}.
\]
\end{corollary}
\begin{proof}
Theorem~\ref{thm:jet-uniform-five} gives, for all $t\in\mathbb Z_5$,
\[
 Y_\infty(a+dt)\equiv Y_\infty(a)+dY_\infty'(a)t+d^2 e t^2
 \pmod{d^3}
\]
with $e\in\mathbb Z_5$. Taking $t=(\alpha_\infty-a)/d$ first proves
$d\mid Y_\infty(a)$. Divide by $d$ and substitute $0,1,2$.
The two indicated linear combinations isolate $B=Y_\infty'(a)$
and $C=de$ modulo $d^2$. Thus $B\equiv2\bmod5$ and $C^2=0$
in this ring. Substitution of $t=t_0-Ct_0^2/B$ gives
\[
 A+Bt+Ct^2=A+Bt_0-Ct_0^2+Ct_0^2=0.
\]
The difference of the values at $t$ and $t'$ factors as
$(t-t')(B+C(t+t'))$ with the second factor a unit. This proves
uniqueness and hence the lift. To compute the three inputs using
only finite sums, use \eqref{eq:alpha-extrap} with $r=1$ and
$k^2+k+1\ge3l+1$. Each $m=a+id$ is a unit. Compute the numerator
of the extrapolated difference modulo $5^{3(1+2k)+3l+1}$,
divide by $5^{3(1+2k)}$, the unit weight sum and $5u(m)$.
This leaves $3l$ digits before division by $d$, as required.
\end{proof}

\subsection{Ninety digits and the optimal height at this modulus}
\label{sec:root90}
\begin{corollary}\label{cor:root90}
Let
\[
 M_{90}=617391945330095417456928598051735117801786717800020392095899796 .
\]
Then $\alpha_\infty\equiv M_{90}\bmod5^{90}$. A positive integer
equal to $\alpha_\infty$ is at least $M_{90}$, and a negative
integer equal to it has absolute value at least
\[
 190401621616220671284681452797837981383576671751619164788865829 .
\]
For a reduced rational candidate $x/y$ with $y>0$,
\[
 \max(|x|,y)\ge24051042427445283796785678709361 .
\]
The last bound is best possible using this residue alone.
\end{corollary}
\begin{proof}
We extend Corollary~\ref{cor:root68}, using individual digit
lifts to retain a check at every intermediate precision.
For $(r,k)=(1,9),(3,8),(5,7)$ put $J=r+2k=19$,
$\sum_{i=0}^k A_i X^i=\prod_{i=1}^k(X-5^{2i})$ and $B=\sum_i A_i$.
Compute modulo $5^{150}$ the integer
\begin{align*}
 \mathcal N_{r,k}(m)&=5^{54}B\big(u(5m)-u(m)\big)\\
 &\quad-\sum_{i=0}^k A_i5^{6(k-i)}
     \big(u(5^{r+2i}m)-u(5^{r+2i-1}m)\big).
\end{align*}
Here $54=3J-3$ and $6(k-i)=3J-3(r+2i)$.
After division by $5^{57}B$, \eqref{eq:alpha-extrap} gives the
difference $\mathcal H_1(m)-\mathcal H_\infty(m)$ to precision
$\min(150-57,(k+1)r+k^2)$, namely $91,91,89$ respectively.

For the first pair of parameters start at $a_{68}=M_{68}$.
Write $V_b$ for the divided residue at $a_b$ modulo $5^{91}$.
The quantities in the table, read down the left half first, are
\[
 h=(V_b/5^{b+1})\bmod5,\quad U=u(a_b)\bmod5,\quad
 d_b=-h/(2U)\bmod5,\quad a_{b+1}=a_b+d_b5^b.
\]
The division is exact by the preceding lift. The slope of the
normalized comparison is two modulo five, which gives the formula
for $d_b$. As before, $U$ is the product of $(1,3,2,4,4)$ indexed
by the digits of $a_b$.
\[
 \begin{array}{c|rrr@{\qquad}c|rrr}
 b&h&U&d_b&b&h&U&d_b\\\hline
68&4&3&1&79&4&1&3\\
69&2&4&1&80&0&4&0\\
70&3&2&3&81&4&4&2\\
71&3&3&2&82&3&3&2\\
72&0&1&0&83&0&1&0\\
73&2&1&4&84&1&1&2\\
74&2&4&1&85&3&2&3\\
75&0&2&0&86&3&3&2\\
76&2&2&2&87&0&1&0\\
77&3&4&4&88&2&1&4\\
78&0&1&0&89&1&4&3\\
 \end{array}
\]
In particular $a_{87}=a_{88}$, but
$a_{90}=a_{88}+4\cdot5^{88}+3\cdot5^{89}=M_{90}$.

The grid rule of Section~\ref{sec:alpha-digits} now uses
$D=\lfloor(5\cdot150-1)/4\rfloor=187$. On each axis take
$0,\ldots,187$ for the lifts and $-93,\ldots,94$ for a direct
test. All weights and translations are those detailed in
Corollary~\ref{cor:root68}, with $19$ initial steps and the
constants of the displayed $\mathcal N_{r,k}$ above. In the
translated calculation continue to index zero. The direct results
before division, reduced modulo $5^{150}$, are
\[
 \mathcal N_{5,7}(a_{88})\equiv507\cdot5^{146},
 \qquad \mathcal N_{3,8}(a_{90})\equiv10\cdot5^{148}.
\]
Only divisibility by $5^{57+b+1}$ is needed at $b=88,90$,
respectively. In particular the second residue gives at least
$91$ digits after the division and extrapolation, proving the
congruence by Corollary~\textup{I.15.20}. The grid starting at
zero also gives the divided residue zero modulo $5^{91}$ at
$a_{90}$ for $(r,k)=(3,8)$.

Let $Q=5^{90}$. Since $0<M_{90}<Q$, the nearest positive and
negative representatives are $M_{90}$ and $M_{90}-Q$.
For the rational bound take
\begin{align*}
 (a,b)&=(26648145363174992162807154788372,-7212092280690924211901851031193),\\
 (c,d)&=(23138624092574423610713460455981,24051042427445283796785678709361).
\end{align*}
Direct integer multiplication gives
\begin{align*}
 bM_{90}-a&=-5512160365312550926838084309192\,Q,\\
 dM_{90}-c&=18382072449066588792031482933727\,Q,\\
 ad-bc&=Q,\qquad(c+d)d<2Q,\qquad (a-b)d<2Q .
\end{align*}
For any candidate, $5\nmid y$ and $x\equiv M_{90}y\bmod Q$,
so $u_0=(dx-cy)/Q$ and $u_1=(ay-bx)/Q$ are integers with
$(x,y)=u_0(a,b)+u_1(c,d)$. If the height were below $d$, the
two strict bounds would give $|u_0|,|u_1|\le1$. A single nonzero
coefficient already gives height at least $d$ since $a>d>c>0$.
For two nonzero coefficients of equal sign $|x|=a+c>d$ and for
opposite signs $|y|=d-b>d$. Both coefficients cannot vanish.
Finally $\gcd(c,d)\mid Q$ and $5\nmid d$, so $c/d$ is a reduced
representative of height $d$. This establishes optimality for the
finite congruence only.
\end{proof}

\subsection{Rationality from the measured differences}
\label{sec:profile-period}
The finite-root test of Theorem~\ref{thm:root-rational-test}
has a second form involving two residues per scale. This form also
quantifies the relation between the two periods.

\begin{corollary}\label{cor:profile-period}
For $j\ge1$ let $m_j$ be the least residue of $\alpha_{j+1}$
modulo $5^j$. Define the pair
\[
 \Pi_j=5^{-3j}\big(\Delta_{5^j}^3Y_2(m_j),
                  \Delta_{5^j}^4Y_2(m_j)\big)\bmod5 .
\]
Then $\alpha_\infty$ is rational if and only if $(\Pi_j)$ is
eventually periodic. If the digits of $\alpha_\infty$ have least
eventual period $L$, the least eventual period of the pairs is
$L$, $2L$, $4L$ or $5L$.
\end{corollary}
\begin{proof}
By \eqref{eq:root-cubic-profile} we have
$\Pi_j=(p_j+q_j,4q_j)$, an invertible linear change of coordinates.
For each digit $a$, the update on states is
\[
 (p,q)\longmapsto(p+qc_a,q\eta_a).
\]
It is invertible, and the ordered pair of consecutive states
determines the digit since $q\ne0$ and the five coefficient
pairs are distinct. A period for the measured pairs is therefore
a period for the digits. Conversely, on a digit tail of period
$L$ the composition through one full block, starting at a fixed
phase, is $(p,q)\mapsto(p+qu,qv)$ with $v\ne0$ in $\mathbb F_5$.
If $v=1$ this has order one for $u=0$ and five otherwise.
If $v\ne1$, let $h$ be its multiplicative order in $\mathbb F_5^\times$.
Iteration gives $(p+qu(1+\cdots+v^{h-1}),qv^h)=(p,q)$.
The orbit length is exactly $h$ because $q\ne0$.
The same reasoning gives the exact order in the translation case.
The first return after a whole number of blocks therefore takes
one, two, four or five blocks. Since any period of the states
must be a multiple of the least digit period, this is the least
eventual period in units of blocks. For the divisibility assertion,
write a second period as $bL+r$ with $0\le r<L$ and cancel the
$b$ full periods on the common tail. If $r>0$ it is a smaller period.

For completeness an eventually periodic expansion is rational
by summing its tail with denominator $1-5^L$. Conversely let
$\alpha_\infty=x/y$ with $x,y\in\mathbb Z$, $y>0$, $5\nmid y$.
Then $z_j=(x-ym_j)/5^j$ is an ordinary integer with
$|z_j|\le |x|/5^j+y$. Its next digit $\delta_j$ is the unique
integer between $0$ and $4$ congruent to $z_j/y$ modulo five,
and $z_{j+1}=(z_j-y\delta_j)/5$. This is a deterministic update
on a bounded set of integers, hence eventually periodic.
\end{proof}

To record the reach of the calculation, start at $(p_1,q_1)=(0,2)$
and use the $90$ digits in Corollary~\ref{cor:root90} in
\eqref{eq:root-cubic-state} and \eqref{eq:root-cubic-residue}.
The last steps and the counts for the whole available range are
\[
\begin{array}{c|rrr}
 j&\delta_j&\xi_j&\rho_j\\\hline
 84&2&4&1\\85&3&4&0\\86&2&3&1\\87&0&0&4\\88&4&1&2
\end{array}
\qquad
\begin{array}{c|rrrrr}
 r&0&1&2&3&4\\\hline
 \#\{1\le j\le88:\rho_j=r\}&36&11&11&11&19
\end{array}
\]
Indeed $\delta_{89}=3$ gives $\xi_{89}=3$ and
$(p_{90},q_{90})=(4,4)$. These values are consequences of
the digit formulas. Only the initial error digits were also
computed directly from the finite roots.

The tests concern two different quantifiers. The congruence modulo
$5^{90}$ excludes all smaller representatives of the stated heights.
Theorem~\ref{thm:ordinary-integer-criterion} instead concerns every
sufficiently late error digit. Whether the necessary constant tail
occurs, or whether the root is even rational, remains open.

\section{Three further digits separate integers from strict half-integers}
\label{sec:root-three-extra}
The criterion in Theorem~\ref{thm:ordinary-integer-criterion}
uses the first unused digit of the three-root approximation
and a nonvanishing condition on two successive residues.
We can remove this nonvanishing condition by keeping two more
digits. The intermediate precision has a different arithmetic meaning.

Put $x=\alpha_\infty$. Recall $D_j$ from
Section~\ref{sec:ordinary-integer-criterion}, and for $j\ge1$ put
\[
 \Xi_j=\frac{D_j-D_{j+2}}{5^{3j+6}}\in\mathbb Z_5,
 \qquad
 B_j^*=\Xi_{j+2}-\Xi_j .
\]
Thus $\Xi_j\bmod5=\xi_j$. Both quantities can be computed to
any fixed precision using only roots at finite heights.
\begin{theorem}\label{thm:three-extra-root}
We have the following equivalences, with each eventual condition
required for all sufficiently large $j$:
\begin{align*}
 2x\in\mathbb Z
  &\quad\Longleftrightarrow\quad B_j^*\equiv0\pmod{25}
                         \quad\text{eventually},\\
 x\in\mathbb Z
  &\quad\Longleftrightarrow\quad B_j^*\equiv0\pmod{125}
                         \quad\text{eventually},\\
 2x\in\mathbb Z,\quad x\notin\mathbb Z
  &\quad\Longleftrightarrow\quad v_5(B_j^*)=2
                         \quad\text{eventually}.
\end{align*}
In particular, the ordinary-integer criterion is equivalent to
\begin{equation}\label{eq:zero-test-125}
 D_{j+4}-(1+5^6)D_{j+2}+5^6D_j\equiv0\pmod{5^{3j+15}}
\end{equation}
on a tail, without imposing any condition on the first unused digit.
\end{theorem}

\begin{proof}
\emph{Normalized remainders.}
Use $v=v_5$. For $f\in\mathcal J$ denote its linear and quadratic
coefficients at $t$ by $f_1(t),f_2(t)$, as in
Theorem~\ref{thm:ordinary-integer-criterion}. For $n\ge0$ and
$z\in\mathbb Z_5$ define
\begin{align*}
 \mathcal R_n(f;t,z)&=
 \frac{f(t+5^nz)-f(t)-5^nz f_1(t)-5^{2n}z^2 f_2(t)}{5^{3n}},\\
 \mathcal E_n(f;t,z)&=\mathcal R_{n+2}(f;t,z)-\mathcal R_n(f;t,z).
\end{align*}
These are integral, and depend linearly on $f$. We give some
precision rules to justify the computations below.

Write $P_t$ for the quadratic polynomial at $t$ in the original
variable. If $t'-t\in5^l\mathbb Z_5$, comparison on
$t'+5^l\mathbb Z_5$ gives
\[
 [X^i]\big(P_t(t'+X)-P_{t'}(t'+X)\big)\in5^{(3-i)l}\mathbb Z_5
 \qquad (0\le i\le2).
\]
Indeed the values at $0,5^l,2\cdot5^l$ lie in $5^{3l}\mathbb Z_5$
and the matrix after scaling the columns has determinant two.
Consequently, on $t+5^n\mathbb Z_5$, the linear and quadratic
coefficients of $f-P_t$ have valuations at least $2n,n$,
respectively. Changing an argument on this ball by $5^{n+k}u$
with $u\in\mathbb Z_5$ thus changes $f-P_t$ by a multiple of
$5^{3n+k}$. Changing the centre by this amount also changes
the approximating polynomial anywhere on the ball by a multiple
of $5^{3n+k}$, by the preceding display with $l=n+k$.
It follows that $\mathcal R_n$ modulo $5^k$ depends only on
$t\bmod5^{n+k}$ and $z\bmod5^k$. For $\mathcal E_n$ one uses
$t\bmod5^{n+2+k}$.

\emph{Comparison with the finite-root error.}
For $j\ge7$ put $q=5^j$, $\epsilon=j\bmod2$,
$h=\alpha_{j+1}-x=\lambda q+\mu q^2+\nu_j q^3$, where
$\lambda=\lambda_\epsilon$, $\mu=\mu_\epsilon$ are given by
Theorem~\ref{thm:sharp-root-five}, and $\nu_j\in\mathbb Z_5$.
With $d=Y_\infty'(x)$ we claim
\begin{equation}\label{eq:error125}
 d (B_j^*+650B_{j+2}^*)\equiv-\mathcal E_j(Y_\infty;x,z_\epsilon)\pmod{125},
 \qquad z_0=56,\quad z_1=69.
\end{equation}
In fact $\lambda_\epsilon\equiv z_\epsilon\bmod125$, by taking
$j=4,3$ respectively in \eqref{eq:universal-root-expansion}.
For these two cases the quotients
$(514372296-M_{68})/5^4$ and $(736546-M_{68})/5^3$
give the stated residues. Thus $h/q\equiv z_\epsilon\bmod125$.

We justify the additional precision in the comparison. In
\eqref{eq:root-third-W} one may write
\[
 Z_j=W_1+qW_2+q^2\widetilde W_3+q^3 L_j^*,\qquad
 \widetilde W_3(t)=W_3(t)-\frac{25c_5t^3 H_\infty^*(t)}{1-125},
 \qquad L_j^*\in\mathcal L,
\]
where $H_\infty^*$ is the limit in the proof of
Theorem~\ref{thm:jet-uniform-five}. Indeed, in
$-\sum_{b\ge j}5^{3b+3}H_b^*$ replace $H_b^*$ by $H_\infty^*$.
The difference belongs to $5^{4j+4}\mathcal L$ since
$H_b^*-H_\infty^*=5^{b+1}Z_b$. Multiplication by $c_5t^3/(5q)$
keeps this in $q^3\mathcal L$. Summing the geometric series gives
the stated correction. The restricted row terms of index at least
four were already in $q^3\mathcal L$ after division by $q$.

Take $r=3$ for odd parity or $4$ for even parity. The function
$(Z_r-W_1)/5^r$ differs from $W_2$ by a member of $125\mathcal L$.
The quadratic expansions of $Z_r$ and $W_1$ give this quotient
a linear coefficient $\ell$. Its difference quotients are integral
by the Lipschitz bound with constant one, hence so is their limit $\ell$. Its nonlinear terms at
$h$ have valuation at least $2j-r\ge j+3$ by the quadratic
expansions of $Z_r,W_1$. Hence
$W_2(x+h)\equiv W_2(x)+\ell h\bmod125q$.
Use $A,b,g$ for the coefficients of $W_1$ at $x$ of degrees
zero through two, $C=W_2(x)$, $F=\widetilde W_3(x)$ and
$e=(Y_\infty)_2(x)$. From $Y_\infty(x+h)=q Z_j(x+h)$ we obtain
\begin{align*}
 dh+eh^2+q^3\mathcal R_j(Y_\infty;x,z_\epsilon)
 &\equiv q(A+bh+gh^2)+q^2(C+\ell h)+q^3 F
 \pmod{125q^3}.
\end{align*}
The omitted errors in $qW_1$ and $q^3\widetilde W_3$ are in
$q^4\mathbb Z_5$. Substitution of $h$ cancels degrees one and
two as in Theorem~\ref{thm:ordinary-integer-criterion}. It leaves
\[
 d\nu_j+\mathcal R_j(Y_\infty;x,z_\epsilon)
 \equiv b\mu+g\lambda^2+\ell\lambda+F-2e\lambda\mu\pmod{125}.
\]
The right side depends only on parity. With $T_j=D_j-14976x$
one has $T_j/5^{3j+6}=\nu_j-650\nu_{j+2}+5^6\nu_{j+4}$.
Thus $\Xi_j\equiv\nu_j-650\nu_{j+2}\bmod125$.
Since $125\mid650^2$, we obtain
$\nu_j\equiv \Xi_j+650\Xi_{j+2}\bmod125$. Subtraction proves
\eqref{eq:error125}. Modulo $25$ its left side reduces to
$dB_j^*$. On any tail where $B_j^*\equiv0\bmod5$, the same
simplification holds modulo $125$.

\emph{A precision rule under one digit.}
For $F\in\mathcal J^*$ and $1\le k\le\min(n,3)$ and fixed $t,z$, let
\[
 \mathcal P_n(F)=125^{-1}\mathcal E_{n-1}(F;t,z)\bmod5^k.
\]
This is well defined, and for $F(t)=f(5t+a)$ it is
$\mathcal E_n(f;5t+a,z)\bmod5^k$.
This functional vanishes on $\mathcal D$ since the cubic terms in the two
remainders cancel and the degree-four and higher terms after
normalization by $125$ have valuation at least $n$.
For $F,G\in\mathcal J^*$ we have the product rule
\[
 \mathcal P_n(FG)=F(t)\mathcal P_n(G)+G(t)\mathcal P_n(F).
\]
In fact the cross term of degree three from their quadratic
polynomials is identical at the two scales after normalization.
Every other discarded product, including a remainder times a
positive-degree increment, has valuation at least $4n$ before
the first division by $5^{3n}$. This proves the rule. In particular
$\mathcal P_n(125Q f)=Q(t)\mathcal E_{n-1}(f;t,z)$ for
$Q\in\mathcal D$, $f\in\mathcal J$.

From now on write $\theta=\theta_0$. The following three digit
formulas use the notation of Theorem~\ref{thm:jet-uniform-five}.
In them $P,Q$ denote members of $\mathcal D$ that may change
at each occurrence, and $\gamma$ denotes an integral scalar.
All congruences are in $\mathcal J^*$:
\begin{align}
 \theta(5t+a)&\equiv P+125Q\theta(t),\label{eq:extra-theta}\\
 k_b(5t+a)&\equiv P+125Q\theta(t)+125k_{b+1}(t),
                                      \label{eq:extra-k}\\
 l_b(5t+a)&\equiv P+125Q\theta(t)+625l_{b+1}(t)
                       +5^5\gamma k_0(t)
               \pmod{125\mathcal J^*}.\label{eq:extra-l}
\end{align}
The modulus $125\mathcal J^*$ applies to all three lines.
In \eqref{eq:extra-theta}, $Q$ is a unit. Indeed the calculation
in \eqref{eq:boundary-first-digit} for $\theta$ holds with this
modulus when the coefficient of $\theta$ is left as a series.
The terms dropped in the ratio have a factor $125^2$ times a
member of $\mathcal J$, and $\theta_1-\theta\in125\mathcal J$.
Reducing $Q(0)$ modulo five gives $\eta_a\ne0$.

We verify the other two lines with their full precision. With
the notation of \eqref{eq:l-digit-five}, set
\[
 U_b^*=\frac{F_b^\circ}{F_b},\qquad
 W_b^*=\frac{D_b^\circ F_b-F_b^\circ D_b}{125 F_b^2}.
\]
These two series and their divided differences $\Delta_b$
belong to $\mathcal D$ by the estimates for $F_b,D_b$ and
$F_b^\circ,D_b^\circ$. The denominators $F_b$ are units as
$\mathcal A_b$ is unit valued and $125\mid D_b$. We have
\[
 L_b=U_b^*+125W_b^*\theta+E_b,\qquad
 E_b,\ \Delta_b E\in125^2\mathcal J.
\]
To see the assertion for both errors, first expand
$(F_b+D_b\theta_{b+1})^{-1}$ through degree one in
$D_b\theta_{b+1}$. Its exact remainder is
$(D_b\theta_{b+1})^2/(F_b^2\mathcal A_b)$.
After removing $125^2$, every resulting product in the error
has integral factors in $\mathcal J$ whose $\Delta_b$ also
belong to $\mathcal J$. This uses
$\Delta_b(D_b/125)=5^{2b+2}D_b^\circ/125$ and the difference
formula for $\theta_{b+1}$, which gives
$\Delta_b\theta_{b+1}\in5^{2b+5}\mathcal J$.
Replacing $\theta_{b+1}$ by $\theta$ in the linear term therefore
has the same bounds, since $\theta_{b+1}-\theta\in125\mathcal J$.
The last term of \eqref{eq:l-digit-five} already has the two
factors $125$, one from $D_{b+1}$ and one explicit.
Its remaining factors and their divided differences are integral
in $\mathcal J$, using $\Delta_b k_{b+1}=5l_{b+1}$, also after
translation by $-1$. The product and inverse rules for $\Delta_b$
prove the claim.

Now $I_b=1+5^{3b+3}L_b$ and
$\Delta_b I=5^{2b+2}(125L_{b+1}-L_b)$. Substitute in
\eqref{eq:k-digit-five} and in its divided difference
\[
 l_b(5t+a)=\Delta_b L+125(\Delta_b I)k_{b+2}+625 I_b l_{b+1}.
\]
Terms in $5^6\mathcal J$ lie in $125\mathcal J^*$.
The middle term on the right survives only at $b=0$, when
it is congruent to $-5^5 U_0^*(0)k_0(t)$ since
$L_0-U_0^*(0)\in5\mathcal J$ and $k_2-k_0\in5\mathcal J$.
This proves \eqref{eq:extra-k} and \eqref{eq:extra-l}.

Finally $Y_\infty=-\sum_{b\ge0}5^b V_b
(l_b+5^{2b+2}k_bk_{b+1})$. Upon composition with $5t+1$ all
$V_b$ become one modulo $125\mathcal J^*$, by their product
formula. The terms with $b\ge3$ vanish at this precision.
Using \eqref{eq:extra-k} for the product at $b=0$ and
\eqref{eq:extra-l} for the three remaining terms gives
\begin{equation}\label{eq:extra-Y}
 Y_\infty(5t+1)\equiv P+125Q\theta(t)-625l_1(t)-5^5l_2(t)
                   +5^5\gamma k_0(t)\pmod{125\mathcal J^*}.
\end{equation}
Indeed the nonconstant factors in the coefficient of
$5^5k_0$ can be replaced by their values at zero modulo
$5\mathcal J$. The leading $Q$ is a unit, since reducing this
identity modulo $5\mathcal J^*$ and taking fourth differences
at zero recovers $Q(0)\equiv2\bmod5$ by
Theorem~\ref{thm:root-regularity-boundary} and
$Y_\infty-Y_2\in5\mathcal J$.

\emph{Transport to the last digits.}
For $m_i$ the least residue of $x$ modulo $5^i$, let
$x_i=(x-m_i)/5^i$ denote the tail beginning at digit $\delta_i$
of $x$, with $x_0=x$. Fix $z=z_\epsilon$. For brevity put
\[
 E_i(f)=\mathcal E_{j-i}(f;x_i,z),\qquad 0\le i\le j .
\]
Applying $\mathcal P_{j-i}$ to \eqref{eq:extra-theta} gives
$E_i(\theta)\equiv u_i E_{i+1}(\theta)\bmod5^k$ with
$u_i$ a unit whenever $1\le k\le\min(3,j-i)$.
Likewise \eqref{eq:extra-l} gives
\[
 E_i(l_b)\equiv v_{i,b}E_{i+1}(\theta)
        +5E_{i+1}(l_{b+1})+25\gamma E_{i+1}(k_0)
                      \pmod{5^k}
\]
with integral $v_{i,b}$. Thus \eqref{eq:extra-Y} expresses
$E_0(Y_\infty)$ modulo $125$ as a unit times $E_1(\theta)$,
plus a multiple of $5E_2(\theta)$, a multiple of $25E_3(\theta)$
and $25\gamma E_1(k_0)$. Indeed apply the formula for $l_b$
twice to the $-5E_1(l_1)$ term and once to $-25E_1(l_2)$.
For $j\ge7$ the first three terms combine by the unit rule
for $\theta$. Consequently
\begin{align}
 E_0(Y_\infty)&\equiv u\,E_{j-1}(\theta)\pmod{25},
                                              \label{eq:last-two}\\
 E_0(Y_\infty)&\equiv u'\,E_{j-2}(\theta)+25\gamma E_1(k_0)
                              \pmod{125},\label{eq:last-three}
\end{align}
where $u,u'$ are units. If $E_{j-1}(\theta)\equiv0\bmod5$,
the same holds for $E_i(\theta)$ for every $1\le i\le j$.
Then \eqref{eq:extra-k} modulo five under the same operation
gives $E_i(k_b)\equiv E_{i+1}(k_{b+1})\bmod5$. Hence
\begin{equation}\label{eq:terminal-k}
 E_1(k_0)\equiv E_j(k_{j-1})\equiv E_j(k_0)\pmod5,
\end{equation}
where the last step uses $k_{j-1}-k_0\in5\mathcal J$.

\emph{The surviving words.}
Suppose $B_j^*\equiv0\bmod25$ eventually. Then $\rho_j$ is
eventually constant since $\rho_{j+1}-\rho_j\equiv B_j^*\bmod5$.
If the constant is nonzero, Theorem~\ref{thm:ordinary-integer-criterion}
already gives $x\in\mathbb Z$. Suppose the constant is zero.
Inspecting the zeros of $R_0,R_1$ in that proof shows that
the even digits on the tail belong to $\{2,3\}$ and the odd ones
to $\{1,2\}$. Indeed the odd transitions must end in $\{2,3\}$
and the even transitions in $\{1,2\}$, and every pair so obtained
has zero entry.

By \eqref{eq:error125} and \eqref{eq:last-two} we must have
$\mathcal E_1(\theta;x_{j-1},z_\epsilon)\equiv0\bmod25$.
This test uses five digits starting at $j-1$. The following are
all its surviving words among the $32$ choices for each parity,
listed from least to most significant digit:
\[
\begin{array}{c|l}
 \epsilon&\delta_{j-1}\delta_j\delta_{j+1}\delta_{j+2}\delta_{j+3}\\\hline
 0&12121,\ 12231,\ 12232,\ 13121,\ 13231,\ 13232,\ 22222,\ 23122\\
 1&21322,\ 22222,\ 31212,\ 31213,\ 31323,\ 32212,\ 32213,\ 32323 .
\end{array}
\]
A word sufficiently far along this tail must have both an incoming
and an outgoing overlap in four digits with the opposite row.
Keeping precisely such words reduces the total from sixteen to
four. Repeating once leaves only $22222$ in each row. Thus
the digits are eventually all two.

\emph{The third digit.}
For tails consisting entirely of $a=0,2,4$ let $t_a=-a/4$,
the sum of that constant expansion. The two remaining tests are
\[
\begin{array}{c|rr|rr}
 &\multicolumn{2}{c|}{\mathcal E_2(\theta;t_a,z)\bmod125}
 &\multicolumn{2}{c}{\mathcal E_0(k_0;t_a,z)\bmod5}\\
 a& z=56& z=69& z=56& z=69\\\hline
 0&0&0&0&0\\
 2&25&25&0&0\\
 4&0&0&0&0
\end{array}
\]
For all three tails the $\theta$ comparison is zero modulo $25$
at scale two, hence also at scale one by the unit rule.
Equations \eqref{eq:last-two}, \eqref{eq:last-three} and
\eqref{eq:terminal-k} prove that eventually $E_0(Y_\infty)$ is
zero modulo $125$ on the first and last tails and has valuation
exactly two on the middle tail. The same holds for $B_j^*$ by
\eqref{eq:error125}.

We give the arithmetic for reproducing both tables. To test
$\mathcal E_n(f;t,z)$ modulo $5^k$ replace $t$ and $z$ by
their least residues modulo $5^d$ and $5^k$, where $d=n+2+k$.
For a word $a_0\cdots a_4$ the representative of $t$ is
$\sum_{i=0}^4 a_i5^i$ and for the constant tail it is
$a(5^d-1)/4$. Write $h_0=5^d$, $A=f(t+h_0)-f(t)$ and
$B=f(t+2h_0)-f(t)$. Use
\[
 f_1(t)\equiv(4A-B)/(2h_0)\pmod{5^{2d}},\qquad
 f_2(t)\equiv(B-2A)/(2h_0^2)\pmod{5^d}.
\]
These follow by cancelling the term of degree two or one, respectively, in the two
quadratic expansions. Values of $f$ modulo $5^{3d}$ suffice.
At $i=n,n+2$ substitute $H=5^i z$ and compute
\[
 \frac{2(f(t+H)-f(t))-(4A-B)H/h_0-(B-2A)H^2/h_0^2}
 {2\cdot5^{3i}}\bmod5^k .
\]
Indeed $2d+i-3i\ge k$ and $d+2i-3i\ge k$. Subtract the first
result from the second. For the five-digit table use $(n,k)=(1,2)$
and $u(0),\ldots,u(9375)$ by \textup{(I.34)}. For the
$\theta$ columns in the last table use $(n,k)=(2,3)$ and
$\theta(m)=m^3u(m-1)/u(m)$ modulo $5^{21}$ at $m>0$,
with $\theta(0)=0$. The grid of Section~\ref{sec:alpha-digits}
computes these values. For $k_0$ use $(n,k)=(0,1)$ and
$k_0(m)=(u(5m)-u(m))/(125u(m))$ with the integer recurrence
through index $1875$. The complete loops are in
\texttt{obstruction.py}.

Finally $2x\in\mathbb Z$ is equivalent to an eventual constant
tail of zeros, twos or fours. For integral $x$ the first and last
possibilities are exactly the usual ones. A strict half-integer
is $M-1/2$ with $M\in\mathbb Z$, and once
$0\le M+(5^b-1)/2<5^b$, every digit starting at $b$ is two.
Conversely such a tail contributes $-5^b/2$. This proves all
three assertions. Multiplying $B_j^*$ by $-5^{3j+12}$ gives
the left side of \eqref{eq:zero-test-125}.
\end{proof}

The criterion now tests a single homogeneous linear combination
of five finite roots. The entries are still required at unbounded
precision. In particular, a failure at one index excludes only a tail of the congruence
beginning at or before that index.

\subsection{A lift to 130 digits and sharp rational bounds}
\label{sec:root130}
For a nonnegative integer $n$, write
\[
 n=10^{46}n_{\mathrm H}+n_{\mathrm L},\qquad
 0\le n_{\mathrm L}<10^{46}.
\]
This convention lets us give long integers without relying on
leading zeros. Put $Q=5^{130}$ and define $M_{130}$ by
\begin{align*}
 (M_{130})_{\mathrm H}&=276245397474255407039045606337346686497153853,\\
 (M_{130})_{\mathrm L}&=5718123975501458882386419308213113958990431046.
\end{align*}

\begin{corollary}\label{cor:root130}
We have $\alpha_\infty\equiv M_{130}\pmod Q$.
If $\alpha_\infty$ is an ordinary integer, it is either at least
$M_{130}$ or at most $M_{130}-Q$. If $\alpha_\infty=x/y$ with
$x,y$ coprime integers and $y>0$, then
\[
 \max(|x|,y)\ge 2464261259072129605332904048836537760028684081.
\]
This bound is optimal for the single congruence modulo $Q$.
\end{corollary}

\begin{proof}
\emph{Precision and the three inputs.}
Write $d=5^{44}$, $q=5^{86}$ and
\[
 a=M_{90}\bmod d=137911616210667013342535352921,\qquad
 m_i=a+id\quad(i=0,1,2),
\]
using least nonnegative representatives. We use the lift of
Corollary~\ref{cor:triplelift} with the last two digits of its
output discarded. Indeed $dq=Q$ and $q\mid d^2$, so its
calculation in the auxiliary variable descends to
$\mathbb Z/q\mathbb Z$.

For both $(r,k)=(1,11)$ and $(3,10)$ the largest height is
$J=r+2k=23$. Starting at $A_0^{(0)}=1$ and taking entries
outside the current range to be zero, set
\[
 A_i^{(b)}=A_{i-1}^{(b-1)}-25^b A_i^{(b-1)}
 \quad(1\le b\le k,\ 0\le i\le b),\qquad
 A_i=A_i^{(k)},\quad W=\sum_{i=0}^k A_i.
\]
Thus $\sum A_i X^i=\prod_{b=1}^k(X-25^b)$ and $W\equiv1\bmod5$.
As in Corollary~\ref{cor:root90}, form the integer
\begin{align*}
 \mathcal N_{r,k}(m)
 &=5^{66}W\big(u(5m)-u(m)\big)\\
 &\quad-\sum_{i=0}^k A_i5^{6(k-i)}
             \big(u(5^{r+2i}m)-u(5^{r+2i-1}m)\big).
\end{align*}
Division by $5^{69}$ is exact since $66=3J-3$ and
$6(k-i)=3J-3(r+2i)$. In particular
\[
 \frac{\mathcal N_{r,k}(m)}{5^{69}W}
 =\mathcal H_1(m)-\sum_{i=0}^k \frac{A_i}{W}\mathcal H_{r+2i}(m).
\]
In \eqref{eq:alpha-extrap} take $h=2$ and $v_5(m)=0$.
The exponent $(k+1)r+k^2$ is $12+121=133$ in the first
case and $33+100=133$ in the second. Computation modulo
$5^{200}$ leaves $200-69=131$ digits. Thus the divided
residue gives $\mathcal H_1(m)-\mathcal H_\infty(m)$
modulo $5^{131}$.

\emph{Exact evaluation of the numerator.}
We detail the implementation to specify every integer in the
calculation. Put $D=\lfloor(5\cdot200-1)/4\rfloor=249$,
$K=D+1=250$ and $H=5D+9=1254$. Use the grid
$0,\ldots,D$ of Section~\ref{sec:alpha-digits}. Let $c_j$ be
the coefficient of $u(5^jm)$ in the numerator. Starting from
zeros, add $-5^{66}W,5^{66}W$ at $j=0,1$ and, for $i=0,\ldots,k$,
add $A_i5^{6(k-i)},-A_i5^{6(k-i)}$ at $j=r+2i-1,r+2i$.
In particular coincident terms are added, including those for
$i=0$ when $r=1$. Start with the constant grid $F=c_J=-1$
at index $5^Jm$. At a step from index $5y+b$ to $y$, with
$0\le b\le4$, form
\[
 P_{s,i}=L_i(s)\quad(-4\le s\le5D+4,\ 0\le i\le D),
 \qquad G=PFP^{\mathsf t}.
\]
Here $L_i$ is the integer-valued interpolation polynomial of
Section~\ref{sec:alpha-digits}. For $s$ outside the nodes use
\[
 L_i(s)=\frac{\prod_{j=0}^D(s-j)}
 {(s-i)(-1)^{D-i}(D-i)!\,i!}
\]
with exact division before reduction. On the nodes $P$ restricts
to the identity.

For the digit sum, abbreviate $\mathcal U_5(z)$ to $U(z)$.
Generate $U$ from $U(0)=1$ and
\[
 U(z+1)=U(z)\prod_{h=1}^4(5z+h)/24.
\]
For each required interval interpolate its starting value as
$\sum_{i=0}^D L_i(z)U(i)$, and apply this recurrence. For
reciprocals invert the right endpoint and multiply backwards
by the same factors. Put
\begin{align*}
 T_+(z,h)&=U(z)\prod_{s=1}^h(5z+s)\qquad(h\ge0),\\
 T_-(z,h)&=U(z)^{-1}
 \begin{cases}
 \displaystyle\prod_{s=1}^h(5z+s)^{-1},&0\le h\le4,\\
 \displaystyle\prod_{s=h+1}^0(5z+s),&h<0 .
 \end{cases}
\end{align*}
For each $0\le t_0,v\le4$ put $t=t_0-5$ if $t_0+v\ge5+b$,
and $t=t_0$ otherwise. In \textup{(I.67)} the eight
factors group into four products on the respective indices
$k',\ell,k'+\ell,k'-\ell$:
\begin{align*}
 F_1(k',t)&=T_+(y,b)^2T_-(k',t)T_-(y-k',b-t)^2,\\
 F_2(\ell,v)&=T_-(\ell,v)^2T_-(y-\ell,b-v),\\
 F_3(s,h)&=T_+(s,h)T_-(s-y,h-b),\\
 F_4(s,h)&=T_-(s,h).
\end{align*}
In $F_3$ the shift $h=t+v$ satisfies $0\le h\le b+4$.
In $F_4$ the shift $t-v$ lies between $-8$ and $4$.
Also $b-t\le4$, since a downward shift requires $t_0\ge b+1$.
Consequently every requested inverse is of a unit. The new grid
for $0\le k',\ell\le D$ is
\begin{align*}
 F_{\rm new}(k',\ell)
 &=c+\sum_{t_0,v=0}^4 F_1(k',t)F_2(\ell,v)
   F_3(k'+\ell,t+v)\\
 &\hspace{33mm}{}\cdot F_4(k'-\ell,t-v)G_{5k'+t,5\ell+v}.
\end{align*}
For the first $J$ steps take $b=0$ and successively
$c=c_{J-1},\ldots,c_0$. Then take $c=0$ and the successive
digits of $m$ until the index $n$ is at most $D$. The final
sum is
\[
 \sum_{k'=\lceil n/2\rceil}^n\ \sum_{\ell=n-k'}^{k'}
 F(k',\ell)\binom{n}{k'}^2\binom n\ell
            \binom{k'}\ell\binom{k'+\ell}n .
\]
For a single value $u(m)$ start at $m$ with constant grid one
and skip the initial $J$ steps. These rules preserve the weighted
sum at every descent by Lemma~\textup{I.15.8} and the
interpolation argument of Section~\ref{sec:alpha-digits}.

Each residue in the device calculation has $20$ digits in
base $\beta=5^{10}=9765625$. Discard terms of degree at least
$20$ in products since $\beta^{20}=5^{200}$. A coefficient in
a matrix dot product receives at most $20K$ products of digits.
The digit sum uses at most $26$ terms with intermediate products
reduced, so the same bound applies. If the incoming carry is at
most $20K(\beta-1)$, the sum including that carry is at most
\[
 20K(\beta-1)^2+20K(\beta-1)=476837109375000000<2^{59}.
\]
Division by $\beta$ preserves the carry bound, starting with
carry zero. The factors are promoted before multiplication to
unsigned 64-bit arithmetic. The largest array contains
$20H^2=31450320$ words, so the flattened indices fit in signed
32-bit arithmetic. The host uses arbitrary-precision integers
for all coefficient, interpolation and final binomial operations.
As a separate check, the three choices
\[
 (m,(c_j))=(15625,(1)),\quad (121,(1,-6,71,34)),\quad
 (1,(-1,0,2,67,41,9,10))
\]
give the same residues modulo $5^{200}$ as the integer recurrence
\textup{(I.34)} through index $15625$.

\emph{Numerical residues and correction.}
For $(r,k)=(1,11)$ let $V_i$ be the divided residue at $m_i$
modulo $5^{131}$ and let $U_i=u(m_i)\bmod q$.
The computation gives the following high and low parts, with
the convention at the beginning of this subsection:
\begin{align*}
 (V_0)_{\mathrm H}&=1737188397602758327244525999850890578323236170,\\
 (V_0)_{\mathrm L}&=4675848639971064812925760634243488311767578125,\\
 (V_1)_{\mathrm H}&=164321029479184147717382224968386829933290966,\\
 (V_1)_{\mathrm L}&=320769729739026843162719160318374633789062500,\\
 (V_2)_{\mathrm H}&=2350134857799061179883532449835603851803318083,\\
 (V_2)_{\mathrm L}&=2530089718957214017791557125747203826904296875.
\end{align*}
Each $V_i$ is divisible by $5d$. Since $5^{131}/(5d)=q$,
the quotient multiplied by $U_i^{-1}$ gives the residue
$R_i=Y_\infty(m_i)/d$ modulo $q$. Explicitly,
\begin{align*}
 U_0&=1206467553258265138736744672143181742436251721670281975861979,\\
 U_1&=656862876957906888105802539134573956146985154000874020313437,\\
 U_2&=38560227886853043406604935951143868562401854003977125846183,\\
 R_0&=51118563579306450126213042902932815647196304051700166327294,\\
 R_1&=394708659695800064537936969359301768238411260062962508284441,\\
 R_2&=461620917180403666693772445793458665783514870783087154929088.
\end{align*}
With $A=R_0$, $2B=4R_1-3R_0-R_2$ and $2C=R_2-2R_1+R_0$,
all in $\mathbb Z/q\mathbb Z$, this gives
\begin{align*}
 B&=481929015432438620539668151467474980114270628656831189613397,\\
 C&=1154130787798160735858631856348210931173525750637054443359375.
\end{align*}
Here $B\equiv2\bmod5$ and the least representative of $C$
is $d\cdot203036835385336471939650285663$.
Thus $C^2=0$ in the ring. The respective residues of
$t_0=-A/B$ and $t=t_0-Ct_0^2/B$ are
\begin{align*}
 t_0&=434255154586125353655974867792266168330629578809856521661623,\\
 t&=485976042628074690635312772821563130642120949010967361505373.
\end{align*}
Substitution gives $A+Bt+Ct^2\equiv0\bmod q$ and
$a+dt=M_{130}$. This agrees with $M_{90}$ modulo $5^{90}$.
The second pair $(r,k)=(3,10)$ gives, by direct evaluation at
this last integer,
\[
 \mathcal N_{3,10}(M_{130})\equiv0\pmod{5^{200}}.
\]
Indeed the divided residue is zero modulo $5^{131}$, and the
normalizing factor is $5^{69}$ times a unit. This also certifies
the congruence by Corollary~\textup{I.15.20} without the three
samples. Both computations use the same grid implementation.

\emph{Height.}
Since $0<M_{130}<Q$, the extremal integer representatives have
the stated signs and values. For the rational case put
\begin{align*}
 \mathfrak{a}&=2671157552471793738247872388367132499188479901,\\
 \mathfrak{b}&=1073908318259265165589320902183777553509052381,\\
 \mathfrak{c}&=-711801562766721241954601466343040166264902524,\\
 \mathfrak{d}&=2464261259072129605332904048836537760028684081.
\end{align*}
Integer multiplication gives
\begin{align*}
 \mathfrak{b} M_{130}-\mathfrak{a}&=403795703512711606944177536359792217252047993\,Q,\\
 \mathfrak{d} M_{130}-\mathfrak{c}&=926576404919811848136717412308759873517688114\,Q,\\
 \mathfrak{a}\mathfrak{d}-\mathfrak{b}\mathfrak{c}&=Q,\qquad
 (\mathfrak{d}-\mathfrak{c})\mathfrak{d}<2Q,\qquad(\mathfrak{a}+\mathfrak{b})\mathfrak{d}<2Q.
\end{align*}
If $x/y$ is a reduced rational equal to $\alpha_\infty$,
integrality at five gives $5\nmid y$ and $x\equiv M_{130}y\bmod Q$.
It follows that
\[
 \lambda=(\mathfrak{d}x-\mathfrak{c}y)/Q,\qquad \mu=(\mathfrak{a}y-\mathfrak{b}x)/Q
\]
are integers and $(x,y)=\lambda(\mathfrak{a},\mathfrak{b})+\mu(\mathfrak{c},\mathfrak{d})$.
For $\max(|x|,y)<\mathfrak{d}$ the strict inequalities imply
$|\lambda|,|\mu|<2$. If only one coefficient is nonzero,
the height is at least $\mathfrak{d}$ since $\mathfrak{a}>\mathfrak{d}$. For equal nonzero
signs $|y|=\mathfrak{b}+\mathfrak{d}>\mathfrak{d}$, and for opposite signs
$|x|=\mathfrak{a}-\mathfrak{c}>\mathfrak{d}$. The zero pair is excluded by $y>0$.
Finally $|\mathfrak{c}|<\mathfrak{d}$, $\gcd(\mathfrak{c},\mathfrak{d})\mid Q$ and $5\nmid \mathfrak{d}$.
Hence $\mathfrak{c}/\mathfrak{d}$ is a reduced representative attaining this height.
\end{proof}

\subsection{Sharp bounds for affine forms in the root}
\label{sec:affine130}
For integers $x$ and $y>0$ set $P(x,y)=\max(1,|x|)y$ and
$w(x,y)=v_5(y\alpha_\infty-x)$, with $v_5(0)=+\infty$.
In contrast to the preceding maximum height, this product
detects approximants with one coordinate much smaller than the
other. Define
\[
 C_*=\frac{5^{46}}{338\cdot42164081370722788797680547},
 \qquad P_*=167572\,Y_*,
\]
where, with the convention of Section~\ref{sec:root130},
\begin{align*}
 (Y_*)_{\mathrm H}&=9688433670907915623828696024844796225,\\
 (Y_*)_{\mathrm L}&=5581831936302439219340511237500990507658957757.
\end{align*}

\begin{theorem}\label{thm:affine130}
For all integers $x$ and $y>0$, without any coprimality restriction,
\begin{equation}\label{eq:affine130}
 5^{\min(130,w(x,y))}\le C_*P(x,y).
\end{equation}
The constant is sharp. Moreover the minimum of $P(x,y)$ over
all pairs with $w(x,y)\ge130$ equals $P_*$, and
$5^{126}<P_*<5^{127}$. In particular, if $P(x,y)<P_*$ then
\[
 y\alpha_\infty-x\ne0,\qquad
 5^{w(x,y)}\le C_* P(x,y)<5^6P(x,y).
\]
This includes all $P(x,y)<5^{130-6}$. The exponent six is the
least nonnegative integer $c$ for which
$P(x,y)<5^{130-c}$ implies $5^{w(x,y)}\le5^c P(x,y)$.
\end{theorem}

\begin{proof}
\emph{A finite minimization.}
Fix $1\le k\le130$, write $N=5^k$ and let $m$ be the least
residue of $M_{130}$ modulo $N$. We have $0<m<N$ and
$\gcd(m,N)=1$. The condition $w(x,y)\ge k$ is equivalent to
$x=my-hN$ for an integer $h$. This equivalence includes exact
zeros of the affine form. For $x=0$ the condition means $N\mid y$,
and $P(0,y)=y\ge N$. In fact $w(0,y)=v_5(y)$ since
$\alpha_\infty$ is a unit. For $y\ge N$ we also have $P(x,y)\ge N$.

To treat $0<y<N$ use the Euclidean algorithm
\[
 R_{-1}=N,\quad R_0=m,\qquad
 s_{i+1}=\lfloor R_{i-1}/R_i\rfloor,\quad
 R_{i+1}=R_{i-1}-s_{i+1}R_i
\]
for $i\ge0$ while $R_i>0$. These $R_i$ are local remainders.
Let $R_{t+1}=0$ be the first zero, so $R_t=1$.
Generate the convergents of $m/N$ by
\begin{align*}
 (p_{-1},q_{-1})&=(1,0),\qquad (p_0,q_0)=(0,1),\\
 (p_{i+1},q_{i+1})&=s_{i+1}(p_i,q_i)+(p_{i-1},q_{i-1}).
\end{align*}
The determinant of two consecutive columns changes sign at
each step and starts at one. The signed remainders start at
$-N,m$ and satisfy the same addition rule. Consequently
\begin{align}
 q_i m-p_iN&=(-1)^i R_i,\qquad
 |p_iq_{i+1}-p_{i+1}q_i|=1,\notag\\
 N&=q_{i+1}R_i+q_iR_{i+1}.\label{eq:affine-euclid}
\end{align}
For the second line, multiply the two signed remainder equalities
by $q_{i+1},q_i$ respectively and subtract. In particular
$q_{t+1}=N$. The denominators increase strictly after a possible
initial equality $q_0=q_1=1$.

We prove the needed form of Legendre's criterion. Choose the
last $i$ with $q_i\le y$, so $q_i\le y<q_{i+1}$.
The determinant identity gives integers $a,b$ with
\[
 (h,y)=a(p_i,q_i)+b(p_{i+1},q_{i+1}).
\]
If $b\ne0$, the bounds $0<y<q_{i+1}$ force $a\ne0$ and
opposite signs. The two signed remainders then give
$|x|=|a|R_i+|b|R_{i+1}\ge R_i$. Also
$|hq_i-p_i y|=|b|\ge1$, whence
\[
 N\le |hq_i-p_i y|N
   =|y(q_i m-p_iN)-q_i x|
   \le yR_i+q_i|x|\le2y|x|.
\]
Thus $|m/N-h/y|<1/(2y^2)$ forces $b=0$, including when $h/y$
was not given in lowest terms. In that case $y=a q_i$,
$|x|=aR_i$ and $P(x,y)=a^2 q_iR_i$ with $a\ge1$.
In the complementary case $b\ne0$ the stronger inequalities
$y\ge q_i$, $|x|\ge R_i$ also give $P(x,y)\ge q_iR_i$.
Conversely every pair $((-1)^iR_i,q_i)$ has $w\ge k$, and
$q_0R_0=m<N$. Combining all cases proves
\begin{equation}\label{eq:affine-min}
 \min_{w(x,y)\ge k}P(x,y)=\min_{0\le i\le t}q_i R_i .
\end{equation}

\emph{Uniform estimate and exact constant.}
By \eqref{eq:affine-euclid},
\begin{equation}\label{eq:affine-quotient}
 \frac{N}{q_iR_i}
 =\frac{q_{i+1}}{q_i}+\frac{R_{i+1}}{R_i}
 =s_{i+1}+\frac{q_{i-1}}{q_i}+\frac{R_{i+1}}{R_i}
 <s_{i+1}+2 .
\end{equation}
To evaluate the bound start at $m=1$ for $k=1$, or reduce
$M_{130}$ directly for each $k$. For each nonzero $R_i$ count
one division, record $s_{i+1}$, and compare $q_iR_i$ with
the smallest product at that $k$. Fractions across different
$k$ are compared by cross multiplication. The table lists
the total number of divisions and largest quotient in each block:
\[
\begin{array}{c|rr@{\qquad}c|rr}
 k&\text{count}&\max s_{i+1}&k&\text{count}&\max s_{i+1}\\\hline
 1\text{--}10&85&71&71\text{--}80&1021&510\\
 11\text{--}20&209&207&81\text{--}90&1227&385\\
 21\text{--}30&345&239&91\text{--}100&1314&3895\\
 31\text{--}40&479&2633&101\text{--}110&1503&1041\\
 41\text{--}50&580&9971&111\text{--}120&1634&1134\\
 51\text{--}60&722&4205&121\text{--}130&1742&1391\\
 61\text{--}70&876&9005&&&
\end{array}
\]
Among $11737$ divisions the unique largest quotient is at
$k=46$, $i=49$:
\begin{align*}
 R_{48}&=3370333=9971\cdot338+135,\qquad R_{49}=338,\\
 q_{48}&=4592584579255140153202673,\qquad
 q_{49}=42164081370722788797680547,\\
 q_{50}&=9971q_{49}+q_{48}=420422647932056182241825936810 .
\end{align*}
All other quotients are at most $9005$. Thus their ratios in
\eqref{eq:affine-quotient} are less than $9007$, whereas the
displayed step gives $C_*>9971$. In particular
\[
 c=\lceil\log_5(9971+2)\rceil=6,\qquad 5^5<C_*<9973<5^6 .
\]
Take $k=\min(130,w(x,y))$. If $k=0$ then $1\le P(x,y)$.
Otherwise \eqref{eq:affine-min} gives \eqref{eq:affine130}.
For $x=-338$ and $y=q_{49}$ of the displayed step we have
$5^{46}\mid yM_{130}+338$ and $5^{47}\nmid yM_{130}+338$.
Thus $w=46$ and equality holds. This same pair has
$P=14251459503304302613616024886<5^{124}$, so no $c\le5$
can work in the asserted implication.

At $k=130$ the minimum in \eqref{eq:affine-min} occurs at
$i=170$ with $R_{170}=167572$, $q_{170}=Y_*$,
$s_{171}=452$ and $R_{171}=38065$. Therefore the pair
$(167572,Y_*)$ attains $P_*$. In fact
$\gcd(167572,Y_*)=1$ and $5\nmid Y_*$.
Direct multiplication gives
\begin{align*}
 (P_*)_{\mathrm H}&=1623510207101381236916222250275292193109235,\\
 (P_*)_{\mathrm L}&=8741230072344863328149090515981349426869256004 .
\end{align*}
Comparison with $5^{126}$ and $5^{127}$ gives the stated interval.
Consequently $P<P_*$ forces $w<130$, proving the untruncated
bound as well.
\end{proof}

In particular every rational equality $\alpha_\infty=x/y$ would
require $P(x,y)\ge P_*$. A finite residue cannot exclude all larger
products. The files \texttt{triple/evaluate.py} and
\texttt{triple/grid.cu} implement the grid. The separate
\texttt{triple/certificate.py} reads \texttt{triple/run.log},
checks the arithmetic from the three recorded samples and the
reported direct test, and recomputes the lattice and Euclidean
bounds using integers. It does not regenerate the grid values.

\section{A scalar code for all the digits of the limiting root}
\label{sec:scalar-code}
The tests of Theorem~\ref{thm:three-extra-root} involve eventual
vanishing. We now retain the nonzero residues as well. They encode
all the digits, with a delay of one observation. Put
$x=\alpha_\infty$ and write $\delta_i$ for digit $i$ of $x$,
starting at zero. For $j\ge7$ put
\[
 \beta_j=B_j^*\bmod25
 =-\frac{D_{j+4}-(1+5^6)D_{j+2}+5^6D_j}{5^{3j+12}}\bmod25 .
\]
The five finite roots in this expression are sufficient at
precision $3j+14$. We use the ring $\mathbb Z/25\mathbb Z$.

\begin{theorem}[Two-digit observations]\label{thm:scalar-decoder}
A fixed finite-state rule recovers $\delta_{j+3}$ from its state
and $\beta_j,\beta_{j+1}$ for every $j\ge7$. The starting state
is given below. In particular,
\[
 x\in\mathbb Q\quad\Longleftrightarrow\quad
                      (\beta_j)_{j\ge7}\ \text{is eventually periodic}.
\]
If $L$ and $T$ are the least eventual periods of the digits and
observations, respectively, then
\begin{equation}\label{eq:scalar-period}
              L\mid\operatorname{lcm}(2,T),\qquad T\mid20L .
\end{equation}
Moreover, if the observations are eventually constant, this constant
is zero and $2x\in\mathbb Z$.
\end{theorem}

\begin{proof}
\emph{One step in the unit factor.}
For $\epsilon=0,1$, $0\le w<3125$ set
\[
 e_\epsilon(w)=\mathcal E_1(\theta;w,z_\epsilon)\bmod25,\qquad
       (z_0,z_1)=(56,69),\quad\theta=\theta_0 ,
\]
using the notation of Theorem~\ref{thm:three-extra-root}.
We first make the varying unit in \eqref{eq:last-two} explicit.
For $0\le a,b<5$ define $Q_{ab}$ by
\begin{equation}\label{eq:scalar-Q}
 (Q_{ab})_{a,b=0}^4=
 \begin{pmatrix}
 24&9&19&4&14\\
 3&13&23&8&18\\
 24&24&24&24&24\\
 18&8&23&13&3\\
 14&4&19&9&24
 \end{pmatrix}.
\end{equation}
To obtain this matrix take the ratio of the entries of
$T_a(P_0,t)(1,125(\sigma+\tau\theta_1(t)))^{\mathsf t}$
as in the proof of Theorem~\ref{thm:root-regularity-boundary}.
Here the second entry is divided by the first, and $\sigma,\tau$
are evaluated at $(P_0,t)$. The coefficient of $125\theta(t)$
in \eqref{eq:extra-theta}, evaluated modulo $25$, is
\[
 \frac{\det(T_a(P_0,t))\,\tau(P_0,t)}{(T_a(P_0,t)_{11})^2}
 =\frac{-(-27)^{a+5}}{N(P_0,t-1)_{12}\,(T_a(P_0,t)_{11})^2}.
\]
In fact for a fractional linear function $(C+Dz)/(A+Bz)$ the
linear coefficient at zero is $(AD-BC)/A^2$. The correction
$125\sigma$ in the denominator has no effect modulo $25$.
Also $\det T_a=(-27)^a$ and $\det N=(-27)^5$.
All these series in the displayed quotient lie in $\mathcal D$
and the denominators are units, so $t\bmod5$ suffices. For the
entries of \eqref{eq:scalar-Q} take $t=b$. Start at the identity
and left multiply, for $i=0,\ldots,a-1$, by
\[
 \begin{pmatrix}
 (k+1)^{-3}(2k+1)(9k^2+9k+3)&27(k+1)^{-3}\\
 (k+1)^3&0
 \end{pmatrix},\qquad k=5b+i .
\]
For $N(P_0,b-1)$ use four steps with $b-1$ in place of $b$ and
left multiply by $C(P_0)(5b-1)$.

Let $x_i$ be the tails of $x$ as in the proof of
Theorem~\ref{thm:three-extra-root}. With $E_i(f)=
\mathcal E_{j-i}(f;x_i,z_\epsilon)$, $\epsilon=j\bmod2$, the product rule
therefore gives
\[
 E_i(\theta)\equiv Q_{\delta_i,\delta_{i+1}}E_{i+1}(\theta)
                   \pmod{25}\qquad(1\le i\le j-2).
\]
The initial multiplier in this transport is independent of $j$.
In detail, \eqref{eq:extra-Y} gives, for $j\ge3$,
\[
 E_0(Y_\infty)\equiv Q^\circ(x_1)E_1(\theta)-5E_1(l_1)
                  \pmod{25},
\]
where $Q^\circ$ denotes the unit series in that formula.
By \eqref{eq:extra-l}, $E_1(l_1)\equiv V^\circ(x_2) E_2(\theta)
\bmod5$ for the corresponding coefficient series $V^\circ$ at
digit $\delta_1$. Thus the multiplier of $E_1(\theta)$ is
$Q^\circ(x_1)-5 V^\circ(x_2)/Q_{\delta_1,\delta_2}$
modulo $25$. It is a fixed unit.

Write $w_j=\delta_{j-1}+5\delta_j+25\delta_{j+1}+125\delta_{j+2}$
and $q(w)=Q_{w\bmod5,\,\lfloor w/5\rfloor\bmod5}$. Dividing
\eqref{eq:error125} by $d=Y_\infty'(x)$ modulo $25$ now gives
units $\varpi_j$ such that
\begin{equation}\label{eq:scalar-rule}
 \beta_j=\varpi_j e_\epsilon(w_j+625\delta_{j+3}),\qquad
 \varpi_{j+1}=\varpi_j q(w_j).
\end{equation}
The sign $-1$ and the factor $d^{-1}$ are included in $\varpi_j$.
The precision rule for $\mathcal E_1$ explains why just these five
digits occur.

\emph{Initial state.}
One has $(\epsilon,w_7,\varpi_7)=(1,387,24)$. Here are the details needed
to recover the unit without assuming any later observations.
By Theorem~\ref{thm:jet-uniform-five},
$Y_\infty-Y_3=25Z_2\in25\mathcal J$. Both the derivative and the
normalized remainders therefore agree modulo $25$.
Take $t=M_{130}\bmod5^{11}=6056046$, $h=5^{11}$ and $z=19$,
the residue of $z_1$ modulo $25$. Evaluate
\[
 f(m)=Y_3(m)=
 \frac{5^6(u(5m)-u(m))+u(25m)-u(125m)}{5^{10}u(m)}
 \pmod{5^{33}}.
\]
Here $u(m)=A_\zeta(m)$ is the original sequence, as distinct
from the indexed units $\varpi_j$ in \eqref{eq:scalar-rule}.
The grid of Section~\ref{sec:alpha-digits} is used with exponent
$43$ and coefficients $(-5^6,5^6,1,-1)$ for the numerator,
then exponent $33$ and coefficient $1$ for $u(m)$. Exact division
by $5^{10}$ precedes inversion of $u(m)$. This gives
\[
\begin{array}{r|r}
 m& f(m)\\\hline
 t&65257038501211363279825\\
 t+h&61755188206310093748575\\
 t+2h&22490851453584117186075\\
 t+5^7z&27778936665808376404825\\
 t+5^9z&73359905703142306639200
\end{array}
\]
To specify all the divisions, put $a=f(t+h)-f(t)$,
$b=f(t+2h)-f(t)$ and
\[
 J_i=\frac{2(f(t+5^i z)-f(t))
 -((4a-b)/h)5^i z-((b-2a)/h^2)5^{2i}z^2}{2\cdot5^{3i}} .
\]
The coefficient precision argument in
Theorem~\ref{thm:three-extra-root} gives $J_i\equiv
\mathcal R_i(f;t,z)\bmod25$ for $i=7,9$. Indeed the errors
after division have orders at least $22-2i$ and $11-i$.
The same comparison of quadratic polynomials shows
$d\equiv a/h\equiv22\bmod25$, and $J_9-J_7\equiv13\bmod25$.
Thus $\beta_7\equiv-13/22\equiv21\bmod25$.
Digits six through ten of $M_{130}$ give $w_7+625\delta_{10}=387$
and $e_1(387)=4$, yielding $\varpi_7\equiv21/4=24\bmod25$.

\emph{Decoding with one look-ahead.}
For $\epsilon\in\{0,1\}$, $0\le w<625$ and $0\le a<5$ set
\[
 S_{\epsilon,w,a}=\big\{(e_\epsilon(w+625a),
     e_{1-\epsilon}(\lfloor w/5\rfloor+125a+625b)):0\le b<5\big\}.
\]
At fixed $\epsilon,w$ the five sets are pairwise disjoint. The following
is a finite verification with all ranges included. Compute
$\theta(m)$ modulo $5^{15}$ through $m=9375$ by
\textup{(I.34)} as in Theorem~\ref{thm:three-extra-root}.
An equivalent residue-only computation starts at $\theta(0)=0$
and sets, for $m\ge1$,
\[
 c=3(2m-1)(3m(m-1)+1)+27\theta(m-1),\qquad g=v_5(m).
\]
The recurrence gives $c=m^3u(m)/u(m-1)$, so $v_5(c)=3g$.
When $3g\ge15$ put $\theta(m)=0$ modulo $5^{15}$.
Otherwise use
\[
 \theta(m)\equiv 5^{3g}(m/5^g)^6(c/5^{3g})^{-1}\pmod{5^{15}} .
\]
The inverse is needed only to precision $15-3g$.
For each $t=0,\ldots,3124$ use the preceding formula for $J_i$
with $f=\theta$, $h=5^5$, $i=1,3$ and $z=z_\epsilon\bmod25$.
The errors now have orders at least $10-2i$ and $5-i$.
Set $e_\epsilon(t)=J_3-J_1\bmod25$. For every $w$ and each $a,b$
insert the indicated pair into $S_{\epsilon,w,a}$, discarding duplicates.
Counting distinct first entries, the sum of the five set sizes,
and the size of their union gives
\[
\begin{array}{c|rrr|cc}
 &\multicolumn{3}{c|}{\#w\text{ with indicated first-entry count}}
 &\sum_a|S_{\epsilon,w,a}|&|\bigcup_a S_{\epsilon,w,a}|\\
 \epsilon&2&3&4&\text{all }w&\text{all }w\\\hline
 0&125&375&125&15&15\\
 1&125&375&125&15&15
\end{array}
\]
Equality of the last columns proves disjointness. Given
$(\epsilon,w,\varpi)=(j\bmod2,w_j,\varpi_j)$ and the two observations, find
the unique $a$ such that
\[
 (\beta_j/\varpi,\,\beta_{j+1}/(\varpi q(w)))\in S_{\epsilon,w,a}.
\]
By \eqref{eq:scalar-rule}, this is $\delta_{j+3}$. Replace the
state by $(1-\epsilon,\lfloor w/5\rfloor+125a,\varpi q(w))$. In particular
an eventually periodic input stream gives eventually periodic
digits, by recording the input phase with this finite state.
Conversely, on a digit tail of period $L$ the product of the
$q(w_j)$ over any $L$ successive positions is a fixed unit.
Its twentieth power is one since there are twenty units modulo
$25$. Parity also returns after $20L$ steps. Thus $T\mid20L$,
and the equivalence with rationality follows as in
Corollary~\ref{cor:profile-period}.

\emph{The converse period bound.}
Suppose first that the observations eventually vanish.
Theorem~\ref{thm:three-extra-root} gives $2x\in\mathbb Z$, so
$L=1$. Otherwise work on a periodic tail of all the states and
put $H=\operatorname{lcm}(2,T)$. Comparing shifts by multiples
of $H$ preserves both the parity and every observation.
There are $L/\gcd(H,L)$ distinct digit tails among these shifts.
We show that this number is one. We give the finite graph checks
explicitly, since the existence of a decoder alone only gives a
bound involving its state count.

Put $d_0=1$ if a unit observation occurs on this tail and $d_0=5$
otherwise, and $N_0=25/d_0$. Align all shifts at a position with
$v_5(\beta_j)=v_5(d_0)$. In the second case a state unit need
only be kept modulo five. Indeed every $e_\epsilon$ occurring on the
tail is then divisible by five, and changing a lift of $\varpi$
modulo five does not affect either decoded entry. The unit
update is also well defined modulo five. Thus different digit
tails have different pairs $(w,\varpi\bmod N_0)$ at every step.
Otherwise the decoder would give identical futures, impossible
for distinct phases of a periodic word.

First form a directed graph with vertices $(\epsilon,w,w',r)$, where
$\epsilon=0,1$, $0\le w,w'<625$ and $r$ is a unit modulo $25$. Delete
the vertices with $w=w'$ and $r=1$. The unit ratio is that of
the second state to the first. For $a,a'=0,\ldots,4$ test
\[
 t=w+625a,\qquad t'=w'+625a',\qquad e_\epsilon(t)=r e_\epsilon(t').
\]
For equality include the edge to
\[
 (1-\epsilon,\lfloor t/5\rfloor,\lfloor t'/5\rfloor,r q(w')/q(w))
\]
if the target is present. Mark all sources and all targets.
Simultaneously remove vertices missing either mark and their incident
edges, then repeat. Periodic paired paths survive every removal.
The counts, with round zero before any removal, are
\[
\begin{array}{c|rrrrrr}
 \text{round}&0&1&2&52&53&54\\\hline
 \text{vertices}&15623750&607612&183108&2260&2256&2256 .
\end{array}
\]
There are $2818$ remaining edges. Now discard edges with
$d_0\nmid e_\epsilon(t)$, reduce both ratios modulo $N_0$ and discard
any edge with coinciding states at either end, meaning equal
words and ratio one after this reduction. Retain the value
$e_\epsilon(t)$ on each edge. The following tests use this reduced graph.

\emph{Excluding three different phases.}
At each parity join $(w,b)$ to $(w',br)$, for all units $b$
modulo $N_0$, whenever the vertex $(\epsilon,w,w',r)$ starts an edge
whose retained value divided by $d_0$ is a unit modulo five.
These adjacencies are symmetric by interchanging the two states.
Enumerate all triples of distinct pairwise adjacent states with
at least one unit coordinate equal to one. This normalization is
permitted because multiplying all three units by the same unit
preserves equality of observations and the specified valuation.
For each such triple and each of the $5^3$ choices of appended
digits, compute for each state $(w,b)$ with appended digit $a$
\[
             b e_\epsilon(w+625a)\bmod25,\qquad
             (\lfloor w/5\rfloor+125a,\ bq(w)\bmod N_0).
\]
Use the least positive representative of $b$. Retain equal
observations divisible by $d_0$, requiring exact order $v_5(d_0)$
at the first step only, and retain only triples of distinct next
states. Store these triples unordered, deleting duplicates,
and change parity. Their successive counts for either starting
parity are
\[
 \begin{array}{c|rrrrrr}
 d_0\backslash\text{steps}&0&1&2&3&4&5\\\hline
 1&10&88&128&118&60&0\\
 5&15&187&130&20&0&0 .
 \end{array}
\]
Any three phases would survive indefinitely. Thus at most two
phases occur.

\emph{Excluding interchange of two phases.}
If two phases occur, advancing by $H$ interchanges them. Twice
this shift leaves each digit unchanged. The associated unit then
also returns modulo $N_0$, since an observation of order $v_5(d_0)$
with the same $e_\epsilon(t)$ determines this reduced unit.
After normalizing the first unit to one, a start
$(\epsilon,w,w',r)$ must therefore lead to $(\epsilon,w',w,r^{-1})$ with
the first unit now $r$. Attach a coordinate $b$ modulo $N_0$
to the reduced graph, initialized to one and replaced by
$bq(w)$ at each edge. For each start take the targets of all
first edges at the specified exact order. Adjoin all successors
without the exact order condition until no new vertex is added.
The size of the union of these reachable sets and the number of
starts reaching their own specified target are as follows.
\[
\begin{array}{c|rrr}
 d_0&\text{starts}&\text{reachable vertices}&
 \text{successful interchanges}\\\hline
 1&1028&37792&0\\
 5&370&962&0
\end{array}
\]
Equivalently, assign one bit to each start, put each bit on
its allowed first targets and propagate by bitwise union along
all edges. After $k$ sweeps all paths of length at most $k$
with the allowed first edge have propagated. Stabilization gives
exact reachability because every propagated bit has such a path.
This proves $L\mid H$.

Finally, if $T=1$ then $L\mid2$. For each $w=a+5b+25a+125b$,
$0\le a,b<5$, put $w'=b+5a+25b+125a$. At parity zero the first
two outputs after division by the starting unit must satisfy
\[
 e_0(w+625a)=q(w)e_1(w'+625b).
\]
To be constant the left side must also equal
$q(w)q(w')e_0(w+625a)$. Testing the $25$ pairs with the table
rule above leaves just $(0,0),(2,2),(4,4)$, each with zero
output. Theorem~\ref{thm:three-extra-root} finishes the proof.
\end{proof}

\begin{corollary}[Complexity and automaticity]\label{cor:scalar-automatic}
For an infinite sequence $v$ over a finite alphabet write $P_v(n)$
for its number of distinct blocks of length $n$.
Let $\mathbf a=(\delta_i)_{i\ge6}$ and
$\boldsymbol\beta=(\beta_j)_{j\ge7}$. For every $n\ge1$,
\[
 P_{\boldsymbol\beta}(n)\le40P_{\mathbf a}(n+4),
 \qquad P_{\mathbf a}(n+3)\le25000P_{\boldsymbol\beta}(n).
\]
If $\liminf_{n\to\infty} P_{\boldsymbol\beta}(n)/n<\infty$,
then $x$ is either rational or transcendental, with the rational
case exactly characterized by eventual periodicity of the observations.
For every integer $k\ge2$ the digit and observation sequences
are simultaneously $k$-automatic or simultaneously nonautomatic.
Here $k$-automatic means that the $k$-kernel, defined for a
sequence $(v_n)_{n\ge0}$ by
\[
 \{(v_{k^e n+r})_{n\ge0}:e\ge0,\ 0\le r<k^e\},
\]
is finite. Under this convention both sequences are reindexed
from zero.
\end{corollary}
\begin{proof}
A digit block of length $n+4$, a parity and one of twenty
initial units give $n$ observations. Conversely $n$ observations
together with one of $2\cdot625\cdot20$ initial states give the
four initial digits and $n-1$ further digits. This proves the
two inequalities. Restoring the six omitted digits adds at most
six blocks of any given length. The second inequality therefore
contradicts the superlinear block complexity of the digits of
an algebraic irrational in $\mathbb Q_5$ if the given lower
limit is finite, by Adamczewski and Bugeaud
\cite[Theorem~1B]{AdamczewskiBugeaud2007}. The rationality test
is Theorem~\ref{thm:scalar-decoder}.

For completeness, a deterministic finite-state machine emitting one
letter at each input step preserves finiteness of the kernel.
Indeed let $W_n$ list the $n$th entries of all sequences in the
input kernel. Then $W_{kn+i}$ is a fixed function of $W_n$ for
$0\le i<k$, by the kernel definition. Hence $W_n$ determines
the whole input block of length $k^e$ beginning at $k^e n$.
Its action on the machine states is a map $F_e(W_n)$ of a finite
set to itself. There are only finitely many functions $F_e$
because $W_n$ also ranges over a finite set. The state entering
block $n$ is obtained by composing $F_e(W_0),\ldots,F_e(W_{n-1})$
in reading order on the initial state. As $e$ varies this gives
only finitely many sequences of entrance states. The output at
offset $r$ within the block is a function of this entrance
state and $W_n$, both from finite alphabets, proving finiteness
of the output kernel.

Fixed delays or advances preserve the property. For an advance
by $h\ge0$, dividing $r+h$ by $k^e$ gives the corresponding
kernel sequence advanced by at most $h$ positions. For a delay
divide $r-h$ instead and allow a prefix of length at most $h$
over a finite alphabet. Finite products of such sequences
also have finite kernel, since taking a subsequence acts on
every component. Apply these facts to the five-digit windows
in \eqref{eq:scalar-rule}, and in the other direction to pairs
of consecutive observations with the decoder. Finally a
finite-kernel sequence has $O(n)$ length-$n$ blocks. Take
$k^{e-1}<n\le k^e$. Each block lies in two adjacent blocks of
length $k^e$, specified by $W_m,W_{m+1}$ at some index $m$,
and one of $k^e<kn$ offsets. Thus a nonperiodic automatic stream,
where nonperiodic means not eventually periodic, would force
transcendence.
\end{proof}

The loss at the first digit can be seen in the unrestricted
digit rule itself. If the even digits on a tail are arbitrary
in $\{2,3\}$ and the odd digits arbitrary in $\{1,2\}$, both
matrices in the proof of Theorem~\ref{thm:ordinary-integer-criterion}
give $\rho_j=0$ on that tail. Hence $B_j^*\bmod5$ in that rule
is zero, since it equals $\rho_{j+1}-\rho_j$. Such digit strings
need not be periodic. This is an observation about the information
retained by the first residue, and makes no assumption that these
arbitrary strings occur as the root.

Using the first $130$ digits from Corollary~\ref{cor:root130}
gives the $120$ observations at $7\le j\le126$ via
\eqref{eq:scalar-rule}. The zero positions are
$15,25,41,52,61,73,124$. There are $25,109,118,117,116$
distinct blocks of lengths one through five, respectively,
within this finite string. Feeding it back into the decoder
recovers the digits at positions $10$ through $128$. The
calculation transports known digits and does not decide whether
the infinite sequence is eventually periodic or eventually zero.

\subsection{Finite runs and the onset of integer tails}
\label{sec:zero-runs}
A finite run of successes in the congruence modulo $25$ can be
converted into an interval of specified digits, including the
positions at its two ends. The unit factors in
\eqref{eq:scalar-rule} are irrelevant to this particular question.

\begin{corollary}[Zero runs]\label{cor:scalar-runs}
Let $j\ge7$ and $r\ge4$. If $\beta_j,\ldots,\beta_{j+r-1}$
are all zero, then for some $a\in\{0,2,4\}$
\[
 \delta_{j+1}=\cdots=\delta_{j+r+1}=a,\qquad
 x\equiv m_{j+1}-\frac{a5^{j+1}}4\pmod{5^{j+r+2}},
\]
where $m_{j+1}$ is the least residue of $x$ modulo $5^{j+1}$.
If all the observations from $j$ onward vanish, this last
congruence is an equality in $\mathbb Z_5$. The value $a=0$
then gives a positive integer, $a=4$ a negative integer and
$a=2$ a strict half-integer.

Suppose there is a fixed real $\varepsilon>0$ such that for
unbounded starting positions $j$ the observations vanish for at
least $\varepsilon j$ consecutive positions beginning at $j$.
Then $2x\in\mathbb Z$ or $x$ is transcendental. In particular,
if $x$ is algebraic and $2x\notin\mathbb Z$, the length of a
zero run starting at $j$ is $o(j)$.
\end{corollary}
\begin{proof}
Take $\epsilon=j\bmod2$. Start with the five-digit words of value
$w$ (least significant digit first) such that $e_\epsilon(w)=0$.
For a word that has passed $s$ tests, append $b=0,\ldots,4$
and retain it exactly when $e_{(\epsilon+s)\bmod2}$ vanishes at the
value of the last five digits. By \eqref{eq:scalar-rule} this
enumerates exactly the words passing $s+1$ tests. For either
initial parity the counts after one through four tests are
$130,45,18,14$. Here is the complete last list in compressed
form. The first four digits represent $w_j$. Digits three
through seven, now counted starting at one in the word, are
all $a$. The last column gives the two possible eighth digits.
\[
\begin{array}{c|c|c|c}
 \epsilon&w_j&a&\delta_{j+6}\\\hline
 0&0,3&0&0,3\\
 0&310,312&2&0,2\\
 0&608,609,624&4&2,4\\
 1&0,15,16&0&0,2\\
 1&312,314&2&2,4\\
 1&621,624&4&1,4
\end{array}
\]
This gives the interval from $j+1$ to $j+5$ for $r=4$.
For larger $r$ apply the same table with starting positions
$j$ through $j+r-4$. The intervals overlap and end at
$j+r+1$, proving the digit assertion. Summing their common
digit gives
\[
 m_{j+1}+a\sum_{i=j+1}^{j+r+1}5^i
 =m_{j+1}-a5^{j+1}/4+a5^{j+r+2}/4.
\]
The last term vanishes at the stated precision. If the run
continues indefinitely the equality follows by taking the
$5$-adic limit. Since $1\le m_{j+1}<5^{j+1}$, the two signs
follow and the middle case has odd numerator over two.

If the digits are eventually periodic, arbitrarily long constant
blocks on the periodic tail force the whole tail to be constant,
with one of the three stated values. Otherwise let $U$ consist
of digits $1$ through $j$, and let $V$ be a string of
$\lfloor(r+1)/2\rfloor$ copies of $a$. Then $UVV$ is a prefix
of the digits starting at position one. Along the prescribed
sequence $|V|$ tends to infinity, and $|U|/|V|\le2/\varepsilon$.
After passing to a subsequence the lengths $|V|$ increase
strictly. These are precisely the repeated-prefix hypotheses
of the $5$-adic transcendence criterion of Adamczewski and
Bugeaud \cite[Theorem~6]{AdamczewskiBugeaud2007} with repetition
exponent two. Hence $x$ is transcendental in this case.
\end{proof}

The available observations have only isolated zeros. Thus the
long-run alternative, just as the eventual criterion, remains
undecided for the limiting root.

\subsection{The next lift and the change of the sharp constant}
\label{sec:refine}
We use $P(x,y)$ and $w(x,y)$ as in Section~\ref{sec:affine130}.
In this subsection write $F[j]$ for the coefficient of $10^{40j}$
in the expansion of a nonnegative integer $F$ in base $10^{40}$.
In a displayed list all higher components are zero. Put $Q'=5^{168}$
and define $M_{168}$ by
\begin{align*}
M_{168}[2]&=2868647673806619785510852287879626069,\\
M_{168}[1]&=1604443297813390782525148981110707811631,\\
M_{168}[0]&=7759994291374492082130936502630865431046.
\end{align*}
Define the positive integers $Y$ and $R$ by
\begin{align*}
Y[2]&=2160750876145616007337,\\
Y[1]&=6046369287215495872115191722495464232053,\\
Y[0]&=3225949835847493143623202477958479868767.
\end{align*}
\begin{align*}
R[2]&=996459780357964,\\
R[1]&=9981351299576491299246516913528648608709,\\
R[0]&=1826325819449956401315532018621919436692.
\end{align*}
Put $C_{168}=5^{162}/(33946532\,Y)$,
$P_{168}=21725305812330054477\,R$ and
\[
 H_{168}=42090438097260969820581052917050201166033175031928924338164 .
\]

\begin{theorem}[Precision 168]\label{thm:refine}
The limiting root satisfies $\alpha_\infty\equiv M_{168}\bmod Q'$.
An ordinary integer equal to it must be at least $M_{168}$ or at
most $M_{168}-Q'$. A reduced fraction $x/y$ equal to it, $y>0$,
must satisfy $\max(|x|,y)\ge H_{168}$. This is best possible for
the stated residue. For all integer pairs $x,y$ with $y>0$,
\begin{align*}
 5^{\min(168,w(x,y))}&\le C_{168}P(x,y),&
 23319&<C_{168}<23321,\\
 \min_{w(x,y)\ge168}P(x,y)&=P_{168},&
 5^{163}&<P_{168}<5^{164}.
\end{align*}
The first constant is attained. In particular $P(x,y)<P_{168}$
forces $5^{w(x,y)}\le C_{168}P(x,y)$, and the least integer
$c\ge0$ such that $P(x,y)<5^{168-c}$ implies
$5^{w(x,y)}\le5^cP(x,y)$ is seven.
\end{theorem}
\begin{proof}
\emph{Inputs and precision.}
Use Corollary~\ref{cor:triplelift} with
\[
 d=5^{56},\quad q=d^2,\quad
 a=M_{130}\bmod d=433994517972346716877845644171392774796 .
\]
In particular $a$ is positive, is a unit at five, and agrees with
$\alpha_\infty$ modulo $d$ by Corollary~\ref{cor:root130}.
Set $m_i=a+id$ for $0\le i\le2$. Use the product coefficients
$A_i$ and $W$ from Section~\ref{sec:root130} for each pair
$(r,k)=(1,13),(3,12)$. The common value of $J=r+2k$ is $27$.
The numerator at this precision is
\begin{align*}
 \mathcal N'_{r,k}(m)
 &=5^{78}W\big(u(5m)-u(m)\big)\\
 &\quad-\sum_{j=0}^k A_j5^{6(k-j)}
          \big(u(5^{r+2j}m)-u(5^{r+2j-1}m)\big).
\end{align*}
The two powers in the coefficients come from $3J-3=78$ and
$3J-3(r+2j)=6(k-j)$. Therefore the quotient by $5^{81}W$
is $\mathcal H_1(m)-\sum_j(A_j/W)\mathcal H_{r+2j}(m)$.
The numerator is divisible by $5^{81}$ and $W\equiv1\bmod5$.
The exponents in \eqref{eq:alpha-extrap} are
$14+169=183$ and $39+144=183$, respectively. Working modulo
$5^{250}$ thus gives the difference
$\mathcal H_1(m)-\mathcal H_\infty(m)$ to precision
$\min(183,250-81)=169$ for every unit input used here.

\emph{Grid and arithmetic.}
The formulas of Section~\ref{sec:root130} apply with
$D=\lfloor(5\cdot250-1)/4\rfloor=312$, $K=313$ and
$H=5D+9=1569$. Start with the grid $-1$, add the coefficients
of $\mathcal N'$ in descending order of the height, and finish
the descent by the digits of $m$ with zero additive term.
For $u(m_i)$ alone start with the grid one at $m_i$.
There are now $25$ limbs of radix $\beta=5^{10}$, so the
discarded powers are multiples of $5^{250}$. Each convolution
coefficient has at most $25K$ products including the sum over
the interpolation nodes. A carry of at most $25K(\beta-1)$ gives
\[
 25K(\beta-1)^2+25K(\beta-1)=746250076171875000<2^{60},
\]
and division by $\beta$ preserves that carry bound. The largest
array has $25H^2=61544025<2^{31}$ words. The three recurrence
checks of Section~\ref{sec:root130} agree at all $250$ digits.

\emph{Three residues and a separate evaluation.}
Let $V_i$ be the least divided residue for $(1,13)$ modulo
$5^{169}$ and $U_i=u(m_i)\bmod q$. The grid gives
\begin{align*}
V_0[2]&=103615138310668152593606824350318639242,\\
V_0[1]&=2826107271392756362598356442738407653708,\\
V_0[0]&=6432523437906638719141483306884765625000.
\end{align*}
\begin{align*}
U_0[1]&=93468300665025811905144285737551021451,\\
U_0[0]&=1069030309149705112283926097776033821216.
\end{align*}
\begin{align*}
V_1[2]&=10764315410939751856231512781826959225,\\
V_1[1]&=1018840267403752298575564571668378820247,\\
V_1[0]&=5136053237747546518221497535705566406250.
\end{align*}
\begin{align*}
U_1[1]&=178120050344009289250301072714497084244,\\
U_1[0]&=8361552141421933448659654677927643319678.
\end{align*}
\begin{align*}
V_2[2]&=105053568757649578340229162833455732779,\\
V_2[1]&=7829336353092240577323947626752921125407,\\
V_2[0]&=8691517577226477442309260368347167968750.
\end{align*}
\begin{align*}
U_2[1]&=24081599566989329111455467330276802974,\\
U_2[0]&=7044789477529341762618917142728973363122.
\end{align*}
Here $5d\mid V_i$, $5\nmid U_i$, and $5^{169}/(5d)=q$.
Thus $R_i=(V_i/(5d))U_i^{-1}\bmod q$ gives $Y_\infty(m_i)/d$
in the notation of Corollary~\ref{cor:triplelift}.
Form $A=R_0$, $B=(4R_1-3R_0-R_2)/2$ and
$C=(R_2-2R_1+R_0)/2$ modulo $q$.
\begin{align*}
A[1]&=89292129082478000707057238031701746762,\\
A[0]&=1283226074210489396622879798949000238841.
\end{align*}
\begin{align*}
B[1]&=60028795617857646485584062726837816782,\\
B[0]&=6481475292547055238169313635316297035272.
\end{align*}
\begin{align*}
C[1]&=28380810003356826035995465926432017577,\\
C[0]&=2466914310143693001009523868560791015625.
\end{align*}
The unit $B$ reduces to two modulo five, and
$C=d\cdot 204505288568945035306586815262404191913$.
Hence $C^2\equiv0\bmod q$. First form $t_0=-A/B$ and then
$t=t_0-Ct_0^2/B$ modulo $q$. Their representatives are
\begin{align*}
t_0[1]&=121839230102836977814159120151631241244,\\
t_0[0]&=8219066721199994653168954570088344648922.
\end{align*}
\begin{align*}
t[1]&=20670784951700372839539442835519054904,\\
t[0]&=3531251630034746348563470561299282148922.
\end{align*}
Indeed $A+Bt=-Ct_0^2$ and $Ct^2=Ct_0^2$ in the ring.
Consequently $a+dt=M_{168}$ gives the claimed lift, which
reduces to $M_{130}$ modulo $5^{130}$. Direct evaluation at
this output gives $\mathcal N'_{3,12}(M_{168})\equiv0\bmod5^{250}$.
After division the precision is $169$, as required for the
independent height pattern. Both evaluations use the same
implementation of the grid. The two integer inequalities follow
from $0<M_{168}<Q'$.

\emph{Optimal maximum height.}
Set $A'=H_{168}$ and use the three positive integers
\begin{align*}
 B'&=26507198172045449548826682952064552827555863779479852934991,\\
 C'&=43570353924278520925379727346153853558599684340023302168535,\\
 D'&=36061318741511502520165404170533302226297066462751860687210.
\end{align*}
Direct multiplication and reduction give
\begin{align*}
 A'D'+B'C'&=Q',&
 A'+B'M_{168}&\equiv C'-D'M_{168}\equiv0\pmod{Q'},\\
 Q'&\le A'(C'+D')<2Q',&
 Q'&\le A'(A'+B')<2Q'.
\end{align*}
The kernel of $(x,y)\mapsto x-yM_{168}\bmod Q'$ has index
$Q'$ by surjectivity. Thus $(A',-B'),(C',D')$ are a basis
of it by the determinant identity. Any reduced rational equality
has $5\nmid y$ by integrality at five and belongs to this kernel.
If $\max(|x|,y)\le A'$, the two basis coordinates are
$(D'x-C'y)/Q'$ and $(B'x+A'y)/Q'$, each of absolute value
less than two. The second basis vector alone has $5\mid D'$.
For two nonzero coordinates of the same sign the first component
has magnitude $A'+C'>A'$. For opposite signs the second component
has magnitude $B'+D'>A'$. This leaves $(-A',B')$ for positive
denominator. Here $\gcd(A',B')=1$ and $5\nmid B'$. This proves
both the bound and its optimality.

\emph{Product height.}
The Euclidean identities \eqref{eq:affine-min} and
\eqref{eq:affine-quotient} require only the residue modulo
$5^k$. Apply them now to $M_{168}$, using the same initial
conditions and stopping before the first zero remainder.
The first $130$ rows by precision are unchanged. For the new
precisions the numbers of divisions and largest quotients are
\[
\begin{array}{c|rrrr}
 k&131\text{--}140&141\text{--}150&151\text{--}160&161\text{--}168\\\hline
 \text{divisions}&1880&1958&2182&1721\\
 \max s_{i+1}&551&748&1712&23319
\end{array}
\]
Among $19478$ divisions the largest quotient occurs just once.
At $k=162$, $i=194$ the remainder is $33946532$, the denominator
is $Y$ and the next remainder is $29822223$. All other quotients
are at most $9971$. Thus the largest ratio is $C_{168}$ by
\eqref{eq:affine-quotient}. Direct reduction gives
$v_5(YM_{168}-33946532)=162$, so this pair realizes equality.
Its product is less than $5^{161}$ and $5^6<C_{168}<5^7$.
At $k=168$ the least product occurs at $i=34$ with remainder $R$,
denominator $21725305812330054477$ and next quotient $1234$.
Multiplying and comparing with consecutive powers gives
$5^{163}<P_{168}<5^{164}$. This removes the truncation at products
below $P_{168}$. It proves the implication for $c=7$, while the
pair at $k=162$ excludes every $c\le6$.
\end{proof}

Applying \eqref{eq:scalar-rule} to $M_{168}$ gives $158$
observations at $7\le j\le164$. The zero positions are unchanged
from the list following Corollary~\ref{cor:scalar-automatic}.
The numbers of distinct blocks of lengths one to five are now
$25,139,156,155,154$. The inverse procedure recovers digits
$10$ through $166$ from these observations. These checks use
the same root residue. They supply no information about the
entire infinite tail beyond the stated finite exclusions.

\begin{corollary}[Earliest possible onset]\label{cor:onset}
If $B_i^*\equiv0\bmod25$ for every $i\ge j$, then $j\ge168$.
If $x=\alpha_\infty$ is a negative integer, the same premise
forces $j\ge169$. In particular \eqref{eq:zero-test-125}
cannot hold on a tail starting before $168$.

More generally, suppose the base-five digits have period $L$
from position $u$ onward, with the first digit at position zero.
Then $u+L\ge162$. If the observations have period $T$ starting
at $7+v$ with $v\ge0$, then $v+T\ge157$.
\end{corollary}
\begin{proof}
By Corollary~\ref{cor:scalar-runs} a zero tail beginning at
$j\ge7$ forces the digits from $j+1$ onward to equal one digit
$a\in\{0,2,4\}$. An earlier tail would also start at seven.
The last three known digits, in increasing order of position,
are $3,2,0$, so $j\ge166$. To apply the four-test table of
that corollary form
\[
              w_j=\delta_{j-1}+5\delta_j+150a .
\]
At $j=166$ only $a=0$ is possible since $\delta_{167}=0$.
Here $w_j=13$ is absent from the even list.
At $j=167$ the three values are $2,302,602$, all absent from
their respective odd lists. At $j=168$ the first digit is zero,
so $5\mid w_j$. The even list for $a=4$ contains no multiple
of five. For $a=0,2$ the only possibilities are $w_j=0,310$,
respectively, giving $\delta_{168}=a$.
For $j=169$ and $a=4$ the two possible initial pairs are
$(\delta_{168},\delta_{169})=(1,4),(4,4)$.
These possibilities have zero output for all subsequent
windows in the finite rule. The first window passes the table
and the following windows are constant. This shows the limits of
the onset test based on the prefix alone. It gives no assertion
that any of these continuations occurs for the root.

For a word of length $n$ with period $l$ after a prefix of
length $t$, if $t+l<n$ its suffix of length $n-t-l$ occurs also
at position $t$ when positions start at zero. The last seven
digits of $M_{168}$ are $0,2,0,2,3,2,0$.
To check earlier occurrences compare
$\lfloor M_{168}/5^b\rfloor\bmod5^7$ with
$\lfloor M_{168}/5^{161}\rfloor$ for $0\le b<161$.
The count is zero. The last six digits do occur earlier, at
position $82$. For the $158$ observations the final pair
$(22,18)$ has no earlier occurrence, by the same scan on pairs
from \eqref{eq:scalar-rule}, while $18$ occurs at indices
$12,39,81,98$ before $164$. The two suffix lengths are thus at
most six and one, giving $168-6=162$ and $158-1=157$.
\end{proof}

\section{Reflection and a higher-order test along the finite roots}
\label{sec:signed-centres}
There is a distinction between regularity on a disc and
regularity along the sequence of roots. The former stops at
order two by Theorem~\ref{thm:root-regularity-boundary}.
For the latter we can detect ordinary integrality by the existence
of a third coefficient and deduce two further coefficients.
We first construct an exact reflection, so that the calculation
covers negative integers as well as positive ones.

Take a prime $p\ge5$, write $v=v_p$,
$\chi_p=(-3/p)$ for the Legendre symbol, and retain $V(n)$
from Lemma~\textup{I.15.7}, $\mathcal B(n)=\Lambda(n)^{-1}V(n)$
for $n>0$ and $P,D$ from Proposition~\textup{I.15.13}.
Put $\mathfrak a=-27$, $w=(-1,4/3,0,-2/3)$ and, for $m\ge1$,
\[
 U_{p,b}^-(m)=\chi_p^b\mathfrak a^{\,m-p^b m}u(p^b m-1)
 \quad(b\ge0),\qquad
 H_{p,b}^-(m)=\frac{U_{p,b}^-(m)-U_{p,b-1}^-(m)}{p^{3b}}
 \quad(b\ge1).
\]

\begin{theorem}[The reflected coefficient]\label{lem:signed-centres}
For every $m\ge1$ we have
\begin{equation}\label{eq:preceding-zeta}
 u(m-1)=w\mathcal B(m),\qquad wD=\chi_p w .
\end{equation}
In particular, writing $b=\tfrac32(1-\chi_p)$, we have
\[
 D=\begin{pmatrix} I_3&0\\(-b,4b/3,0)&\chi_p\end{pmatrix}
               \quad\text{over }\mathbb Z_p.
\]
Put $t=v_p(m)$. For $1\le r<s$ we have
\begin{align}
 H_{p,r}^-(m)&\in p^{3t}\mathbb Z_p,\qquad
 H_{p,r}^-(m)-H_{p,s}^-(m)\in p^{r+4t}\mathbb Z_p,
                  \label{eq:reflected-comparison}\\
 u(pm-1)&\equiv\chi_p \mathfrak a^{(p-1)m}
   \left(1+\tfrac49p^3 B_{p-3}m^3\right)u(m-1)
                         \pmod{p^4}.\label{eq:reflected-Liu}
\end{align}
The comparison includes $s=\infty$ by passage to the limit.
\end{theorem}

\begin{proof}
Use $h=k+\ell$ in the weight of Lemma~\textup{I.15.6}.
Replacing the summation variable $k$ at index $m-1$ by $k-1$
at index $m$ gives the ratio
\[
 \frac{T(m-1,k-1,\ell)}{T(m,k,\ell)}
     =\frac{k(m-\ell)(k-\ell)}{m^2 h}.
\]
The extra boundary at $k=\ell$ has zero numerator, and $h\ge m>0$.
We detail the two summations by parts. Put
\begin{align*}
 U_1&=k(k-\ell)(h-m),& W_1&=(m-k)^2(h+1),\\
 U_2&=\ell^2(h-m),& W_2&=(m-\ell)(k-\ell)(h+1).
\end{align*}
For $i=1,2$ let $f^{[i]}$ denote $f$ with the $i$th summation
variable increased by one. Cancelling factorials gives
$U_i^{[i]}T^{[i]}=W_iT$ for every interior edge. The incoming
weights vanish on $h=m$ and on $k=\ell$ or $\ell=0$ for directions
one and two respectively. The outgoing weights vanish at $k=m$
and $k=\ell$ respectively. Thus
$\mathcal M(U_if-W_if^{[i]})(m)=0$ by shifting the first sum.
Since $m-\ell=m+k-h$, applying direction one to $(m+k)/h$
and using $(h-m)/h=1-m/h$ gives
\[
 \mathcal M\!\left(\frac{mk(k-\ell)(m+k)}h\right)(m)
 =\mathcal M\big(k(k-\ell)(m+k)-(m-k)^2(m+k+1)\big)(m).
\]
Here the moment notation also denotes the weighted sum for a
test with nonzero denominators on the support. Subtract the moment
of $mk(k-\ell)$ to obtain
\[
 m^3 u(m-1)=\mathcal M\big(k^2(k-\ell)-(m-k)^2(m+k+1)\big)(m).
\]
For $f=k/h$, take twice the second identity minus the first.
Since $2\ell^2-k(k-\ell)=(2\ell-k)h$, the resulting zero test is
\begin{align*}
 \mathfrak Q k
 &= (2\ell-k)(h-m)k+(m-k)^2(k+1)-2(m-\ell)(k-\ell)k\\
 &= (m^2-3mk+3k\ell)k+(m-k)^2 ,
\end{align*}
as in Lemma~\textup{I.15.7}. Therefore under the moment
$-3k^2\ell=m^2k-3mk^2+(m-k)^2$. Inserting this in the preceding
test gives
\[
 k^3+\tfrac13m^2k-mk^2-(m-k)^2(m+k+\tfrac23)
 =-m^3+\tfrac43m^2k-\tfrac23(m-k)^2 .
\]
Taking the moment and dividing by $m^3$ proves the first identity in \eqref{eq:preceding-zeta}.

For $m\ge1$ let
\[
 \mathcal W^{\circ}_\epsilon(m)=\lim_{s\to\infty,\ s\equiv\epsilon\bmod2}u(p^s m-1)
             =wD^\epsilon P(m)\mathcal B(m)
 \qquad(\epsilon=0,1).
\]
Here we used the first identity of \eqref{eq:preceding-zeta}
and $D^2=I$ from Lemma~\textup{I.15.12} in Proposition~\textup{I.15.13}. Write $\mathcal W^{\circ}_\epsilon=\mathcal W^{\circ}_\epsilon(1)$.
Lemma~\textup{I.15.11} gives $wD\equiv\chi_p w\bmod p$
by matrix multiplication. As $w\mathcal B(1)=1$ and
$P(1)\equiv I\bmod p$, both $\mathcal W^{\circ}_\epsilon$ are units and
$\mathcal W^{\circ}_1/\mathcal W^{\circ}_0\equiv\chi_p\bmod p$.

For fixed $j\ge0$ let $r_{s,j}=u(p^s-j)/u(p^s-1)$ for
$p^s\ge j$. For $j\ge1$ we claim
\[
              \lim_{s\to\infty}r_{s,j}=\mathfrak a^{1-j}u(j-1).
\]
In fact $r_{s,1}=1$ and $r_{s,0}$ is integral. Write
$F(t)=(2t+1)(9t^2+9t+3)$, so $F(-j)=-F(j-1)$.
The recurrence \textup{(I.34)} gives
\[
 27(p^s-j)^3r_{s,j+1}
 =(p^s-j+1)^3r_{s,j-1}-F(p^s-j)r_{s,j}.
\]
At $j=1$ the term containing $r_{s,0}$ tends to zero. At fixed
$j\ge1$ the coefficient on the left tends to $\mathfrak a j^3\ne0$.
Thus the limits exist by induction. Substituting the proposed
values on the right gives
$\mathfrak a^{1-j}(27(j-1)^3u(j-2)+F(j-1)u(j-1))$
with the first summand omitted at one. This equals
$\mathfrak a^{1-j}j^3u(j)$ as required.

Fix $a\ge0$ and use the original supercongruence at
$n=p^a(p^s-m)$, with $s$ even, $p^s>m$ and $s>t$.
We have $u(pn)-u(n)\in p^{3(a+t+1)}\mathbb Z_p$ by
Theorem~\textup{I.15.19} and the integrality of the defects.
Letting $s\to\infty$ and using the limit just proved at
$j=p^a m,p^{a+1}m$ gives, for $\epsilon=a\bmod2$,
\[
 \mathcal W^{\circ}_{1-\epsilon}\mathfrak a^{-(p-1)p^a m}u(p^{a+1}m-1)
       \equiv \mathcal W^{\circ}_\epsilon u(p^a m-1)\pmod{p^{3(a+t+1)}}.
\]
The power of $\mathfrak a$ tends to one as $a\to\infty$ by
$\mathfrak a^{p-1}\in1+p\mathbb Z_p$. Taking $a$ even gives
$\mathcal W^{\circ}_1\mathcal W^{\circ}_1(m)=\mathcal W^{\circ}_0\mathcal W^{\circ}_0(m)$. At $m=1$ this gives
$\big(\mathcal W^{\circ}_1\big)^2=\big(\mathcal W^{\circ}_0\big)^2$, and reduction modulo $p$ fixes the sign as
$\mathcal W^{\circ}_1=\chi_p \mathcal W^{\circ}_0$. Hence $\mathcal W^{\circ}_1(m)=\chi_p \mathcal W^{\circ}_0(m)$ for all $m$.
The fourth column of $D-\chi_p I$ is zero by the projector
calculation in Section~\textup{I.15.9}. The first three
coordinates of $P(m)\mathcal B(m)$ at $m=1,2,3$ have determinant
$-36\bmod p$ by Lemma~\textup{I.15.11}. Consequently
$w(D-\chi_p I)=0$. Since the first three rows of $D$ are the
corresponding identity rows this gives the asserted fourth row.

For each fixed $a\ge0$ the same even limit now reads
\[
 \lim_{s\to\infty,\ 2\mid s}u\big(p^a(p^s-m)\big)
      =\mathcal W^{\circ}_0\mathfrak a^{1-m} U_{p,a}^-(m).
\]
The prefactor is a unit independent of $a$. Take successive
differences and divide by $p^{3a}$ for $a\ge1$. Applying
Theorem~\textup{I.15.19} before passage to the limit proves
\eqref{eq:reflected-comparison}. Apply \textup{(I.35)} at
$p^s-m$ instead. Its cube tends to $-m^3$, proving the sign and
the formula in \eqref{eq:reflected-Liu}.
\end{proof}

We return to $p=5$, $v=v_5$ and
$V_b(t)=\prod_{a=0}^{b-1}g_a(t)$ from
Section~\ref{sec:normalized-scalar-five}. Thus $V_b$ is a scalar
function on $\mathbb Z_5$ whereas $V$ is a column at integer
arguments. Taking ratios in the last limit gives
\begin{equation}\label{eq:minus-product}
 V_b(-m)=(-1)^b\mathfrak a^{\,m-5^bm}
                  \frac{u(5^b m-1)}{u(m-1)}
\end{equation}
by continuity and the unit property of every $u(m-1)$.
Thus a negative integer $-m\equiv1\bmod5$ equals
$\alpha_\infty$ exactly when
$H_{5,1}^-(m)=H_{5,\infty}^-(m)$.
Indeed their difference equals $5u(m-1)Y_\infty(-m)$.

\begin{lemma}[Varying the height and the input]\label{lem:height-series}
Let $M\equiv1\bmod5$ be an ordinary integer, let $L$ be the
base-five length of $|M|$, and put $A=L+1$. Fix a parity
$\epsilon$. For $j\ge A$, $j\equiv\epsilon\bmod2$, $q=5^j$
and $z\in\mathbb Z_5^\times$ one has
\begin{equation}\label{eq:height-series}
 Y_{j+1}(M+qz)=\sum_{i\ge0}q^i b_i(z),\qquad
           5^{4+iA}b_i\ \text{integral and }1\text{-Lipschitz}.
\end{equation}
The functions $b_i$ depend on the centre and parity only.
\end{lemma}
\begin{proof}
Use $X$ from Theorem~\textup{I.15.16} and
$B(y)=\Lambda(y)^{-1}X(y)$ for $y\in\mathbb Z_5^\times$.
This is an integral $1$-Lipschitz column. Both
$e_0^{\mathsf t} B(y)$ and $wB(y)$ are units, by
\eqref{eq:preceding-zeta} on positive units and continuity.
Let $\sigma$ be the sign of $M$ and put
$\ell_+=e_0^{\mathsf t}$, $\ell_-=w$.
Define the restricted functions in $T,y$
\[
 a_{\epsilon,+}=1,\qquad
 a_{\epsilon,-}(T,y)=(-1)^\epsilon
      \exp\big(y(1-T)\log(\mathfrak a^4)/4\big).
\]
The exponential converges in coefficient norm since
$v(\log(\mathfrak a^4))\ge1$ and $v(n!)\le n/4$.
For every $j\ge0$ of parity $\epsilon$ formula
\eqref{eq:minus-product} and Proposition~\textup{I.15.13}
give $V_j(\sigma y)=R_{\epsilon,\sigma}(5^j,y)$, where
\[
 R_{\epsilon,\sigma}(T,y)=
 a_{\epsilon,\sigma}(T,y)
 \frac{\ell_\sigma P(Ty)^{-1}D^\epsilon P(y) B(y)}
      {\ell_\sigma B(y)} .
\]
For positive $y$ the exponential factor has the required power
because $4\mid1-5^j$. The formula extends by continuity.
Write
\[
 \Delta_{\epsilon,\sigma}(T,y)=
 R_{1-\epsilon,\sigma}(5T,y)-R_{\epsilon,\sigma}(T,y).
\]
At fixed $y$ this series is divisible by $T^3$, since its value
at $5^j$ is divisible by $5^{3j+3}$ for all such $j$.
Indeed a least nonzero coefficient of index $d<3$ would give
valuation $dj+O(1)$ for large $j$. Denote the quotient by $J$,
with the parity and sign understood. Its formula can be used
with varying $y$ by dropping the first three coefficients and
lowering the other degrees by three. More precisely the numerator
row before multiplication by $B(y)/(\ell_\sigma B(y))$ is
restricted integral in $T,y$. Dropping and shifting its coefficients
preserves this property. Thus
\[
 625Y_{j+1}(\sigma y)
      =\Delta_{0,\sigma}(1,y)-J(5^j,y)
\]
whenever $\sigma y\equiv1\bmod5$.

We now take $y=|M|+q\sigma z$, using $T=q$.
Write $|M|=\sum_{i=0}^{L-1}a_i5^i$ and
$n_i=\lfloor |M|/5^i\rfloor$. Set $t=T/5^L$,
$Z=\sigma z$ and let $\eta$ be the parity of $j-L$.
Consider the column
\begin{align*}
 C(T,z)&=\left(\prod_{i=0}^{L-1}
 M_{a_i}(n_{i+1}+5^{L-i-1}t Z)\right)
 \Lambda(tZ)P(tZ)^{-1}D^\eta P(Z)B(Z),
\end{align*}
with factors in increasing order from the left.
At $T=q$, $X(y)=C(q,z)/(e_0^{\mathsf t}C(q,z))$ by first
using Proposition~\textup{I.15.13} for the upper digits
and then Lemma~\textup{I.15.8} for the $L$ lower digits.
This follows first for positive integer $Z$ by dividing the
moment column by $u(Z)$, then for all unit $Z$ by continuity.

Use $S=T/5^A$ as variable, so $t=5S$. The entries of $C$ are
restricted series in $S$ with integral $1$-Lipschitz coefficients
in $z$. Sums and products preserve this property by the
ultrametric inequality. Substitution in a restricted integral
series is valid since all substituted series have coefficient
norm at most one. Modulo five, $C$ reduces coefficientwise to
$V(|M|)$ by $P\equiv I$ and the first row of $D$.
Its first entry is therefore invertible in the same ring by
geometric expansion. The resulting series
\[
 B(y)=\Lambda(y)^{-1} C(T,z)/(e_0^{\mathsf t} C(T,z))
 \qquad (T=q)
\]
reduces to $B(|M|)$ modulo five, so its pairing with
$\ell_\sigma$ is invertible as well. Substitution into the formula
for $625Y_{j+1}$ proves \eqref{eq:height-series} on returning
from $S$ to $T$.
\end{proof}

\begin{theorem}[Expansion at an ordinary root]\label{thm:height-six}
For each ordinary integer $M\equiv1\bmod5$ put
\[
 A=1+\text{the base-five length of }|M|,\qquad
 c_i=4+iA,\qquad C=3(c_6+1).
\]
Suppose $\alpha_\infty=M$. For each parity $\epsilon$ there
are constants $\nu,\omega,\psi\in\mathbb Q_5$, depending on this
parity and $M$, such that $v(\nu)\ge0$, $v(\omega)\ge-c_4$,
$v(\psi)\ge-c_5$ and, for $j\ge C$ of that parity, $q=5^j$,
\begin{equation}\label{eq:height-six}
 v\big(\alpha_{j+1}-M-\lambda_\epsilon q-\mu_\epsilon q^2
                       -\nu q^3-\omega q^4-\psi q^5\big)
          \ge6j-C.
\end{equation}
The first two coefficients are those of
Theorem~\ref{thm:sharp-root-five}.
\end{theorem}
\begin{proof}
Throughout the proof $j$ has the chosen parity.
Set $F_q(z)=Y_{j+1}(M+qz)$ for unit $z$, and let $b_i$ be the
coefficients in \eqref{eq:height-series}. Let
$z_j=(\alpha_{j+1}-M)/q$ and write $\lambda=\lambda_\epsilon$,
$\mu=\mu_\epsilon$. Thus $F_q(z_j)=0$ and
$z_j\equiv\lambda+\mu q\bmod q^2$.
Write $d=Y_\infty'(M)\equiv2\bmod5$.
We have $Y_{j+1}=Y_\infty-q Z_j$, with $Z_j\in\mathcal J$.
Subtract the values at $M+qz$ and $M+qz_j$. The quadratic
expansion of $Y_\infty$ and the Lipschitz bound for $Z_j$ give
\[
                 F_q(z)\equiv qd(z-\lambda)\pmod{q^2}.
\]
Taking limits first of $F_q$ and then of $F_q/q$ proves
$b_0=0$ and $b_1(z)=d(z-\lambda)$.

\emph{The coefficients at degrees two and three.}
The function $(F_q-qb_1)/q^2$ is integral. Modulo $q$ it
agrees with a polynomial of degree at most two in $z$, by
\eqref{eq:jet-class-five} for $Y_{j+1}$ at $M$.
The polynomial has integral coefficients, as seen by evaluation
at $1,2,3$ and inversion of the Vandermonde matrix of determinant
two. Those three values converge modulo arbitrarily high powers
of five to the values of $b_2$. Thus $b_2$ is a polynomial of
degree at most two with integral coefficients on the unit set.
By \eqref{eq:height-series} we have
\[
 D_q(z):=\frac{F_q(z)-qb_1(z)-q^2b_2(z)}{q^3}
       = b_3(z)+q b_4(z)+q^2 b_5(z)+\cdots .
\]
At a unit $z$ and increments $h$ of valuation $l\ge1$,
$D_q(z+h)-D_q(z)$ has a linear and a quadratic term with
remainder of valuation at least $3l$. Indeed the increment
for $Y_{j+1}$ is $qh$, the two subtracted polynomials are
quadratic or lower, and division costs $3j$.
This assertion passes to $b_3$ as $j$ tends to infinity.
For detail, for $j\ge A+1$ the Lipschitz estimate on the
coefficients gives
\[
 v(D_q(z+h)-D_q(z))\ge l-c_3.
\]
Evaluate the expansion at $h=5,10$ and invert the matrix
of $1,1$ and $2,4$, dividing the two answers by $5,25$.
The first and second coefficients have valuations at least
$-c_3$ and $-c_3-1$, respectively. They belong to compact
sets, so a convergent subsequence gives the asserted expansion
for all $h$ at the fixed $z$. In particular at $z=\lambda$ write
\[
 b_3(\lambda+h)=b_3(\lambda)+d_3 h+e_3 h^2+
                  \text{a term in }5^{3l}\mathbb Z_5 .
\]

\emph{A linear approximation to the fourth coefficient.}
The quotient $(D_q-b_3)/q$ has quadratic approximation error of
valuation at least $3l-j$. Its difference from $b_4$ changes
under the increment $h$ by an element of $5^{j+l-c_5}\mathbb Z_5$.
This follows from the terms $q^{i-4}b_i$, $i\ge5$, since
$(i-4)j-c_i\ge j-c_5$ for $j\ge A$.
For each $l\ge A+1$ choose $j=l$ or $l+1$ of the prescribed
parity. We obtain coefficients $a_l,\zeta_l$ such that
\[
 b_4(\lambda+h)-b_4(\lambda)
   \equiv a_l h+\zeta_l h^2\pmod{5^{2l-c_5}}\qquad(v(h)\ge l).
\]
Taking $h=5^l,2\cdot5^l$ and using the Lipschitz bound for $b_4$
gives $v(a_l)\ge-c_5$ and $v(\zeta_l)\ge-l-c_5$.
Subtract the two fits for $l,l+1$ at
$h=5^{l+1},2\cdot5^{l+1}$. The same matrix inversion yields
\[
 v(a_{l+1}-a_l)\ge l-1-c_5,\qquad
 v(\zeta_{l+1}-\zeta_l)\ge-2-c_5.
\]
Thus $a_l$ tends to a limit $d_4$ with $v(d_4)\ge-c_5$,
and $v(\zeta_l)\ge-(A+1)-c_5$ uniformly by starting at $l=A+1$.
Consequently
\[
 b_4(\lambda+h)\equiv b_4(\lambda)+d_4h
               \pmod{5^{2l-c_6-1}}\qquad(v(h)\ge l\ge A+1).
\]

\emph{Solving for the coefficients.}
Write $b_2(\lambda+h)=a+b h+c h^2$. Divide the equation
$F_q(z_j)=0$ by $q^2$ and pass to the limit. This gives
$d\mu+a=0$. Set
\begin{align*}
 d\nu&=-b\mu-b_3(\lambda),\\
 d\omega&=-b\nu-c\mu^2-d_3\mu-b_4(\lambda),\\
 d\psi&=-b\omega-2c\mu\nu-d_3\nu-e_3\mu^2-d_4\mu-b_5(\lambda).
\end{align*}
The first relation gives $\nu\in\mathbb Z_5$. Indeed divide
$F_q(z_j)=0$ by $q^3$ after cancelling $q^2(d\mu+a)$.
As $j\to\infty$ the terms other than
$d(z_j-\lambda-\mu q)/q^2$ tend to $b\mu+b_3(\lambda)$.
This uses the Lipschitz bound at $b_3$ and the convergent tail
in \eqref{eq:height-series}. The displayed quotient is integral
by Theorem~\ref{thm:sharp-root-five}. The other two relations now
give $v(\omega)\ge-c_4$ and $v(\psi)\ge-c_5$.

Let $h=\mu q+\nu q^2+\omega q^3+\psi q^4$, so $v(h)\ge j$
when $j\ge C$. On substituting $z=\lambda+h$ in $F_q$ we may
discard all $q^i b_i$ with $i\ge6$ at precision $6j-c_6$.
The errors from $q^3 b_3$, $q^4 b_4$ and replacing $q^5 b_5$
by $q^5 b_5(\lambda)$ have valuations at least
$6j$, $6j-c_6-1$ and $6j-c_5$, respectively.
In the resulting polynomial the coefficients of degrees two
through five vanish by the four relations. Each higher coefficient
is a sum of products of at most three factors of valuation at
least $-c_6-1$, so $v(F_q(\lambda+h))\ge6j-C$.
The exact distance formula of Theorem~\textup{I.15.16}
extends by continuity to all arguments in the exceptional disc,
giving $v(Y_{j+1}(t))=v(t-\alpha_{j+1})$ there.
Apply it at $M+q(\lambda+h)$ to finish the proof.
\end{proof}

\begin{corollary}[A growing precision criterion]\label{cor:six-test}
Let $x=\alpha_\infty$, $q=5^j$ and $\epsilon=j\bmod2$.
The following are equivalent.
\begin{enumerate}
\item $x\in\mathbb Z$.
\item On each parity the sequence
$(\alpha_{j+1}-x-\lambda_\epsilon q-\mu_\epsilon q^2)/q^3$
converges in $\mathbb Z_5$.
\item $v(B_j^*)\to+\infty$.
\item $v(B_{j+4}^*-650B_{j+2}^*+15625B_j^*)\to+\infty$.
\end{enumerate}
In the integral case, with $C$ as in Theorem~\ref{thm:height-six},
for $j\ge C$ the last two valuations are at least $j-C$ and
$3j-C$, respectively. If $x$ is not an integer, each of these
two valuations is at most two infinitely often.
\end{corollary}
\begin{proof}
The expansion \eqref{eq:height-six} gives the second assertion.
Write $E$ for the forward shift by two and put
$Q(X)=(X-25)(X-625)$. By definition,
\[
 \Xi_j=\frac{(1-E)Q(E)\alpha_{j+1}}{5^{3j+6}},\qquad
 B_j^*=(E-1)\Xi_j.
\]
Here the operator on the numerator acts on the sequence indexed
by $j$ before division. It kills the constant and the terms in
$q,q^2$. If the normalized cubic residual converges on each parity,
$\Xi_j$ also converges there, since each shifted residual occurs
with a fixed coefficient. Thus $B_j^*\to0$, which implies the fourth
condition. Conversely if $Q(E)B_j^*\to0$, then for each $k\ge1$
eventual vanishing of $B_j^*$ modulo $5^{k-1}$ implies eventual
vanishing modulo $5^k$, since $650$ and $15625$ are multiples of
five. Induct from $k=1$. Theorem~\ref{thm:three-extra-root} at
$k=3$ yields the first condition. The same induction through
$k=3$ alone proves the two assertions for a noninteger.

For the quantitative bounds, apply the numerator operator to
\eqref{eq:height-six}. For $i=3,4,5$ the term in $q^i$ acquires
$(1-25^i)Q(25^i)$ of valuation $6$. The resulting $\Xi_j$
is a polynomial of degree at most two in $q$ on each parity
up to an error of valuation at least $3j-C$. Indeed each
term of the shifted error before division gains at least six
digits. The unshifted coefficient is $15625$, and each positive
shift of the original error gains at least twelve by
\eqref{eq:height-six}. Thus the error after division has valuation
at least $3j-C$. Applying $E-1$ removes the constant. The other
terms have valuations at least $j-c_4$ and $2j-c_5$.
A further application of $Q(E)$ removes both terms and preserves
the last error bound, proving the result.
\end{proof}

\subsection{A test on one progression of heights}
\label{sec:height-sparse}
Put $F_j=B_j^*+650B_{j+2}^*$ for $j\ge7$.
The following tests require only a part of the height sequence.
They also turn finite runs of congruences into restrictions on
the digits of $x=\alpha_\infty$. We index digits from zero.

\begin{theorem}[Sparse sampling]\label{thm:height-sparse}
Fix $\epsilon_0\in\{0,1\}$ and $r_0\in\{0,1,2\}$.
Each of the following is equivalent to $x\in\mathbb Z$.
\begin{enumerate}
\item The normalized cubic residual in Corollary~\ref{cor:six-test}
converges along $j\equiv \epsilon_0\bmod2$.
\item $B_j^*\equiv0\bmod125$ for all sufficiently large
$j\equiv \epsilon_0\bmod2$.
\item $F_j\equiv0\bmod125$ for all sufficiently large
$j\equiv r_0\bmod3$.
\item There exists an infinite increasing sequence of indices
$j\ge7$ with successive gaps at most two, at every one of which
$F_j\equiv0\bmod125$.
\end{enumerate}
More precisely, if $F_j$ vanishes modulo $125$ at the indices of
one of the following finite lists with middle index $k$,
then the seven digits $\delta_{k-2},\ldots,\delta_{k+4}$
are all zero or all four.
\begin{enumerate}
\item three consecutive indices,
\item five increasing indices with each gap at most two,
\item thirty-five indices in arithmetic progression with step three.
\end{enumerate}
All indices in each test must be at least seven.
\end{theorem}
\begin{proof}
Write $\epsilon=j\bmod2$ and put $z_0=56$, $z_1=69$.
Let $\mathfrak d_j$ be the integer of seven digits beginning at $\delta_{j-2}$,
with that digit least significant. We claim
\begin{equation}\label{eq:window-zero}
 F_j\equiv0\pmod{125}
 \quad\Longleftrightarrow\quad
 \mathcal E_2(\theta_0;\mathfrak d_j,z_\epsilon)\equiv0\pmod{125}.
\end{equation}
The $\theta_0$ here is the function $m^3u(m-1)/u(m)$, set
equal to zero at zero. First observe the finite identity
\[
        \mathcal E_0(k_0;t,z_\epsilon)\equiv0\bmod5
                        \qquad(t\in\mathbb Z_5,\ \epsilon=0,1).
\]
By the precision rule in Theorem~\ref{thm:three-extra-root} only
$t\bmod125$ matters. For reproducibility, start with $u(0)=1$,
$u(1)=3$ and apply \textup{(I.34)} through index $1875$.
For $0\le t<375$ form
$K_t=((u(5t)-u(t))/125)u(t)^{-1}\bmod5^9$.
For each $t=0,\ldots,124$ set $h=125$, $a=K_{t+h}-K_t$,
$b=K_{t+2h}-K_t$ and $Z=z_\epsilon\bmod5$. For $i=0,2$ set $H=5^iZ$.
The difference, value at two minus value at zero, of
\[
 \frac{2(K_{t+H}-K_t)-(4a-b)H/h-(b-2a)H^2/h^2}{2\cdot5^{3i}}
                 \bmod5
\]
has counts $(125,0,0,0,0)$ in residues $0,\ldots,4$ for each
choice of $\epsilon$. These are the divisions justified in the proof of
Theorem~\ref{thm:three-extra-root}.

Use the notation $E_i$ of \eqref{eq:last-two} and
\eqref{eq:last-three}. If $F_j\equiv0\bmod125$,
\eqref{eq:error125} and \eqref{eq:last-two} force
$E_{j-1}(\theta_0)\equiv0\bmod25$. If the right side of
\eqref{eq:window-zero} holds then $E_{j-2}(\theta_0)$ vanishes
modulo $125$, and propagation by a unit gives the same conclusion
at $j-1$ modulo $25$. Thus in either direction
\eqref{eq:terminal-k} applies and the just verified identity gives
$E_1(k_0)\equiv0\bmod5$. By \eqref{eq:error125} and
\eqref{eq:last-three}, $F_j$ is now a unit times
$E_{j-2}(\theta_0)$ modulo $125$. The latter needs only the
seven digits of the statement by the precision rule. This proves
\eqref{eq:window-zero}.

Form vertices $(\epsilon,a)$ with $0\le a<5^7$ satisfying the right side
of \eqref{eq:window-zero}. For this calculation use the division
above with $K$ replaced by $\theta_0\bmod5^{21}$,
$h=5^7$, $i=2,4$, $Z=z_\epsilon$ and final reduction modulo $125$.
Compute $\theta_0$ up to $3\cdot5^7$ by the recurrence in
Theorem~\ref{thm:scalar-decoder}, replacing $15$ by $21$ in
the working precision and the test $3g\ge15$.
This gives $663$ vertices of each parity. If $g$ is an allowed
gap, a transition to $(\epsilon',a')$ requires
\[
 \epsilon'\equiv \epsilon+g\pmod2,\qquad
 \lfloor a/5^g\rfloor=a'\bmod5^{7-g}.
\]
Starting from all $1326$ vertices, simultaneously keep only vertices
having both an incoming and an outgoing transition in the previous
list. For each set of gaps the sizes after successive rounds up to
stabilization are as follows, omitting the repeated final four.
\[
\begin{array}{c|l}
\text{gaps}&\text{sizes after the initial list}\\\hline
\{1\}&4\\
\{2\}&10,4\\
\{1,2\}&20,4\\
\{3\}&152,78,54,50,44,42,38,34,30,24,18,14,12,10,8,6,4
\end{array}
\]
For instance, for a given $g$ store pairs
$(\epsilon,a\bmod 5^{7-g})$ and $(\epsilon,\lfloor a/5^g\rfloor)$ in two sets.
The outgoing test looks up $(\epsilon+g\bmod2,\lfloor a/5^g\rfloor)$
in the first set, and the incoming test looks up
$(\epsilon+g\bmod2,a\bmod5^{7-g})$ in the second. Each test may use
any allowed gap. The four remaining vertices in each row are the
two parities with $a=0$ or $a=78124$. The full computation is
given in \texttt{window.py}.

A middle vertex with at least $d$ available transitions on either
side survives $d$ rounds by induction. Taking $d=1,2,17$ proves
all three finite assertions. On any of the infinite tails in
the theorem the resulting constant words overlap, and hence all
digits sufficiently far out must have the same value in
$\{0,4\}$. This gives an ordinary integer. For the second test
both $B_j^*$ and $B_{j+2}^*$ vanish modulo $125$ on the chosen
parity, so the test with $F_j$ applies. For the first test the
argument with $\Xi_j$ in Corollary~\ref{cor:six-test} works on
the single parity and gives the second. Conversely an ordinary
integer gives all four tests by the same corollary.
\end{proof}

In particular, if $x$ is not an ordinary integer, then both
parities contain infinitely many failures of the original
five-root test and each of the three residue classes modulo three
contains infinitely many failures of the test with $F_j$.
The sparse tests still require unbounded heights.

\subsection{A derivative lift and the two product minima at precision 192}
\label{sec:newton192}
Keep the base-$10^{40}$ component convention of Section~\ref{sec:refine}
and $P(x,y),w(x,y)$ from Section~\ref{sec:affine130}. Set
\[
 m=M_{168},\qquad Q=5^{192},\qquad
 M_{192}=m+14474221842520724\cdot 5^{168}.
\]
For the height calculations define positive integers by
\begin{align*}
 A[1]&=147404334790500623597245539,\\
 A[0]&=378056983416520733010477504781163790190,\\
 B[1]&=304817131866773508137829035,\\
 B[0]&=8563588350329149035703024066956743946735,\\
 C[1]&=4304464613443985857610291009,\\
 C[0]&=3203075284650331208398689049765550115643,\\
 D[1]&=1906438869927633671407020452,\\
 D[0]&=3563086042040932936991487014649705193658.
\end{align*}
Define $H_{192}=C-5A$. For the product bound use
\begin{align*}
 R_{192}[2]&=3596594416934915,\\
 R_{192}[1]&=5315397743455009777626104383922696725363,\\
 R_{192}[0]&=9370712573487543626577503457316465656920,\\
 Y_{192}&=1269829136859984782699354846905487895.
\end{align*}
Set $P_{192}=Y_{192}R_{192}$ and let $P_{192}^{\rm red}$ be the
least positive residue of $-M_{192}^{-1}$ modulo $Q$.

\begin{theorem}[Precision 192]\label{thm:newton192}
We have $0<M_{192}<Q$ and $\alpha_\infty\equiv M_{192}\bmod Q$.
Any ordinary integer equal to the root must be at least $M_{192}$
or at most $M_{192}-Q$. Any reduced fraction $x/y$ equal to it,
$y>0$, must satisfy $\max(|x|,y)\ge H_{192}$. This maximum-height
bound is optimal for the residue. For arbitrary integers $x,y$
with $y>0$ we have
\begin{align*}
 5^{\min(192,w(x,y))}&\le C_{168}P(x,y),\\
 \min_{w(x,y)\ge192}P(x,y)&=P_{192},\\
 \min_{\substack{w(x,y)\ge192\\\gcd(x,y)=1}}P(x,y)&=P_{192}^{\rm red},\\
 5^{188}&<P_{192}<P_{192}^{\rm red}<5^{189}.
\end{align*}
The constant $C_{168}$ remains sharp. In the first bound the
truncation can be dropped below the corresponding minimum. The least
integer $c\ge0$ such that $P(x,y)<5^{192-c}$ implies
$5^{w(x,y)}\le5^c P(x,y)$ is seven.
\end{theorem}
\begin{proof}
\emph{Derivative precision.}
Write $f=Y_\infty$, $d=5^{56}$, $a=m\bmod d$ and use $R_i$ from
the proof of Theorem~\ref{thm:refine}. Thus
$R_i\equiv f(a+id)/d\bmod d^2$ for $i=0,1,2$. By
\eqref{eq:jet-class-five}, for a coefficient $e$ in $\mathbb Z_5$,
\[
 R_i-R_0\equiv i f'(a)+i^2de\bmod d^2 .
\]
Consequently $(4R_1-3R_0-R_2)/2\equiv f'(a)\bmod d^2$.
To transfer the derivative to $m$, apply the same expansion at $a$
to $m$ and $m+d$. Subtraction and division by $d$ give
\[
 (f(m+d)-f(m))/d\equiv f'(a)+e(2(m-a)+d)\equiv f'(a)\pmod d .
\]
Expansion at $m$ identifies the left side with $f'(m)$ modulo $d$.
As $24<56$, reducing the sample combination and evaluating $u(m)$
by the grid of Section~\ref{sec:alpha-digits} with exponent $24$,
degree $29$ and coefficient list $(1)$ give
\[
 f'(m)\equiv b=1158204480629022,\qquad
 u(m)\equiv U=11230710295720133 \pmod{5^{24}}.
\]

\emph{Two height combinations.}
For $(r,k)=(1,14),(3,13)$ put $J=r+2k=29$,
$\sum_{i=0}^k A_i X^i=\prod_{h=1}^k(X-25^h)$ and $W=\sum_i A_i$.
For a positive unit $n$ form
\begin{align*}
 N_{r,k}(n)&=5^{84}W\big(u(5n)-u(n)\big)\\
 &\quad-\sum_{i=0}^k A_i5^{6(k-i)}
       \big(u(5^{r+2i}n)-u(5^{r+2i-1}n)\big).
\end{align*}
Dividing by $5^{87}W$ gives
$\mathcal H_1(n)-\sum_i(A_i/W)\mathcal H_{r+2i}(n)$ since
$87=3J$ and $87-6(k-i)=3(r+2i)$. We have $W\equiv1\bmod5$.
The two errors in \eqref{eq:alpha-extrap} have order at least
$15+196=42+169=211$. Computing modulo $5^{280}$ thus gives
\[
 V_{r,k}(n):=N_{r,k}(n)/(5^{87}W)
 \equiv\mathcal H_1(n)-\mathcal H_\infty(n)=5u(n)f(n)
                   \pmod{5^{193}}
\]
on $n\equiv1\bmod5$, since $280-87=193$.

Use the same descending coefficient algorithm as in
Section~\ref{sec:refine}, now with degree
$\lfloor(5\cdot280-1)/4\rfloor=349$, $K=350$ nodes, and
$H=5\cdot349+9=1754$ evaluation points on each axis.
There are $28$ limbs of radix $\beta=5^{10}$. With at most $28K$
products per coefficient and incoming carry at most $28K(\beta-1)$,
the sum is bounded by
\[
 28K\big((\beta-1)^2+(\beta-1)\big)
     =934600734375000000<2^{60}.
\]
Division by $\beta$ preserves the carry bound. The largest array
has $28H^2=86142448<2^{31}$ words. The three recurrence checks
in Section~\ref{sec:root130} agreed at all $280$ digits.
The first combination gives
\[
 V_{1,14}(m)\equiv5^{169}\cdot9766025774392951\pmod{5^{193}}.
\]
Hence $f(m)/5^{168}\equiv9766025774392951/U\bmod5^{24}$.
For $z\in\mathbb Z_5$ the quadratic and error terms in the
expansion at $m$ have order at least $336$. Dividing by $5^{168}$
and multiplying by $U$ therefore gives
\[
 U f(m+5^{168}z)/5^{168}
       \equiv9766025774392951+Ubz\pmod{5^{24}}.
\]
Solving for the least nonnegative residue gives
\[
 z=(-9766025774392951)(Ub)^{-1}\bmod5^{24}=14474221842520724 .
\]
It gives $M_{192}$. The second combination, evaluated at this
output, gives $N_{3,13}(M_{192})\equiv0\bmod5^{280}$.
Thus $v_5(f(M_{192}))\ge192$, which gives the root congruence by
the distance formula. Both height combinations use the same grid
implementation. The integer bounds follow from $0<m<5^{168}$
and $0\le z<5^{24}$.

\emph{The maximum height.}
For $M=M_{192}$ direct multiplication gives
\begin{align*}
 AD+BC&=Q,& A+BM&\equiv C-DM\equiv0\pmod Q,\\
 (A+B)H_{192}&<2Q,&
 D+5B&<H_{192}<D+6B .
\end{align*}
The lattice $x-My\equiv0\bmod Q$ has index $Q$ by surjectivity.
The first line thus gives a basis $(-A,B),(-C,-D)$.
Write $(x,y)=i(-A,B)+j(-C,-D)$. Suppose $y>0$, $\gcd(x,y)=1$
and $\max(|x|,y)\le H_{192}$. We must have $5\nmid y$ since
otherwise $5\mid x$. Then
\[
 |j|=|Bx+Ay|/Q\le(A+B)H_{192}/Q<2 .
\]
Since $5\mid B$, $j=0$ is impossible. If $j=1$, then
$Bi>D$ forces $i>0$, so $|x|=C+Ai>H_{192}$.
For $j=-1$ we obtain $C-Ai\le H_{192}=C-5A$ and
$D+Bi\le H_{192}<D+6B$. These force $i=5$.
The resulting pair $(H_{192},D+5B)$ has gcd one by the Euclidean
algorithm, and its second entry lies strictly between zero and
$H_{192}$. This proves optimality.

\emph{The product heights.}
Run the Euclidean divisions in \eqref{eq:affine-min} on the
successive residues of $M$. Up to precision $168$ the inputs
are unchanged. The additional divisions are distributed as follows.
\[
\begin{array}{c|rrrr}
 k&169\text{--}170&171\text{--}180&181\text{--}190&191\text{--}192\\\hline
 \text{divisions}&441&2398&2532&526\\
 \max s_{i+1}&1699&1275&1078&1743
\end{array}
\]
There are $25375$ divisions in total. By \eqref{eq:affine-quotient}
all additional ratios are below $1745$, so the maximum is still
$C_{168}$, attained at precision $162$ with exact valuation $162$.
At precision $192$ the minimum of $q_i R_i$ occurs at $i=76$
with $(R_i,q_i)=(R_{192},Y_{192})$ and $s_{i+1}=348$.
Hence the product minimum for arbitrary pairs is $P_{192}$.
Its witness has gcd five.

To see why the minimum changes for reduced fractions, suppose
$w(x,y)\ge192$, $\gcd(x,y)=1$ and $P(x,y)<Q/2$. Here $x\ne0$
and $y<Q$. Choose the last index with $q_i\le y$, so that
$y<q_{i+1}$. The remainder comparison in the proof of
\eqref{eq:affine-min} gives $R_i\le|x|$. Both vectors
$(x,y)$ and $((-1)^i R_i,q_i)$ belong to the lattice of index
$Q$, so their determinant is divisible by $Q$. Its absolute
value is at most
\[
 |x|q_i+yR_i\le2|x|y<Q .
\]
It vanishes. Since $(x,y)$ is primitive and $0<q_i\le y$,
the two vectors must coincide. Conversely
$\gcd(R_i,q_i)=\gcd(Q,q_i)$ by the convergent identity and
coprimality of consecutive convergent coordinates. Thus it
suffices to keep indices with $5\nmid q_i$, provided the smallest
product so obtained is below $Q/2$.

There are $225$ such indices at precision $192$. The least
product among them occurs at $i=269$, $R_i=1$, $s_{i+1}=176$.
For verification, the denominator has components
\begin{align*}
 q_{269}[3]&=903317336879,\\
 q_{269}[2]&=5776786693171364302502509511556989305989,\\
 q_{269}[1]&=9523688545394713574907411434395287817394,\\
 q_{269}[0]&=2393699606838154677192359915533062935769.
\end{align*}
Since $i$ is odd we have $q_{269}M\equiv-1\bmod Q$.
Integer multiplication and comparison yield
$5^{188}<P_{192}<q_{269}<5^{189}<Q/2$, giving the claimed
reduced minimum. For products below either minimum we have
$w(x,y)<192$ in the corresponding class. Since $5^{185}<P_{192}$
and $C_{168}<5^7$, the exponent seven works. The witness at
precision $162$ has product below $5^{161}$ and ratio above $5^6$,
so every smaller exponent fails.
\end{proof}

\begin{corollary}[Onset at precision 192]\label{cor:onset192}
Suppose $B_i^*\equiv0\bmod 5^h$ for all $i\ge j$.
For $h=2$ we must have $j\ge193$, and for $h=3$ we must have
$j\ge194$. In the notation of Corollary~\ref{cor:onset},
eventual periods of the digits and of the observations satisfy
$u+L\ge189$ and $v+T\ge181$, respectively.
\end{corollary}
\begin{proof}
The final four digits at indices $188$ through $191$ are
$1,0,1,1$. For $h=2$ Corollary~\ref{cor:scalar-runs} forces
all digits from $j+1$ onward to equal $a\in\{0,2,4\}$, using
index seven first if necessary. Thus $j\ge191$. At $191$
the first word of the four-test table is $6+150a$, absent for
each $a$ from its odd list. At $192$ it is $1+5\delta_{192}+150a$,
but none of the even entries is one modulo five. This proves the
first bound.

For $h=3$ the same tail satisfies $F_i\equiv0\bmod125$.
The case of three consecutive tests in
Theorem~\ref{thm:height-sparse}, starting at $j$ and all later
indices, makes the digits constant from $j-1$ onward, with common
value $a=0$ or $4$. The word at $j$ now equals
$\delta_{j-2}+19530a$. Substituting each possible first digit in
\eqref{eq:window-zero} gives
\[
\begin{array}{c|cc}
 j\bmod2& a=0&a=4\\\hline
 0&0,4&2,4\\
 1&0,2&0,4
\end{array}
\]
At $j=193$ the first digit is $\delta_{191}=1$, excluded by both
odd entries. This proves the second bound.

For the period tests use \eqref{eq:scalar-rule} for $7\le i\le188$.
There are $182$ observations. The zero positions are
$15,25,41,52,61,73,124,179$, and the counts of distinct blocks of
lengths one through five are $25,158,180,179,178$.
The last four-digit word has no earlier occurrence, while
its three-digit suffix occurs earlier at position $119$.
Indeed compare $\lfloor M_{192}/5^b\rfloor\bmod5^\ell$ with
$\lfloor M_{192}/5^{192-\ell}\rfloor$ for $0\le b<192-\ell$
and $\ell=3,4$. In the observation list the final pair
$(1,16)$ is unique, while $16$ occurs earlier at $24,49,132$.
The suffix argument of Corollary~\ref{cor:onset} now gives
$192-3=189$ and $182-1=181$.
\end{proof}

The grid source and output are in \texttt{checks/newton}.
The verifier \texttt{certificate.py}
recomputes the small grid, the derivative residue from the earlier
samples, the lift, the two minima and the digit tests. It reads the
two large evaluations from the recorded output. Reproducing those
evaluations requires running \texttt{evaluate.py} with the compiled
grid. None of the finite tests decides whether the limiting root
is an ordinary integer.

\section{The generating series of the finite roots}
\label{sec:root-generating}
The preceding tests use a few heights at a time. We now examine
the series of all finite roots. A rational limiting root forces a
finite-dimensional recurrence with exponentially decreasing error.
Conversely a recurrence with any error tending to zero at the
cubic scale forces rationality. The location and multiplicity of
the possible poles at that scale distinguish ordinary integers.

Put $v=v_5$, $|a|_5=5^{-v(a)}$, $x=\alpha_\infty$ and
\[
 \mathfrak G(T)=\sum_{j\ge1}\alpha_{j+1}T^j,\qquad
 C_b(T)=\prod_{i=0}^b(1-5^{2i}T^2)\quad(b\ge0).
\]
For $a\ge0$ write $\mathfrak A_a$ for the series
$\sum c_jT^j$ over $\mathbb Q_5$ with $v(c_j)\ge aj-O(1)$,
and $\mathfrak B_a$ for those with $v(c_j)-aj\to+\infty$.
The former converge on $|T|_5<5^a$, the latter also on the
boundary. Both classes include the polynomials and are stable
under multiplication by a fixed polynomial. We allow a finite
extension of the coefficient field, with $v(5)=1$, when splitting
polynomials. Here a continuation to a larger disc means that
multiplication by a nonzero polynomial gives a series converging
on that disc. Possible poles are counted with multiplicity in a
splitting field.

\begin{theorem}[Continuation at the cubic scale]\label{thm:root-series}
The following are equivalent.
\begin{enumerate}
\item $x\in\mathbb Q$.
\item There exists $0\ne P\in\mathbb Q_5[T]$ with
$P\mathfrak G\in\mathfrak B_3$.
\item There exists $0\ne P\in\mathbb Q_5[T]$ with
$P\mathfrak G\in\mathfrak A_4$.
\end{enumerate}
If the least eventual digit period is $d_0$, put
$L=\operatorname{lcm}(2,d_0)$. In the third condition one can take
a polynomial of degree at most $16L$, with at most $4L$ roots
in $125\le |T|_5<625$. In the reverse direction, given any
polynomial in the second condition let $s$ count its roots on
$|T|_5=125$. Then $d_0\le 10\cdot5^s$.

Further, the following are equivalent.
\begin{enumerate}
\item $x\in\mathbb Z$.
\item $C_3\mathfrak G\in\mathfrak B_3$.
\item The second condition of the rationality test holds with
all roots of $P$ on $|T|_5=125$ simple and confined to
$\{5^{-3},-5^{-3}\}$. This permits the empty set.
\item $C_b\mathfrak G\in\mathfrak A_{b+1}$ for $b=3,4,5$.
\end{enumerate}
In particular, if $x$ is rational but not an integer, every
polynomial giving the stated continuation must either have
another root on the cubic circle or have a multiple root there.
\end{theorem}

\begin{proof}
\emph{Removal of the two lower orders.}
For $j\ge1$ put $\epsilon=j\bmod2$, $q=5^j$ and
\[
 r_j=q^{-3}\big(\alpha_{j+1}-x-\lambda_\epsilon q
                              -\mu_\epsilon q^2\big),\qquad
 \mathfrak R(T)=\sum_{j\ge1}r_j T^j .
\]
These coefficients are integral by
Theorem~\ref{thm:sharp-root-five}. Splitting the two parities gives
\[
 \mathfrak G(T)=\frac{xT}{1-T}
  +\frac{\lambda_1\,5T+\lambda_0(5T)^2}{1-(5T)^2}
  +\frac{\mu_1\,25T+\mu_0(25T)^2}{1-(25T)^2}
  +\mathfrak R(125T).
\]
If $P\mathfrak G\in\mathfrak B_3$, multiplication by $C_2(T)$
and substitution $T\mapsto T/125$ show that
\[
                      C_2(T/125)P(T/125)\mathfrak R(T)
                               \in\mathfrak B_0.
\]
For a bounded sequence $a_n$ suppose $a_n-ca_{n-1}\to0$.
If $|c|_5<1$, forward iteration gives
$a_n=c^n a_0+\sum_{i=1}^n c^{n-i}(a_i-ca_{i-1})\to0$,
by splitting off a fixed initial segment. If $|c|_5>1$, write
\[
 a_n=c^{-k}a_{n+k}-\sum_{i=1}^k c^{-i}(a_{n+i}-ca_{n+i-1}).
\]
The first term tends to zero as $k\to\infty$ and the norm of
the sum is at most $\sup_{i\ge1}|a_{n+i}-ca_{n+i-1}|_5$.
Thus $a_n\to0$ also in this case. Each intermediate polynomial
multiple of $\mathfrak R$ has bounded coefficients. We may therefore
strip off every linear factor whose root has norm different
from one, as well as constants and powers of $T$.

Write
\[
 U(T)=\prod_{\substack{P(\tau)=0\\|\tau|_5=125}}
           (1-T/(125\tau))
\]
with repetitions. These are precisely the unit-circle factors
of $P(T/125)$, and none comes from $C_2(T/125)$.
The product is fixed under all automorphisms of the splitting
field since they preserve the valuation. Consequently
$U\in\mathbb Z_5[T]$, $U(0)=1$, its leading coefficient is a unit,
$\deg U=s$, and $U\mathfrak R\in\mathfrak B_0$.

\emph{A period bound from a polynomial.}
For $s>0$ the class of $T$ is a unit of the ring
$\mathbb F_5[T]/(\overline U)$ with $5^s$ elements.
Let $e$ be its multiplicative order, so $e\le5^s-1$.
For $s=0$ put $e=1$. By lifting the quotient modulo five we have
\[
                 1-T^e=A(T)U(T)+5B(T),\qquad A,B\in\mathbb Z_5[T].
\]
For each integer $k\ge1$ the coefficients of
$(1-T^e)^k\mathfrak R$ are eventually divisible by $5^k$.
Indeed all terms of the expansion containing $U\mathfrak R$ tend
to zero, and the remaining term is $5^k B^k\mathfrak R$.
For $N=5^{k-1}$ and $1\le i\le N$ we have
\[
 v\binom Ni\ge k-1-v(i),\qquad i-v(i)\ge1 .
\]
The first inequality follows by factoring out $N/i$.
Expand $1-T^{eN}=1-(1-(1-T^e))^N$. The term of degree $i$
in $1-T^e$ contributes coefficients eventually of valuation
at least $k-1-v(i)+i\ge k$. Hence
\begin{equation}\label{eq:root-precision-period}
        r_{j+e5^{k-1}}\equiv r_j\pmod{5^k}
                      \qquad\text{for all sufficiently large }j .
\end{equation}
In particular the same period works modulo $5^k$ for $\Xi_j$
and $B_j^*$, since direct substitution in $D_j$ gives
\[
 \frac{D_j-14976x}{5^{3j+6}}=r_j-650r_{j+2}+5^6r_{j+4},
\]
and $\Xi_j$ is this expression minus $5^6$ times the expression
two steps later. At $k=2$ the sequence $\beta_j$ thus has
eventual period $5e$. Theorem~\ref{thm:scalar-decoder} implies
$x\in\mathbb Q$ and $d_0\mid\operatorname{lcm}(2,5e)$, giving
$d_0\le10\cdot5^s$.

\emph{Replacing the unknown increment by a fixed direction.}
We now prove the converse. Write $O_5(5^m)$ for a quantity of
valuation at least $m-C$ with $C$ independent of the varying
index, entrywise for a vector or matrix. Use $d,e_2$ for the
linear and quadratic coefficients of $Y_\infty$ at $x$ and
$b_\epsilon=W_{\epsilon,1}'(x)$ as in the proof of
Theorem~\ref{thm:sharp-root-five}. In particular $d$ is a unit.
Suppress the parity subscript on $\lambda,\mu$ and put
$y=x+\lambda q$. We claim
\begin{equation}\label{eq:root-ray}
 Y_{j+1}(y)+d\mu q^2+(2e_2\lambda-b_\epsilon)\mu q^3
       =-d q^3r_j+O_5(5^{4j}).
\end{equation}
In fact $Y_{j+1}=Y_\infty-qZ_j$. By the comparison of quadratic
approximations in Theorem~\ref{thm:three-extra-root},
$Y_\infty'(y)\equiv d+2e_2\lambda q\bmod q^2$.
By \eqref{eq:root-third-W},
$Z_j-W_{\epsilon,1}\in q\mathcal L$, so their derivatives
differ by a multiple of $q$ wherever both exist, by taking
difference quotients. Both functions belong to $\mathcal J$,
and the same comparison gives
$W_{\epsilon,1}'(y)\equiv b_\epsilon\bmod q$.
Thus $Y_{j+1}'(y)\equiv d+(2e_2\lambda-b_\epsilon)q\bmod q^2$.
The increment from $y$ to $\alpha_{j+1}$ is
$\mu q^2+r_jq^3$. The quadratic term and remainder at $y$
are divisible by $q^4$ by \eqref{eq:jet-class-five}. Subtracting
the value zero at the root proves \eqref{eq:root-ray}.

For the next step the left side of \eqref{eq:root-ray} must
be a fixed analytic row in $q$ applied to $X(y)$.
Write $e_0^{\mathsf t}$ for the first coordinate row,
$P_{\rm int}$ for the matrix $P$ of Proposition~\textup{I.15.13},
and $\Lambda(y)=\operatorname{diag}(1,y,y,y^3)$.
Use $D=G(0)$ and $\mathcal K_\epsilon$ from
Proposition~\textup{I.15.15} and its proof.
Define
\begin{align*}
 \mathcal V_\epsilon(q,y)
   &=e_0^{\mathsf t}P_{\rm int}(qy)^{-1}D^\epsilon
                            P_{\rm int}(y)\Lambda(y)^{-1},\\
 \mathcal W_\epsilon(q,y)
   &=\frac{c_5 y^3}{5}\big(e_0^{\mathsf t}
                             -\mathcal V_\epsilon(q,y)\big)
                 +\mathcal K_0(1,y)-\mathcal K_\epsilon(q,y).
\end{align*}
Here $c_5$ is the scalar in \textup{(I.87)}.
At a positive unit $y$, $\mathcal V_\epsilon(q,y)X(y)=u(qy)/u(y)$
by interpolation, and \textup{(I.87)} gives
$\mathcal W_\epsilon(q,y)X(y)=Y_{j+1}(y)$.
The second identity extends to units by continuity.
Adding $(d\mu q^2+(2e_2\lambda-b_\epsilon)\mu q^3)e_0^{\mathsf t}$
to $\mathcal W_\epsilon(q,x+\lambda q)$ defines the required
row $\mathcal U_\epsilon(q)$. It is a restricted series in
$q/5$ with bounded coefficients. Indeed $x$ is a unit and
$(x+5\lambda t)^{-1}=x^{-1}\sum_{i\ge0}(-5\lambda t/x)^i$,
so the inverse powers in $\Lambda^{-1}$ cause no singularity.

\emph{One period of digits.}
Assume now $x\in\mathbb Q$. Choose $J\ge1$ so that the digits
of $x$ from position $J$ onward repeat with the even period $L$
of the statement. Let $H=5^L$ and write
\[
             x=m+5^J y_*,\qquad y_*=a+H y_*,
       \qquad 0\le m<5^J,\quad 0\le a<H .
\]
Thus $a$ is the integer represented by one repeated block.
For a nonnegative integer $c<5^l$ with $l$ digits $c_i$, allowing
leading zeros, define the matrix
\[
 \mathcal M_{c,l}(t)=
  \prod_{i=0}^{l-1}
    M_{c_i}\left(\lfloor c/5^{i+1}\rfloor+5^{l-i-1}t\right)
\]
with indices increasing from the left. The matrices here are those
of Lemma~\textup{I.15.8}. Iterating that lemma and dividing
by the first coordinate gives
\begin{equation}\label{eq:periodic-projective}
 X(c+5^lt)=
 \frac{\mathcal M_{c,l}(t)X(t)}
      {e_0^{\mathsf t}\mathcal M_{c,l}(t)X(t)}.
\end{equation}
For nonnegative integers this follows from the successive upper
parts after deleting each digit. The denominator reduces modulo five
to $\prod_i u(c_i)$ by the rank-one reductions and $X_0(t)=1$.
It is therefore a unit, so the identity extends to $\mathbb Z_5$.

For each $r=0,\ldots,L-1$ take $j=J+r+nL$ with $n\ge0$.
The parity $\epsilon$ is constant on this progression.
Set $z=5^r\lambda_\epsilon$, $t_n=H^n$, $y_n=y_*+zt_n$.
Then
\[
 y_{n+1}=a+H y_n,\qquad m+5^J y_n=x+\lambda_\epsilon 5^j .
\]
Define the unit $\gamma=e_0^{\mathsf t}\mathcal M_{a,L}(y_*)X(y_*)$,
the integral restricted matrix
$A(t)=\gamma^{-1}\mathcal M_{a,L}(y_*+zt)$ and $A_0=A(0)$.
By \eqref{eq:periodic-projective} we have $A_0X(y_*)=X(y_*)$.
In particular $1$ is an eigenvalue and $A_0$ is common to
all $L$ progressions.

Start $U_0=X(y_0)$ and set $U_{n+1}=A(t_n)U_n$. Inductively
$U_n=s_nX(y_n)$, where $s_0=1$ and
\[
 s_{n+1}/s_n=e_0^{\mathsf t}A(t_n)X(y_n)\equiv1\pmod{H^n}.
\]
Each ratio is a unit by the digit reductions even when $n=0$.
The congruence follows by comparing with $e_0^{\mathsf t}A_0X(y_*)$
and using the Lipschitz property. Consequently $s_n$ has a unit
limit and differs from it by a multiple of $H^n$. With
$S(t)=\mathcal M_{m,J}(y_*+zt)$ this gives
\[
 d_n=e_0^{\mathsf t} S(t_n)U_n=d_\infty+O_5(H^n),
                      \qquad d_\infty\in\mathbb Z_5^\times .
\]
Here $d_\infty$ may depend on the progression. Applying
\eqref{eq:periodic-projective} to the prefix $m$ and multiplying
\eqref{eq:root-ray} by $d_n$ now yields
\begin{align}
 B(t_n) U_n
    &=-d\,d_\infty\,5^{3j}r_j+O_5(H^{4n}),\label{eq:periodic-row}\\
 B(t)&=\mathcal U_\epsilon(5^{J+r}t)S(t).\notag
\end{align}
Replacing $d_n$ by its limit is legitimate precisely because the
two lower orders have already been cancelled and
$5^{3j}H^n=5^{3(J+r)}H^{4n}$.

\emph{The sixteen coordinates.}
Write $A(t)=\sum_{i\ge0} A_i t^i$, $B(t)=\sum_{i\ge0} B_i t^i$.
Define a column $\mathbf u_n$ with four consecutive blocks
$t_n^i U_n$ for $0\le i\le3$. Since $t_{n+1}=Ht_n$,
\[
 t_{n+1}^i U_{n+1}=
     \sum_{b=i}^3 H^i A_{b-i} t_n^b U_n+O_5(H^{4n}).
\]
Indeed every discarded term has at least four factors of $t_n$,
the matrices are integral, and $U_n$ is integral. It follows that
\[
 \mathbf u_{n+1}=\mathfrak M\mathbf u_n+O_5(H^{4n}),\qquad
 \mathfrak M_{i b}=
 \begin{cases}H^i A_{b-i},&i\le b,\\0,&i>b.\end{cases}
\]
Also $B(t_n)U_n=(B_0,B_1,B_2,B_3)\mathbf u_n+O_5(H^{4n})$
by boundedness of the coefficients of $B$. Put
\[
 P_*(Z)=\det(I-Z\mathfrak M)
                =\prod_{i=0}^3\det(I-ZH^i A_0).
\]
The product formula follows by block triangularity. To see exactly
what this polynomial removes, put $\mathfrak Z=\sum_{n\ge0}\mathbf u_n Z^n$.
The vector $(I-Z\mathfrak M)\mathfrak Z$ has constant coefficient
$\mathbf u_0$ and coefficient of $Z^{n+1}$ equal to
$\mathbf u_{n+1}-\mathfrak M\mathbf u_n$. All components belong
to $\mathfrak A_{4L}$. Multiplication by the polynomial adjugate
gives $P_*\mathfrak Z\in(\mathfrak A_{4L})^{16}$.
Thus \eqref{eq:periodic-row} and the two unit factors there imply
\[
 P_*(Z)\sum_{n\ge0}5^{3(J+r+nL)}r_{J+r+nL} Z^n\in\mathfrak A_{4L}.
\]
The right side of the product formula for $P_*$ is independent of $r$.
Replace $Z$ by $T^L$, multiply by $T^{J+r}$ and sum over $r$.
Restoring the finite prefix changes only a polynomial. This proves
$P_*(T^L)\mathfrak R(125T)\in\mathfrak A_4$.
Since $A_0$ has eigenvalue one and $L$ is even, $P_*(T^L)$
contains every factor in $C_2(T)$. The decomposition of
$\mathfrak G$ proves the third rationality condition with
$P(T)=P_*(T^L)$. Its degree is at most $16L$.
For each nonzero eigenvalue $\eta$ of $A_0$, counted with
multiplicity, the roots arising from $1-T^L H^i\eta$ have norm
$5^{i+v(\eta)/L}$. At most one $i$ per eigenvalue puts that norm
in $[125,625)$, and that factor has $L$ roots. This proves the
bound $4L$. Finally $\mathfrak A_4\subset\mathfrak B_3$, completing
the rationality equivalence.

\emph{Ordinary integers.}
Suppose $x\in\mathbb Z$. On each parity,
Theorem~\ref{thm:height-six} gives a polynomial in $5^j$
through degree five, with error $O_5(5^{6j})$.
Truncating it at $b=3,4,5$ leaves an error $O_5(5^{(b+1)j})$.
Each term $5^{ij}$ with a fixed parity coefficient gives a
geometric series of denominator $1-5^{2i}T^2$.
Consequently $C_b\mathfrak G\in\mathfrak A_{b+1}$ for each
such $b$. Taking $b=3$ gives the second integer condition,
and $P=C_3$ then gives the third. Conversely, in the third
condition the polynomial $U$ obtained above divides $1-T^2$.
Hence $(1-T^2)\mathfrak R\in\mathfrak B_0$, or $r_j-r_{j-2}\to0$.
For $b>a$ of the same parity, the valuation of $r_b-r_a$
is at least the minimum of those of the successive two-step
differences between them. Both parity subsequences are Cauchy.
Corollary~\ref{cor:six-test} proves $x\in\mathbb Z$.
\end{proof}

\begin{corollary}\label{cor:root-series-rank}
For $x=\alpha_\infty$ the following conditions are equivalent.
\begin{enumerate}
\item $x\in\mathbb Q$.
\item The sequence $r_j$ reduced modulo $25$ is eventually periodic.
\item For some $e\ge1$ and for every $k\ge1$ the congruence
\eqref{eq:root-precision-period} holds on a tail depending on $k$.
\end{enumerate}
Furthermore, $x\in\mathbb Q$ if and only if the sequence
of finite roots satisfies a nontrivial linear recurrence with
constant coefficients over $\mathbb Q_5$ and an error of
valuation $3j+\omega_j$, where $\omega_j\to+\infty$.
Whenever such a recurrence exists there is one of order at
most $16L$ with error of valuation at least $4j-O(1)$.
\end{corollary}
\begin{proof}
The first condition gives the last by the polynomial construction
and \eqref{eq:root-precision-period}. Take $k=2$ to get a period
modulo $25$. Conversely any period modulo $25$ carries over
to $\beta_j$ by the displayed expression for $D_j-14976x$
in the proof. Apply Theorem~\ref{thm:scalar-decoder}.
For the recurrence, the coefficient of $T^j$ in $P\mathfrak G$
for $j>\deg P$ is $\sum_{i=0}^{\deg P}[T^i]P\,\alpha_{j+1-i}$.
Theorem~\ref{thm:root-series} applies in both directions.
\end{proof}

The integer test prescribes a specific set of poles. Meromorphic
continuation across the cubic circle alone would give rationality.
Whether the series of these finite roots has either type of
continuation remains open.

\subsection{A series with rational coefficients and an all-scale criterion}
\label{sec:root-allscale}
The coefficients of $\mathfrak G$ are themselves $5$-adic roots.
We can replace them by ordinary rational numbers and obtain
a criterion valid at every radius. We first prove it for any
centre $t\in\mathbb Z_5$. Recall
$\theta_0(n)=n^3u(n-1)/u(n)$ for $n\ge1$, $\theta_0(0)=0$,
and its extension in $\mathcal J$.
Take the fixed integers $z_0=56$, $z_1=69$ and set
\[
 \mathfrak T_t(T)=\sum_{j\ge1}
          \theta_0(t+5^j z_{j\bmod2})\,T^j.
\]
Call a series meromorphic at all radii if for each positive
integer $b$ it has a nonzero polynomial multiplier, possibly
depending on $b$, that puts the product in $\mathfrak A_b$.
These continuations agree as quotients of power series on
their common discs, by cross multiplication.

\begin{theorem}[All centres]\label{thm:root-allscale}
For every $t\in\mathbb Z_5$ the following are equivalent.
\begin{enumerate}
\item $t\in\mathbb Q$.
\item $P\mathfrak T_t\in\mathfrak B_3$ for some nonzero
$P\in\mathbb Q_5[T]$.
\item $\mathfrak T_t$ is meromorphic at all radii.
\end{enumerate}
Likewise, the following are equivalent.
\begin{enumerate}
\item $t\in\mathbb Z$.
\item $C_3\mathfrak T_t\in\mathfrak B_3$.
\item $C_b\mathfrak T_t\in\mathfrak A_{b+1}$ for every $b\ge0$.
\end{enumerate}
Thus for an integer the only possible poles are simple and belong
to $\{\pm5^{-i}:i\ge0\}$.
\end{theorem}
\begin{proof}
\emph{Decoding an arbitrary centre.}
Write $a_1,a_2$ for the two local coefficients of $\theta_0$
at $t$ and $\epsilon=j\bmod2$. Put
\[
 h_j=\frac{\theta_0(t+5^jz_\epsilon)-\theta_0(t)
            -a_1 5^j z_\epsilon-a_2 5^{2j}z_\epsilon^2}{5^{3j}}.
\]
The sequence is integral. The lower orders are killed by $C_2$
as in Theorem~\ref{thm:root-series}. If a polynomial puts
$\mathfrak T_t$ in $\mathfrak B_3$, the same removal of nonunit
factors and the argument for \eqref{eq:root-precision-period}
show that $h_j$ is eventually periodic modulo $25$.
In particular
\[
 b_j=h_{j+2}-h_j=\mathcal E_j(\theta_0;t,z_\epsilon)
\]
is eventually periodic modulo $25$.

To check the decoder in this setting write $a(i)$ for digit $i$
of $t$, $t_i$ for its tail starting there, and
$w_j=\sum_{r=0}^3 5^r a(j-1+r)$. The one-digit rule for
$\theta_0$ in Theorem~\ref{thm:scalar-decoder} applies with any
digit string, including the first digit $a(0)$. At scales
$j,j-1,\ldots,2$ successively it gives
\[
 b_j\equiv u_j e_\epsilon(w_j+625a(j+3))\pmod{25},
 \qquad u_j=\prod_{i=0}^{j-2} Q_{a(i),a(i+1)}\bmod25 .
\]
Here the empty product is one. Indeed the remaining comparison
is $\mathcal E_1(\theta_0;t_{j-1},z_\epsilon)$, giving exactly
the five-digit function $e_\epsilon$, and the multipliers are
the units in \eqref{eq:scalar-Q}. Thus $u_{j+1}=u_j q(w_j)$
in the notation of \eqref{eq:scalar-rule}. The disjoint sets
$S_{\epsilon,w,a}$ in that proof recover the new digit from
$b_j,b_{j+1}$ given the state $(\epsilon,w_j,u_j)$.
The initial state may depend on $t$. On a periodic input tail
the state together with the input phase belongs to a finite set
and evolves deterministically. A repeated state forces periodic
subsequent digits, proving $t\in\mathbb Q$.

If $C_3\mathfrak T_t\in\mathfrak B_3$, the same calculation
as for $C_3\mathfrak G$ gives $b_j\to0$. For $j\ge2$, transporting
only through scales $j$ down to $3$ using \eqref{eq:extra-theta}
gives
\[
 b_j\equiv0\pmod{125}\quad\Longleftrightarrow\quad
 \mathcal E_2(\theta_0;t_{j-2},z_\epsilon)\equiv0\pmod{125}.
\]
All factors are units. This is precisely the seven-digit test in
Theorem~\ref{thm:height-sparse}. Three consecutive successes force
the middle seven digits to be all zero or all four. On a tail
the successive middle words overlap in six positions, proving
$t\in\mathbb Z$.

\emph{All radii for a rational centre.}
By \eqref{eq:preceding-zeta}, first at positive integers and then
by continuity on $\mathbb Z_5$,
\begin{equation}\label{eq:theta-row-all}
 \theta_0(y)=w\operatorname{diag}(y^3,y^2,y^2,1)X(y),
                 \qquad w=(-1,4/3,0,-2/3).
\end{equation}
For rational $t$ use the period construction of
Theorem~\ref{thm:root-series} with $x$ replaced by $t$
and $\lambda_\epsilon$ by $z_\epsilon$ there.
In each progression $j=J+r+nL$ put $v_n=t+5^jz_\epsilon$.
By \eqref{eq:periodic-projective}, the required coefficient is
\[
 \theta_0(v_n)=
 \frac{w\operatorname{diag}(v_n^3,v_n^2,v_n^2,1)S(t_n)U_n}
      {e_0^{\mathsf t}S(t_n)U_n},\qquad t_n=H^n .
\]
Fix $k\ge1$. Each of the numerator and denominator, as a
sequence in $n$, differs by $O_5(H^{kn})$ from a bounded sequence
with rational generating function over $\mathbb Q_5$.
Here are the details. Use the $k$ consecutive blocks $t_n^i U_n$,
$0\le i<k$, and the same matrix entries $H^i A_{b-i}$ as above.
The truncation error is $O_5(H^{kn})$, since $v_n$ is affine
in $t_n$ and the two rows are restricted series.
The adjugate argument supplies a polynomial multiplier $D_k(Z)$
whose product with the generating function lies in $\mathfrak A_{kL}$.

For clarity, this multiplier implies the claimed approximation.
In a splitting field factor $D_k(Z)=\prod_i(1-c_i Z)$.
If a sequence $a_n$ satisfies
$a_n-ca_{n-1}=f_n=O_5(H^{kn})$ for $n\ge1$ and $v(c)<kL$, put
\[
 C=a_0+\sum_{i\ge1}c^{-i}f_i,\qquad
              a_n-Cc^n=-\sum_{i>n}c^{n-i}f_i=O_5(H^{kn}).
\]
For $v(c)\ge kL$, forward summation instead gives
$a_n=O_5(H^{kn})$. If the given difference equals the sum
of such an error and a sequence with rational generating function,
first divide the rational part by $1-cZ$. This gives a rational
generating function for a particular solution, leaving the case
just proved. Inductively remove all factors. The approximating
sequence is bounded because the original is bounded, and one
may return to $\mathbb Q_5$ by averaging over a finite Galois
splitting field. Division by its fixed degree changes only the
constant in the valuation bound.

Such approximations are stable under pointwise sums and products.
For the product, a rational generating function has coefficients
satisfying a fixed linear recurrence after a finite prefix, by
clearing its denominator. They have the form $aM^n b$ after
reindexing that tail, using the companion matrix. Two such
expressions multiply to
$(a\otimes c)(M\otimes N)^n(b\otimes d)$, which again has a
rational generating function by the matrix geometric series.
Boundedness keeps the error $O_5(H^{kn})$.

The denominator $d_n$ is a unit with $d_n-d_\infty=O_5(H^n)$.
Writing $b_n'=(d_n-d_\infty)/d_\infty$, we have
\[
 \frac1{d_n}=\frac1{d_\infty}\sum_{i=0}^{k-1}(-b_n')^i
                       +\frac{(-b_n')^k}{d_n}.
\]
The last term is $O_5(H^{kn})$. Thus the quotient also has a
rational generating function up to this error.
Interlacing the finitely many progressions by substitution
$Z=T^L$ and multiplication by $T^{J+r}$ changes the error
bound into $O_5(5^{kj})$. Clearing the rational denominators
puts the product in $\mathfrak A_k$. This proves continuation
at every radius. The case $k=4$ implies the second condition.

\emph{All orders at ordinary integers.}
First let $t\ge0$ be an integer. Fix the parity $\epsilon$,
take $l\ge1$ with $t<5^l$, and let $y_j=5^{j-l}Z$ for $j\ge l$,
with $Z$ any positive unit integer. Proposition~\textup{I.15.13}
gives an unnormalized column for $X(y_j)$,
\[
 R(y_j;Z)=\Lambda(y_j)P_{\rm int}(y_j)^{-1}D^{(j-l)\bmod 2}
              P_{\rm int}(Z)\Lambda(Z)^{-1}X(Z).
\]
Indeed this equals $V(y_j)/u(Z)$, using $D^2=I$.
Its first entry is a unit and division by this entry gives
$X(y_j)$. For each $j$ both properties extend by continuity
to any unit $Z\in\mathbb Z_5^\times$, since the positive unit
integers are dense and the units form a closed set.
Multiplying by $\mathcal M_{t,l}(y_j)$ and dividing by the new
first coordinate gives $X(t+5^j Z)$ by \eqref{eq:periodic-projective}.
The new first coordinate is a unit by the rank-one reductions,
so its value at zero is a unit as well, by passage to the limit
along this parity. All factors are restricted in $y_j$ with
$Z$ and the parity fixed. The inverse denominator is analytic
near zero by geometric expansion. By \eqref{eq:theta-row-all},
$\theta_0(t+5^j Z)$ is analytic in $5^j$ near zero on this parity.

For a negative integer centre we use the identity
\[
 \theta_0(-m)\theta_0(m)=m^6/27\qquad(m\in\mathbb Z_5).
\]
For a positive integer $m$, use the limits of $r_{s,m+1}$ and
$r_{s,m}$ in the proof of Theorem~\ref{lem:signed-centres}:
\[
 \theta_0(-m)=\lim_{s\to\infty}(5^s-m)^3
               \frac{u(5^s-m-1)}{u(5^s-m)}
   =(-m)^3\frac{(-27)^{-m}u(m)}{(-27)^{1-m}u(m-1)} .
\]
Multiplication by $\theta_0(m)$ gives the identity, and continuity
extends it. For $t=-m<0$ we now have
\[
 \theta_0(t+5^j z_\epsilon)=
 \frac{(m-5^j z_\epsilon)^6}{27\theta_0(m-5^j z_\epsilon)} .
\]
The preceding analytic expression at $m$ applies to $Z=-z_\epsilon$,
with nonzero constant $\theta_0(m)$. This proves analyticity at
negative centres too.

For each fixed $b$ truncate the series on either parity at degree $b$.
The remainder is $O_5(5^{(b+1)j})$, since after dividing out
the indicated power the resulting analytic series is bounded on
a sufficiently small disc. Each monomial gives a geometric series
with denominator $1-5^{2i}T^2$. Thus
$C_b\mathfrak T_t\in\mathfrak A_{b+1}$, and $b=3$ gives the
second criterion.
\end{proof}

\begin{corollary}[Rational coefficients from finite congruences]
\label{cor:root-rational-coeff}
For $j\ge1$ let $m(j)$ be the least nonnegative residue of
$\alpha_{j^2+1}$ modulo $5^{j^2}$. Put
$N_j=m(j)+5^j z_{j\bmod2}$ and
\[
 \mathfrak F(T)=\sum_{j\ge1}N_j^3\frac{u(N_j-1)}{u(N_j)}T^j
                     \in\mathbb Q[[T]].
\]
Theorem~\ref{thm:root-allscale} holds with $t=\alpha_\infty$
and $\mathfrak T_t$ replaced by $\mathfrak F$.
\end{corollary}
\begin{proof}
Each $m(j)$ is specified among $1\le m<5^{j^2}$ by
$m\equiv1\bmod5$ and the finite congruence
\[
 \mathcal H_1(m)\equiv\mathcal H_{j^2+1}(m)\pmod{5^{j^2+1}}
\]
by Theorem~\textup{I.15.16}. Corollary~\textup{I.15.20}
gives $v(m(j)-x)\ge j^2$. Since $\theta_0$ is $1$-Lipschitz,
$v([T^j](\mathfrak F-\mathfrak T_x))\ge j^2$.
The difference is entire and multiplying by a fixed polynomial
preserves this property. All the tests therefore agree.
\end{proof}

In particular the exclusions needed for the limiting root have
a formulation using only finite congruences and rational coefficients.
The argument does not establish whether $C_3\mathfrak F$ belongs
to $\mathfrak B_3$.

\subsection{Exact pointwise regularity of the reflected ratio}
\label{sec:root-nowhere}
The argument for arbitrary centres also distinguishes the
two parity limits at an integer. For $t\in\mathbb Z_5$ let
$P_t(h)=\theta_0(t)+a_1(t)h+a_2(t)h^2$ denote the polynomial in
the increment from \eqref{eq:jet-class-five} for $\theta_0$.
Its coefficients are unique by successively dividing by $h$ and
$h^2$ and taking limits. For a unit $Z$ put
\[
 L_j(t,Z)=\frac{\theta_0(t+5^j Z)-P_t(5^j Z)}{(5^j Z)^3}.
\]
For fixed $t,Z$ and $\epsilon\in\{0,1\}$ denote the limit along
$j\equiv\epsilon\bmod2$, when it exists, by $L^{(\epsilon)}(t,Z)$.

\begin{theorem}[No third coefficient at any centre]\label{thm:ratio-nowhere}
For each $\epsilon$ separately, the existence of
$L^{(\epsilon)}(t,z_\epsilon)$ is equivalent to $t\in\mathbb Z$.
If $t\notin\mathbb Z$, then for infinitely many $j$ of this parity
\[
       |L_{j+2}(t,z_\epsilon)-L_j(t,z_\epsilon)|_5\ge 5^{-2}.
\]
If $t\in\mathbb Z$, then for every $Z\in\mathbb Z_5^\times$
both limits exist and
\[
       |L^{(0)}(t,Z)-L^{(1)}(t,Z)|_5=1.
\]
Consequently at no point $t\in\mathbb Z_5$ is there a coefficient
$c\in\mathbb Q_5$ for which
\[
       \lim_{h\to0,\ h\ne0}
       \frac{\theta_0(t+h)-P_t(h)-ch^3}{h^3}=0 .
\]
\end{theorem}
\begin{proof}
First take a single parity and $Z=z_\epsilon$. Then
$Z^3(L_{j+2}-L_j)=b_j$ of Theorem~\ref{thm:root-allscale}.
If $b_j$ were divisible by $125$ on a tail of this parity,
the seven-digit test there would succeed at all five indices
$j,j+2,j+4,j+6,j+8$ for every sufficiently large $j$ of this
parity. The five-index assertion of Theorem~\ref{thm:height-sparse}
applies to these words, since its overlap calculation uses only
the two lists of seven-digit words. The middle word must be all
zero or all four. Consecutive middle words on this parity overlap
in five digits. Thus $t$ would be an integer. This proves the
claim for nonintegral centres.

At integer centres the analytic expressions in the proof of
Theorem~\ref{thm:root-allscale} apply for each fixed unit $Z$,
including at a negative centre by using $-Z$ at its opposite.
Their terms of degrees zero, one and two in $h=5^jZ$ must
coincide with $P_t(h)$ by the error estimate in
\eqref{eq:jet-class-five}, first taking limits, then dividing
the successive differences by $h$ and by $h^2$. Their cubic
coefficients are therefore the two stated limits.

At zero the formula $\theta_0(n)=n^3u(n-1)/u(n)$ and the unit
property of $u(n)$ imply $v(\theta_0(h))=3v(h)$ for every nonzero
$h$ by density. Hence $P_0=0$. For any positive unit integer $Z$,
the digit formula for $u$ in Theorem~\textup{I.15.16} gives
\[
 L_j(0,Z)=\frac{u(5^jZ-1)}{u(5^jZ)}
    \equiv \frac{u(4)^j u(Z-1)}{u(0)^j u(Z)}
    \equiv (-1)^j\frac{\theta_0(Z)}{Z^3}\pmod5 .
\]
Here $5^j Z-1$ has $j$ final digits four and upper part $Z-1$.
Both extreme expressions are continuous on the units, so the
congruence holds for every unit $Z$. The two limits differ by
a unit since $2\theta_0(Z)/Z^3$ is a unit.

To propagate this difference to positive centres set
$F(y)=(2y+1)(9y^2+9y+3)$. Multiplying out
\textup{(I.34)} gives on all of $\mathbb Z_5$
\[
 \theta_0(y+1)(F(y)+27\theta_0(y))=(y+1)^6 .
\]
It holds at positive integers by substitution and then everywhere
by continuity. At an integer $n\ge0$ the denominator is
$(n+1)^3u(n+1)/u(n)\ne0$, including $n=0$ by $F(0)=3$.
The function
\[
       R(y,s)=\frac{(y+1)^6}{F(y)+27s}
\]
is analytic near $(n,\theta_0(n))$. In the two expansions
of $R(n+h,\theta_0(n+h))$, all contributions to degree three
from $P_n(h)$ agree. The difference of the two cubic coefficients
is multiplied by
\[
 \partial_s R(n,\theta_0(n))=
 -\frac{27(n+1)^6}{(F(n)+27\theta_0(n))^2}
 =-27\frac{u(n)^2}{u(n+1)^2}.
\]
Indeed an input term of degree three contributes in that degree
only through the constant term of the first derivative in $s$.
The multiplier is a unit. Induction proves the assertion for all
nonnegative integers.

Finally for $m>0$ use the identity
$\theta_0(-m+h)=(m-h)^6/(27\theta_0(m-h))$.
The increment at $m$ is $-h$, so the two cubic terms there
acquire a minus sign when expressed in $h$. Differentiating
the reciprocal contributes $-m^6/(27\theta_0(m)^2)$.
Thus the difference at $-m$ in direction $Z$ is the difference
at $m$ in direction $-Z$ multiplied by
\[
                  \frac{m^6}{27\theta_0(m)^2}
                   =\frac{u(m)^2}{27u(m-1)^2},
\]
again a unit. The full limit in the statement would force
convergence on each parity to the same coefficient, contrary
to the respective conclusions in the two cases.
\end{proof}

Thus a failure of a third coefficient for $\theta_0$ alone
cannot rule out an ordinary limiting root. The distinction at
$\alpha_\infty$ concerns convergence on a single parity.

\section{Which sets of gaps detect ordinary integers?}
\label{sec:gap-class}
For $y=\sum_{i\ge0}e_i5^i\in\mathbb Z_5$ with $0\le e_i<5$ take $(z_0,z_1)=(56,69)$ and put
\[
 w_j(y)=\sum_{i=0}^6 e_{j-2+i}5^i,\qquad
 \mathcal H(y)=\{j\ge7:\mathcal E_2(\theta_0;w_j(y),z_{j\bmod2})
                         \equiv0\pmod{125}\}.
\]
By \eqref{eq:window-zero}, $\mathcal H(\alpha_\infty)$ is precisely
the set of indices $j\ge7$ with $F_j\equiv0\bmod125$.
For a nonempty set $S$ of positive integers write $y\in\mathcal P(S)$
if $\mathcal H(y)$ contains an infinite strictly increasing sequence
whose successive differences belong to $S$.

\begin{theorem}[Classification of gap sets]\label{thm:gap-class}
One has $\mathcal P(S)=\mathbb Z$ if and only if
\[
                 S\subseteq\{1,2\}\quad\text{or}\quad S\subseteq\{2,3\}.
\]
In every other case $\mathcal P(S)\setminus\mathbb Z$ meets every
nonempty open ball of $\mathbb Z_5$.
\end{theorem}
\begin{proof}
The expansions of ordinary integers end in zeros or in fours,
and conversely a tail of fours from position $i$ contributes
$4\cdot5^i/(1-5)=-5^i$. Both constant words are accepted in
each parity by the calculation in Theorem~\ref{thm:height-sparse}.
Thus all sufficiently large heights work for an ordinary integer.

Use the $1326$ vertices and overlap test from that proof.
An edge of length $d\le6$ from $(p,a)$ to $(p',a')$ appends
the $d$ digits of $\lfloor a'/5^{7-d}\rfloor$, least significant
first and padded to length $d$. This constructs a digit string
from every path. Conversely every sampled string gives such a path
when its gaps are at most six. For $S=\{1,2\}$ the two deletion
rounds of that proof apply to arbitrary strings. For $S=\{2,3\}$
the same simultaneous incoming and outgoing tests give the sizes
\[
 1326,186,106,80,66,58,54,46,42,38,30,22,16,12,10,8,6,4 .
\]
The four constant vertices survive each round, since they can
follow and precede the same word with the appropriate parity.
Every vertex of an infinite path beginning at least seventeen
edges from its start survives the seventeen rounds. Its words
are then constant and overlap. This proves sufficiency, including
all nonempty subsets by monotonicity.

If $S$ contains both one and three, repeat the following cycle,
starting with parity zero and changing parity at each arrow:
\[
 10933\xrightarrow{3}43837\xrightarrow{3}24100\xrightarrow{1}20445
 \xrightarrow{3}48288\xrightarrow{3}38511\xrightarrow{3}10933 .
\]
For an allowed $d=4,5,6$ use respectively the indicated pairs
of vertices, with both arrows of length $d$:
\[
\begin{array}{c|cc}
 d&\text{first}&\text{second}\\\hline
 4&(1,75)&(1,46875)\\
 5&(0,4)&(1,12725)\\
 6&(0,4)&(0,63270)
\end{array}
\]
Membership is checked in the vertex list of
\eqref{eq:window-zero}, and the arrows are checked by dividing
the source word by $5^d$ and comparing its quotient with the
target modulo $5^{7-d}$. For $d\ge7$ use the word of numerical
value $4$ in either parity and put zeros between the disjoint
windows. Each construction visits a nonconstant word infinitely
often. Begin beyond any prescribed finite string, choosing the
first height of the indicated parity. These cases exhaust the
complement of the two families in the statement.
\end{proof}

\begin{theorem}[Sharp frequency test]\label{thm:gap-density}
For $y\in\mathcal P(\{1,2,3\})$ one has
\[
 y\in\mathbb Z\quad\Longleftrightarrow\quad
 \sup_{N\ge7}\left(\#(\mathcal H(y)\cap[7,N])-\frac{2N}{5}\right)=+\infty .
\]
The coefficient $2/5$ cannot be decreased.
\end{theorem}
\begin{proof}
List \emph{all} accepted heights from the first sampled height
onward. Inserting omitted heights only subdivides gaps, so the
new list still has gaps at most three. Delete vertices as above.
The successive sizes, ending at the first stable set, are
\[
                   1326,222,126,92,82,78,76,72.
\]
For clarity we give the remaining graph calculation explicitly.
For each surviving vertex $v$ start $R_v=\{v\}$ and adjoin every
out-neighbour of its members until no change occurs. Keep $v$
if $v\in R_w$ for some out-neighbour $w$, and group retained
vertices by mutual membership $v\in R_w$, $w\in R_v$. The distinct
classes have sizes $2,2,26$. The two smaller classes are the
constant words, one class per word. Between distinct classes a path
cannot return, since a return would imply mutual reachability.
Vertices outside these classes cannot occur twice. Thus an infinite
path eventually stays in one class, necessarily the class of size
$26$ if $y$ is nonintegral in the ordinary sense.

There are $34$ labelled edges within this last class. Put
$A=(1,38511)$ and $B=(0,39613)$. There are two intermediate
vertices $(0,54577)$ and $(1,23547)$, each with just one incoming
edge of length one, from $A$ and $B$ respectively. Their outgoing
edges have length two and lead to the words $8433,11558$ and
$66566,69691$, respectively. In each case the direct edge of
length three already exists. It appends exactly the same digits
because the two endpoint windows cover the intermediate one.
Suppress these two vertices. Of the $28$ remaining edges, just
$24100\to20445$ and $54024\to57679$ have length one. All others
have length three. Thus parity changes at each edge.

Here are all paths from $A$ or $B$ up to the next visit to
$\{A,B\}$. Entries after the initial vertex are word values.
Each row represents all choices in its braces, where a pair
inside braces is traversed in the indicated order.
\[
\begin{array}{c|l}
 A&10933,43837,24100,20445,48288,38511\\
 B&67191,34287,54024,57679,29836,39613\\
 A&\{(8433,34442),(11558,34467)\},33400,67142,34287,54024,\\
  &\quad57679,29836,39613\\
 B&\{(66566,43657),(69691,43682)\},44724,10982,43837,24100,\\
  &\quad20445,48288,38511
\end{array}
\]
To reproduce the list, extend a row by each allowed successor until
it reaches $A$ or $B$. The rows use all $28$ edges and each
interior vertex has a unique successor, so every infinite path
reaches a displayed starting vertex. The calculations from the
vertex list through these paths are given in \texttt{sampling/verify.py}.

A return to its starting vertex takes $5\cdot3+1=16$ heights
and gives six new observations. A crossing takes $8\cdot3+1=25$
heights and gives nine observations, or ten on restoring the
intermediate vertex on the first edge. The respective rates satisfy
\[
              6/16<2/5,\qquad 9/25<10/25=2/5.
\]
The finite initial part and at most one terminal incomplete path
give a bounded contribution to the excess. For an ordinary integer
all large heights occur, so the excess grows without bound.
Alternately crossing in the two directions with both intermediate
vertices restored yields a nonordinary input with at least ten
observations every twenty-five heights. The upper estimate just
proved gives limiting frequency $2/5$, proving sharpness.
\end{proof}

\begin{corollary}\label{cor:gap-dimension}
For the metric $|x-y|_5$, the Hausdorff dimension of
$\mathcal P(\{1,2,3\})\setminus\mathbb Z$ is the unique positive
number $\sigma$ satisfying
\[
                      5^{-16\sigma}+2\cdot5^{-25\sigma}=1.
\]
\end{corollary}
\begin{proof}
The left side decreases continuously from three to zero.
Fix the initial digits through an occurrence of $A$ or $B$.
The three choices of the next path in the suppressed graph
append $16,25,25$ digits. They have distinct first three digits:
their numerical values at $A$ are
$\lfloor10933/625\rfloor,\lfloor8433/625\rfloor,\lfloor11558/625\rfloor$,
and at $B$ the numerators are $67191,66566,69691$.
Restoring an intermediate vertex adds no new string.

If the fixed prefix has length $l$, the cylinders after $k$
choices have sum of $\sigma$-powers of diameters at most
$5^{-l\sigma}(5^{-16\sigma}+2\cdot5^{-25\sigma})^k$.
Their maximum diameter is at most $5^{-l-16k}$. Hence for
every exponent larger than $\sigma$ the corresponding sum tends
to zero. Taking the countable union over possible prefixes gives
the upper bound. For the lower bound, on one fixed prefix assign
successive choices the probabilities
$5^{-16\sigma},5^{-25\sigma},5^{-25\sigma}$. This probability
measure is supported on nonordinary accepted inputs, since every
path visits nonconstant words infinitely often. A ball specifying
$m$ digits forces each next choice whenever at least three of
those digits remain. Stopping after the first path for which
fewer than three remain, the forced paths have total length at
least $m-l-2$, even if the last path extends beyond the ball's
prefix. Its mass is therefore at most $5^{(l+2)\sigma}5^{-m\sigma}$.
Any nonempty set of positive diameter in this metric fits in
a ball of the same diameter, and singletons have zero mass.
Summing the bound over a cover proves the lower estimate.
\end{proof}

For the particular root, the gap sets $\{2,3\}$ and $\{1,2,3\}$
with the frequency condition give new equivalent tests using
$F_j$. The other inputs constructed above show precisely why
the gap bound three alone cannot serve as a criterion on
arbitrary digit strings. They do not determine the tail of
$\alpha_\infty$.

\section*{Code and reproducibility}
The R10 computational supplement is identified by
\href{https://doi.org/10.5281/zenodo.25673406}{doi:10.5281/zenodo.25673406}
\cite{R10Code}. For this article, the directory
\texttt{Paper-II/checks/} contains the minimax optimization, root grids and certificates, scalar decoder and gap calculations, including the sampling and Newton-lift programs.
The paths to the revision files below are relative to that directory
(unless the \texttt{checks/} prefix is explicitly given).
The README and SHA-256 manifest describe the inputs and replay scope.

The historical version 1 programs and outputs remain in the earlier
Zenodo deposit at\par\noindent\href{https://doi.org/10.5281/zenodo.25642275}{doi:10.5281/zenodo.25642275}.
The older files for this part are in \texttt{liu\_conjecture\_6\_2/} of that archive.
References to original computations retain their original paths; the
R10 supplement does not replace or redistribute the historical archive.

The script \texttt{periodic\_check.py} compares the two minimum
costs of Theorem~\ref{thm:periodic-minimax} with exhaustive subset
optimization on $1000$ inputs. For $768$ pairs of sample precisions
and parameter choices it checks the attainable precision by direct
enumeration of ray coefficients modulo powers of $2,3,5$.
For one class with two nodes it suffices to enumerate two powers.
Indeed reducing $X^{i-1}$ modulo the product of the node factors
and multiplying by $X$ gives the same values using $X,X^2$.
For two classes with one node each only $X$ is needed in each.
The calculation is separate from the general proof.

The two implementations \texttt{alpha\_lift.py} and
\texttt{alpha\_crosscheck.py} reproduce the finite arithmetic in
Corollary~\ref{cor:alpha-exclusions}. They share the transfer
identity and use different grids and heights. The program
\texttt{root39\_check.py} implements the translated grid in
Corollary~\ref{cor:root39}.

\paragraph{Block and grid calculations.}
The folder \texttt{checks/grid/} contains the full finite
calculation for Corollary~\ref{cor:root68}. The two host programs
use different nodes, sampling weights and terminal evaluations.
They share the CUDA kernels for the two matrix products and
the weighted digit sum. Each residue is stored in twelve limbs
of base $5^{10}$, with high limbs above the precision discarded.
For a product of length $150$ the sum in any one limb before
carrying is at most $150\cdot12(5^{10}-1)^2<2^{58}$.
Carrying the lower limbs keeps the bound below $2^{59}$.
The calculations ran on an NVIDIA GeForce RTX 3050 6GB Laptop GPU.
The integer recurrence was used for seven small input comparisons
at full working precision. The script \texttt{r4\_root\_checks.py}
also tests $150$ compressed transfers with determinants,
$283$ local quotient approximations, $240$ interpolation identities,
$2062$ third differences and $1342$ second differences.
The certificate concerns finite exclusions only.

\paragraph{The extended grid.}
The programs in \texttt{checks/} include
\begin{quote}\small\ttfamily
r5\_alpha\_plus\_checks.py\par
r5\_alpha\_boundary.py\par
r5\_alpha\_digits.py\par
r5\_profiles.py
\end{quote}
These recompute the rank tests, digit tables, initial root residues and
the two lists of admissible triples. They also give the profile counts following Corollary~\ref{cor:profile-period}. For Corollary~\ref{cor:root90}
the CUDA calculation in \texttt{checks/grid90/} uses $15$ limbs of
radix $5^{10}$. Before carrying, a matrix entry in a single limb
is at most $188\cdot15(5^{10}-1)^2<2^{58}$. The incoming carry
is below $2^{58}/(5^{10}-1)$, so unsigned $64$-bit sums suffice.
There were seven full-precision comparisons with the recurrence
on the same RTX 3050. The translated grid checks use separate
initialization and termination code. The integer verifier checks
both recorded residues, every digit update and the lattice identities.
Its replay does not recompute the grid.

\paragraph{The five-root test and the longer lift.}
The script \texttt{obstruction.py} checks the word lists,
overlaps and constant tails of Theorem~\ref{thm:three-extra-root}.
In \texttt{triple/}, \texttt{grid.cu} and \texttt{evaluate.py}
compute the three values and the separate comparison in
Corollary~\ref{cor:root130}. The run used CUDA 12.9 on a GeForce
RTX 3050 Laptop GPU with six GB of memory. The driver also
compared three linear combinations with exact recurrence values.
The file \texttt{certificate.py} checks the reported samples,
the lift, both height calculations and the Euclidean divisions
for Theorem~\ref{thm:affine130}. Replaying the latter script uses
the recorded grid output. To evaluate the grid anew, use the
build command and driver documented with the code. These finite
calculations do not determine an eventual digit condition.

For Theorem~\ref{thm:scalar-decoder}, \texttt{root\_decoder.py}
constructs the two word tables, \texttt{calibrate.py} determines
the starting unit, and \texttt{root\_pair.cpp} reduces the graph
of pairs. The script \texttt{root\_overlap.py} checks the remaining
transitions and period tests. The two intermediate text files
are supplied. The program \texttt{zero\_runs.py} generates all
the short zero runs. For Theorem~\ref{thm:refine} the directory
\texttt{refine/} contains the separate $250$-digit grid source,
driver, recorded CUDA output and integer verifier. This run
used the same model of GPU and three exact recurrence checks
at the new precision. The verifier reconstructs the lift and
all $19478$ divisions from the recorded data. The program
\texttt{decode168.py} transports the resulting digits and checks
the inverse. The script \texttt{tails.py} computes all $6250$
outputs separately using exact integer recurrence values and
Newton differences, then verifies the suffix and onset tests
of Corollary~\ref{cor:onset}. The additional files accompany this revision
separately from the original deposit.

\paragraph{Reflection and the longer lift.}
The program \texttt{reflection.py} tests the two reflected
congruences on finite input. The enumeration in \texttt{window.py}
checks the overlap counts in Theorem~\ref{thm:height-sparse}.
The directory \texttt{newton/} is described in
Section~\ref{sec:newton192}. The two evaluations ran on an NVIDIA
GeForce RTX 3050 6GB Laptop GPU with CUDA 12.9. They share the
transfer implementation, with distinct combinations of heights.
These files supplement the original deposit.

In \texttt{sampling/}, the script \texttt{vertices.py} reconstructs
both parity lists. The CUDA calculation in \texttt{gaps.cu}
performs the deletions for all $63$ nonempty subsets of
$\{1,\ldots,6\}$ on the same GPU model with CUDA 12.9.
The integer calculation in \texttt{verify.py} reproduces all
deletion depths and terminal counts on the CPU, finds the
mutual reachability classes and enumerates the return paths.
The arguments for arbitrary sets of gaps and for the dimension
are given in the text.

\clearpage
\section*{Provenance}
OpenAI's ChatGPT assisted with mathematical derivations, revision of the
exposition and preparation of verification code. Claude assisted with
an independent verification pass in December 2026 and with the
independent exact test of the original version. The revised
transfer proofs, uniform expansion, error digit criterion and additional checks were developed
with assistance from ChatGPT and Codex. The finite checks
documented in the supplement test particular identities and samples.
The proofs of the uniform statements are given in the text. No
independent human audit of all derivations or machine formalization
is claimed.


\begin{thebibliography}{99}\normalsize
\raggedright
\bibitem{Gorodetsky2023}
O.~Gorodetsky,
\emph{New representations for all sporadic Ap\'ery-like sequences, with
applications to congruences},
Exp. Math. \textbf{32} (2023), no.~4, 641--656.
\href{https://doi.org/10.1080/10586458.2021.1982080}{doi:10.1080/10586458.2021.1982080}.
\bibitem{BlancoZeta} R. Blanco G\'omez, \emph{A Frobenius structure in two summation variables and integral $p$-adic interpolation of the Almkvist--Zudilin numbers $(\zeta)$}, preprint, 2026. \href{https://doi.org/10.5281/zenodo.24089765}{doi:10.5281/zenodo.24089765}. \href{https://aixiv.online/abs/2611.01457}{aiXiv:2611.01457}.
\bibitem{PublicLiu}
S.~Pineda Montoya and V.~Men\dj u\v{s}i\'c,
\emph{The two all-$n$ branches of Liu's Conjecture 6.2:
Almkvist--Zudilin bands and a two-dimensional boundary flux},
\href{https://hexagonmath.org/pdf/2612.08028v1}{Hexagon 2612.08028v1} (2026).
\bibitem{PeriodWork}
S.~Pineda Montoya,
\emph{Fourth-order periods and exceptional Iwasawa branches in
Ap\'ery-like towers},
\href{https://hexagonmath.org/2612.08744}{Hexagon 2612.08744} (2026).
\bibitem{RecoverWork}
S.~Pineda Montoya,
\emph{Recovering Iwasawa data from arithmetic transfers in Ap\'ery
towers and hypergeometric blocks},
\href{https://hexagonmath.org/2612.08740}{Hexagon 2612.08740} (2026).
\bibitem{AdamczewskiBugeaud2007}
B.~Adamczewski and Y.~Bugeaud,
\emph{On the complexity of algebraic numbers I. Expansions in integer bases},
Ann. of Math. (2) \textbf{165} (2007), no.~2, 547--565.
\href{https://doi.org/10.4007/annals.2007.165.547}{doi:10.4007/annals.2007.165.547}.
\bibitem{CRV}
X.~Caruso, D.~Roe and T.~Vaccon,
\emph{Tracking $p$-adic precision}, LMS J. Comput. Math.
\textbf{17} (2014), suppl.~A, 274--294.
\href{https://doi.org/10.1112/S1461157014000357}{doi:10.1112/S1461157014000357}.
\bibitem{R10Code}
S. Pineda Montoya and V. Men\dj u\v{s}i\'c,
\emph{Code, data and verification certificates for Ap\'ery-like and Almkvist--Zudilin sequences: five research manuscripts},
R10 computational supplement, Zenodo, 2026.
\href{https://doi.org/10.5281/zenodo.25673406}{doi:10.5281/zenodo.25673406}.
\end{thebibliography}
\end{document}